\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=25mm,left=26mm,right=26mm,headheight=23pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{iftex,amsmath,amsthm}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
  \usepackage[tt=false]{libertinus-type1}
  
  \usepackage{libertinust1math,mathrsfs}
  \usepackage[protrusion=false]{microtype}
  \DeclareMathAlphabet{\mathfrak}{U}{euf}{m}{n}
  \providecommand{\symbf}[1]{\mathbf{#1}}
\else
  \usepackage{unicode-math}
\fi
\usepackage[table]{xcolor}
\usepackage{fancyhdr,booktabs,enumitem,tikz,needspace}
\usepackage[english]{babel}
\usepackage{listings,upquote}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{HTML}{132B49}
\definecolor{cobalt}{HTML}{174DA4}
\definecolor{sea}{HTML}{006D65}
\definecolor{pale}{HTML}{DDF4EC}
\definecolor{sky}{HTML}{DEEBFF}
\definecolor{codepaper}{HTML}{F2F6FC}
\definecolor{plum}{HTML}{6437A2}
\definecolor{rust}{HTML}{A03918}
\definecolor{graytext}{HTML}{4A6079}
\definecolor{hair}{HTML}{BDD0E4}
\usepackage[unicode,colorlinks,linkcolor=cobalt,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\let\articleauthor\author
\renewcommand{\author}[2][]{\articleauthor{#2}\def\shortauthor{#1}\def\paperauthor{#2}}
\newcommand{\address}[1]{\def\paperaffiliation{#1}}
\newcommand{\email}[1]{\def\paperemail{#1}}
\author[Z. Dong]{Zikang Dong}
\address{School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}
\hypersetup{pdftitle={Joint universality of the Riemann zeta function with coalescing shift speeds},
 pdfauthor={\paperauthor},
 pdfsubject={Small probabilities near tangency of two disks in the critical strip},
 pdfkeywords={Riemann zeta function, joint universality, random Euler products, small deviations, bipolar coordinates},
 pdflang={en-US}}
\makeatletter
\renewcommand*\@seccntformat[1]{\textcolor{sea}{\csname the#1\endcsname}\hspace{.7em}}
\renewcommand\section{\@startsection{section}{1}{0pt}%
  {-16pt plus -3pt minus -2pt}{6pt plus 1pt}%
  {\normalfont\sffamily\large\bfseries\color{cobalt}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {-12pt plus -2pt minus -2pt}{5pt plus 1pt}%
  {\normalfont\sffamily\normalsize\bfseries\color{navy}}}
\hypersetup{linktoc=all}
\renewcommand*\l@section[2]{%
  \addpenalty{-350}\addvspace{4pt}%
  \begingroup
    \sffamily\bfseries\color{hair}%
    \@dottedtocline{1}{0pt}{2.1em}{#1}{\sffamily\bfseries #2}%
  \endgroup\nobreak}
\renewcommand*\l@subsection[2]{%
  \begingroup
    \hypersetup{linkcolor=navy}\color{hair}%
    \@dottedtocline{2}{2.1em}{2.8em}{#1}{#2}%
  \endgroup}
\makeatother
\renewcommand{\headrule}{\hbox to\headwidth{%
  \color{sea}\rule{.16\headwidth}{.65pt}%
  \color{hair}\leaders\hrule height .65pt\hfill}}
\fancypagestyle{firstpage}{%
  \fancyhf{}
  \fancyfoot[C]{\thepage}
  \renewcommand{\headrule}{\hbox to\headwidth{%
    \color{cobalt}\rule{.72\headwidth}{1.1pt}%
    \color{sea}\leaders\hrule height 1.1pt\hfill}}}
\setlist{leftmargin=2em,topsep=2pt,itemsep=1pt,parsep=0pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newcommand{\theoremtag}[2]{%
  \begingroup\setlength{\fboxsep}{1.6pt}%
  \colorbox{cobalt}{\kern1.5pt\color{white}\thmname{#1}\thmnumber{ #2}\kern1.5pt}%
  \endgroup}
\newtheoremstyle{mainresult}{8pt}{6pt}{\normalfont}{}{\bfseries\color{cobalt}}{.}{.55em}%
  {\theoremtag{#1}{#2}\thmnote{ \normalfont\color{cobalt}(#3)}}
\theoremstyle{mainresult}
\newtheorem{thm}{Theorem}
\newtheoremstyle{result}{8pt}{6pt}{\normalfont}{}{\bfseries\color{sea}}{.}{.55em}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\color{navy}(#3)}}
\theoremstyle{result}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\newcommand{\trilog}{\mathcal L}
\newcommand{\ext}{\mathcal P}
\newcommand{\key}[1]{{\bfseries\color{cobalt}#1}}
\newcommand{\resultbox}[1]{\fcolorbox{sea}{pale}{\color{navy}$\displaystyle #1$}}
\let\plainqedsymbol\qedsymbol
\renewcommand{\qedsymbol}{\textcolor{sea}{\plainqedsymbol}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[0]{Joint universality of the Riemann zeta function with coalescing shift speeds}{title}
\begin{center}
{\fontsize{20.5}{23.5}\selectfont\bfseries\color{navy}
Joint universality of the Riemann zeta function\\[2pt]
{\color{cobalt}with coalescing shift speeds}\par}
\vspace{3pt}
{\large\bfseries\color{navy}\paperauthor\par}
{\small\color{graytext}\paperaffiliation\\
\href{mailto:\paperemail}{\paperemail}\par}
\end{center}
\begin{quotation}\small
\noindent\textcolor{sea}{\textbf{Abstract.}}
Let $K$ be a closed disk of radius $r$ in the strip $1/2<\Rea s<1$.
We study the proportion of $\tau\in[T,2T]$ for which $\zeta(s+\ii\tau)$
and $\zeta(s+\ii(1+\eta_T)\tau)$ approximate $1$ and $2$, respectively,
on $K$ with uniform error less than $\eps$, where $0<\eps<1/2$.
If $T|\eta_T|\to r+\delta$, this proportion has a limit
$D_\infty(\delta,\eps)$, positive precisely when $\delta>0$.
For fixed $\eps$, as $\delta\downarrow0$, we prove
\[
 \color{cobalt}\log\log\log\frac{1}{D_\infty(\delta,\eps)}
 =\frac{\pi^2\sqrt r}{2\sqrt{2\delta}}+
 \log\frac{\Theta_\eps}{\Gamma_K}+o(1).
\]
A Dirichlet problem for two tangent disks determines $\Gamma_K$,
and an extremal problem for entire functions determines $\Theta_\eps$.
Let $\delta_T=T|\eta_T|-r\to0^+$, $A_T=\pi^2\sqrt r/(2\sqrt{2\delta_T})$
and $\bar\kappa=\min_{s\in K}\Rea s-1/2$.
The expansion holds at finite height if the tolerance stays in a
compact subinterval of $(0,1/2)$ and $\log\log\log T-A_T$ exceeds
$\log(\Theta_{\eps_T}/\Gamma_K)+\log((1+2\bar\kappa)/(2\bar\kappa))$
by a fixed positive margin. For $0<\eps_T\le\eps_0<1/2$ and each
$0<c<\bar\kappa$, we obtain a relative error $O((\log T)^{-c})$ with
respect to $D_\infty(\delta_T,\eps_T)$ whenever
$\log\log\log T-A_T-\log\log(1/\eps_T)$ is sufficiently large
in terms of $K,\eps_0,c$. The proof combines high moments with
smoothing at a different scale for each prime.
For the disk of center $3/4$ and radius $1/10$, at tolerance $1/10$,
the second term lies between $1.08443263$ and $1.10216898$.
\end{quotation}
\noindent{\small\textcolor{sea}{\textit{Keywords.}} Riemann zeta function, joint universality, random Euler products,
small deviations, harmonic measure, approximation by entire functions.}\par

\begingroup
  \fontsize{10}{12.5}\selectfont
  \setlength{\parskip}{0pt}
  \pdfbookmark[1]{\contentsname}{contents}
  \tableofcontents
\endgroup
\clearpage

\section{Introduction and main results}\label{sec:main}

How often can two vertical translates of the Riemann zeta function
approximate different constants when their speeds approach one another?
The answer depends on how far the translates drift apart during the
observation interval. We examine the transition at which simultaneous
approximation first becomes possible.

Let $D=\{s\in\C:1/2<\Rea s<1\}$. Fix $s_0=\sigma_0+\ii t_0$ and
$r>0$ such that the closed disk $K=\{s:|s-s_0|\le r\}$ lies in $D$.
Write $\norm fK=\max_{s\in K}|f(s)|$, and use the same convention for
other compact sets. For a real parameter $\eta_T\to0$ and
$0<\eps<1/2$, define
\begin{equation}\label{eq:event}
 D_T(\eps)=\frac1T\meas\left\{\tau\in[T,2T]:
 \begin{array}{l}
 \norm{\zeta(\cdot+\ii\tau)-1}{K}<\eps,\\
 \norm{\zeta(\cdot+\ii(1+\eta_T)\tau)-2}{K}<\eps
 \end{array}\right\},\qquad \lambda_T=T\eta_T .
\end{equation}
Removing the common shift $\ii\tau$ leaves the two disks $K$ and
$K+\ii\eta_T\tau$. At any point of intersection the same complex number
would have to lie within $\eps$ of both $1$ and $2$. Thus a necessary
condition is $|\eta_T|\tau>2r$. Since $\tau\le 2T$, the threshold for
$|\lambda_T|$ is at least $r$. We show that this threshold is sharp and
determine the rate at which the limiting proportion vanishes as the
threshold is approached from above.

\subsection{Relation to universality theorems}
On two fixed disjoint closed disks in the strip, the compact-set version
of Voronin's theorem permits independent targets that are continuous and
nonvanishing on each disk and holomorphic in its interior \cite{mat,vor}.
Bagchi \cite{bag} identified the weak limit of the
distribution of a vertical translate with the law of a random Euler
product. For several fixed speeds, Pańkowski \cite{slopes} establishes
joint universality for nonzero real parameters with pairwise distinct
absolute values. A positive lower density for each fixed pair of
speeds gives no uniform estimate as their difference tends to zero.

In the regime $T|\eta_T|=O(1)$, the relative shift stays bounded. The
two components retain the same random prime phases, with a deterministic
rotation depending on $\tau/T$. This dependence places the problem of
approximating two constants on nearly tangent disks at the center of
the analysis. Our joint approximation results concern the targets $1$
and $2$ on disks of equal radii. The density bound for a single random
maximum in Lemma~\ref{lem:layer} holds for arbitrary continuous targets.

\subsection{The threshold and the rate of decay}
We write $\log_1=\log$ and $\log_{j+1}=\log\circ\log_j$ wherever the
expressions are defined. In particular, $\log_2 x$ denotes $\log\log x$.
It is convenient to use the mutually inverse decreasing functions
\[
 \trilog(p)=\log_3(1/p)\quad (0<p<e^{-1}),\qquad
 \ext(y)=\exp\{-\exp(\exp y)\}\quad (y\in\R).
\]
Set
\begin{equation}\label{eq:parameters}
 m=\min\{\sigma_0-r-1/2,1-\sigma_0-r\},\quad
 a=\sigma_0-r-m/2,\quad \kappa=a-1/2>0,\quad
 C_r=\frac{\pi^2\sqrt r}{2\sqrt2}.
\end{equation}

\begin{thm}[The limit at tangency]\label{th:main}
Suppose that $|\lambda_T|\to b<\infty$. Then $D_T(\eps)$ has a
limit, denoted by $D_\infty(b-r,\eps)$, which is positive if and only
if $b>r$. For every fixed $0<\eps_0<1/2$, as $\delta=b-r\downarrow0$
we have, uniformly for $0<\eps\le\eps_0$,
\begin{equation}\label{eq:sharp}
 \trilog(D_\infty(\delta,\eps))
 =\frac{C_r}{\sqrt\delta}+\log_2(1/\eps)+O_{K,\eps_0}(1).
\end{equation}
In particular, for each fixed $0<\eps<1/2$,
\begin{equation}\label{eq:constant}
 \resultbox{
 \lim_{\delta\downarrow0}\sqrt\delta\,\log_3\frac1{D_\infty(\delta,\eps)}
 =\frac{\pi^2}{2}\sqrt{\frac r2}.}
\end{equation}
\end{thm}

\subsection{The second term and simultaneous limits}
For fixed $0<\eps<1/2$, Theorem~\ref{th:second} refines \eqref{eq:sharp} to
\[
 B_{K,\eps}:=\lim_{\delta\downarrow0}
 \left(\trilog(D_\infty(\delta,\eps))-\frac{C_r}{\sqrt\delta}\right)
 =\log\frac{\Theta_\eps}{\Gamma_K}.
\]
Section~\ref{sec:second} defines the geometric factor $\Gamma_K$ and
the accuracy factor $\Theta_\eps$. For $\delta_T=|\lambda_T|-r>0$ set
\[
 A_T=\frac{C_r}{\sqrt{\delta_T}},\qquad
 \bar\kappa=\sigma_0-r-\tfrac12,\qquad
 \beta_\sharp=\frac{2\bar\kappa}{1+2\bar\kappa}.
\]
The distance $\bar\kappa$ is measured from $K$ to the critical line.
The smaller $\kappa$ in \eqref{eq:parameters} allows for a fixed
enlargement of the disk. In the moment estimates we can use an
arbitrarily small fixed enlargement.

\Needspace{11\baselineskip}
\begin{thm}[Second term at finite height]\label{th:simul}
Suppose $\delta_T\to0^+$ and
$0<\eps_-\le\eps_T\le\eps_+<1/2$ with fixed endpoints. If
\begin{equation}\label{eq:offset}
 \liminf_{T\to\infty}
 \bigl(\log_3 T-A_T-B_{K,\eps_T}\bigr)>-\log\beta_\sharp ,
\end{equation}
then $0<D_T(\eps_T)<e^{-1}$ eventually and
\begin{equation}\label{eq:jointsecond}
 \color{cobalt}\trilog(D_T(\eps_T))=A_T+B_{K,\eps_T}+o(1).
\end{equation}
\end{thm}

For the disk and tolerance of Theorem~\ref{th:example},
$\bar\kappa=3/20$ and $\beta_\sharp=3/13$. In particular,
\begin{equation}\label{eq:offsetexample}
 B_{K,1/10}-\log\beta_\sharp
 <1.10216898+\log(13/3)<2.569 .
\end{equation}
Thus $A_T=\log_3 T-2.569$ suffices for \eqref{eq:jointsecond}.

\Needspace{15\baselineskip}
For a relative estimate we allow the tolerance to tend to zero. Write
\begin{equation}\label{eq:joint}
 \Delta_T=\log_3 T-A_T-\log_2(1/\eps_T).
\end{equation}
\begin{thm}[Relative error at finite height]\label{th:relative}
Suppose that $\delta_T\to0^+$ and $0<\eps_T\le\eps_0<1/2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Delta_T\to+\infty$, then for each fixed $0<c<\bar\kappa$,
\begin{equation}\label{eq:pvcondition}
 \color{cobalt}
 \frac{D_T(\eps_T)}{D_\infty(\delta_T,\eps_T)}
 =1+O_{K,\eps_0,c}\bigl((\log T)^{-c}\bigr).
\end{equation}
\item For each fixed $0<c<\bar\kappa$ there exists
$M=M(K,\eps_0,c)$ such that \eqref{eq:pvcondition} holds
if $\Delta_T\ge M$ eventually.
\end{enumerate}
In either case $0<D_T(\eps_T)<e^{-1}$ eventually and
\[
 \trilog(D_T(\eps_T))=A_T+\log_2(1/\eps_T)+O_{K,\eps_0}(1).
\]
\end{thm}

For a fixed tolerance $\eps$ and $A_T=\tfrac34\log_3 T$,
Theorem~\ref{th:relative}\textup{(i)} applies. If $A_T=\log_3 T-H$,
part~\textup{(ii)} gives a relative estimate for every sufficiently
large fixed $H$, with the required size depending on $c$.
In the example above any $0<c<3/20$ is available in this sense.
The explicit offset in \eqref{eq:offsetexample} concerns only
\eqref{eq:jointsecond}. Whether relative convergence holds for every
$H>B_{K,\eps}-\log\beta_\sharp$ remains open.

\subsection{Outline of the proof}
We first compare the distribution in \eqref{eq:event} with a time
average of probabilities for a random Euler product. Lamzouri, Lester
and Radziwiłł \cite{llr} use smooth test functions of a maximum
deviation in effective universality for a single shift. In the discussion
following their Theorem~1.1 they ask about absolute continuity of the
corresponding random maximum. We give a bounded density estimate by
varying a single prime phase chosen from a fixed finite set. It lets
us work with strict inequalities uniformly in the relative shift
(Sections~\ref{sec:model} and~\ref{sec:transfer}).

For a fixed relative shift $v$, let $g=|v|-2r$ denote the gap.
Bipolar coordinates map the region near the closest points of the
two disks to a long rectangle. Its first transverse mode governs the
upper bound for the probability (Sections~\ref{sec:geometry}
and~\ref{sec:upper}). To obtain a matching lower bound, we approximate
a prescribed logarithm by a sum over primes. Convex duality reduces
the problem to an estimate for a Cauchy integral along the
perpendicular bisector of the two centers (Sections~\ref{sec:dual}
and~\ref{sec:construct}). Section~\ref{sec:end} passes from the gap
to the time average. The largest admissible gap is $2\delta$, which
accounts for the factor $1/\sqrt2$ in $C_r$.

For the second term we retain the contribution of large primes by
imposing a quadratic constraint on their coefficients. The probability
estimate and the dual approximation problem then lead to the same
Dirichlet problem. Sections~\ref{sec:second}--\ref{sec:limitdual}
identify the limiting growth parameter. Section~\ref{sec:typeeval}
gives upper and lower approximations to it and establishes the
continuity in $\eps$ used in the finite-height argument.

Section~\ref{sec:height} proves Theorems~\ref{th:simul}
and~\ref{th:relative}. A short inverse Euler product removes the
small primes before we take high moments. We give the smaller primes
narrower smoothing kernels, then estimate the linear change in the
logarithm by a mean square calculation applied to a high power.
The total Fourier frequency and the remaining primes determine the
range of exponents in Proposition~\ref{prop:nearby}.
For the relative estimate we translate a block of prime phases.
The two corrections to the logarithm differ by a constant on a common
contour. Estimating this difference allows us to use a shorter block.
Sections~\ref{sec:numeric} and~\ref{sec:numtype} establish the numerical
enclosures of Theorem~\ref{th:example}.

Unless indicated otherwise, implied constants may depend on $K$.
We indicate any dependence on the upper bound $\eps_0$ for $\eps$.
The letters $c$ and $C$ denote positive constants that may change from
line to line. We reserve $C_r$ for the constant in \eqref{eq:parameters}.

\section{The random Euler product and a concentration bound}\label{sec:model}

Let $(X_p)_p$ be independent random variables, indexed by the primes and
uniformly distributed on the unit circle $\T$. Extend them completely
multiplicatively by setting $X(1)=1$ and
$X(n)=\prod_{p\mid n}X_p^{v_p(n)}$, where $v_p(n)$ is the exponent of
$p$ in $n$. Define
\begin{equation}\label{eq:random}
 G(s)=\sum_p\sum_{k\ge1}\frac{X_p^k}{kp^{ks}},\qquad
 Z(s)=\exp G(s),\qquad \Rea s>1/2 .
\end{equation}
The power series in \eqref{eq:random} fixes the branch of the logarithm
of each Euler factor. Let $K^+$ and $K'$ be the closed disks centered at
$s_0$ with radii $r+m/2$ and $r+m/4$, respectively. We repeatedly use the
following consequence of the mean-value inequality. If $f$ is holomorphic
in an open set $U$ containing the $\rho$-neighborhood of a compact set
$E$, then
\begin{equation}\label{eq:area}
 \norm fE^2\le \frac{1}{\pi\rho^2}\int_U |f(s)|^2\,\dd A(s).
\end{equation}
Indeed, apply the disk mean-value inequality to the subharmonic
function $|f|^2$ at each point of $E$ and enlarge the domain of integration.

\begin{lem}[Random series]\label{lem:random}
The series in \eqref{eq:random} converges almost surely, uniformly on
compact subsets of $\Rea s>1/2$. For $N\ge2$ and every $v\in\R$,
\begin{equation}\label{eq:randomtail}
 \E\left\|Z(s)-\sum_{n\le N}X(n)n^{-s}\right\|_{K+\ii v}^2\ll_K N^{1-2a}.
\end{equation}
There are also constants $c,C>0$ such that
\begin{equation}\label{eq:gauss}
 \Prob(\norm G{K'}>y)\le C e^{-c y^2}\qquad (y\ge0).
\end{equation}
\end{lem}
\begin{proof}
On any bounded rectangle whose closure lies in this half-plane, the terms
with $k\ge2$ converge absolutely and uniformly. Regard the terms with $k=1$
as independent centered random elements of the Hilbert space $L^2$ of area
measure on the rectangle. Their second moments are summable, so their
partial sums form an $L^2$-bounded martingale and converge almost surely
in this Hilbert space. The estimate \eqref{eq:area} and a countable
exhaustion by rectangles give the asserted local uniform convergence.

The orthogonality relation
$\E[X(n)\overline{X(l)}]=\mathbf1_{\{n=l\}}$
implies that the partial sums of $\sum_n X(n)n^{-s}$ converge locally
in $L^2$ for the product of probability and area measure. A common
subsequence converges almost surely in area norm on each rectangle of
the exhaustion. By \eqref{eq:area}, the limit has a holomorphic version.
The absolutely convergent Euler product identifies it with $Z$ on
$\Rea s>1$. The identity theorem extends this equality to $\Rea s>1/2$.
Applying \eqref{eq:area} on $K^++\ii v$ and using orthogonality again
bounds the left side of \eqref{eq:randomtail} by a constant times
$\sum_{n>N}n^{-2a}$.

On $K^+$ the independent centered summands of $G$, grouped by prime,
are bounded in modulus by $b_p=-\log(1-p^{-a})$, with
$V=\sum_p b_p^2<\infty$. Apply Hoeffding's inequality \cite{hoeff}
to real and imaginary parts separately and pass to the limit in the
finite sums. Integrating the resulting tail bound gives
\[
 \Prob(|G(s)|>y)\le4e^{-y^2/(4V)},\qquad
 \E\exp\bigl(|G(s)|^2/(8V)\bigr)\le5.
\]
For each point of $K'$ use the disk mean of radius $m/4$ for the
subharmonic function $\exp(|G|^2/(8V))$. Enlarging the integral to
$K^+$ gives a common bound for the supremum. Taking expectations and
applying Markov's inequality proves \eqref{eq:gauss}.
\end{proof}

\subsection{Two translates of the same random function}
Define
\begin{align}
 Q(v,x)&=\Prob\left(\max\{\norm{Z-1}{K},\norm{Z(\cdot+\ii v)-2}{K}\}<x\right),\label{eq:Q}\\
 I(\lambda,x)&=\int_1^2 Q(\lambda u,x)\,\dd u .\label{eq:I}
\end{align}
The law of $Z$ is invariant under vertical translation, since
$(X_p p^{-\ii v})_p$ has the same law as $(X_p)_p$. The joint event
in \eqref{eq:Q}, however, uses the same phases in both components.
If $X'_p=\overline{X_p}p^{2\ii t_0}$, then
\[
 Z_{X'}(s)=\overline{Z_X(\overline s+2\ii t_0)}.
\]
The reflection $s\mapsto\overline s+2\ii t_0$ preserves $K$, and
both targets are real. Consequently
\begin{equation}\label{eq:even}
 Q(-v,x)=Q(v,x),\qquad I(-\lambda,x)=I(\lambda,x).
\end{equation}

\begin{lem}[Bounded density of the maximum deviation]\label{lem:layer}
Let $f\in C(K;\C)$ be deterministic and put $Y_f=\norm{Z-f}K$.
For every $x\in\R$ and $h>0$,
\begin{equation}\label{eq:layer}
 \Prob(|Y_f-x|\le h)\ll_K h .
\end{equation}
In particular, $Y_f$ has a bounded density, with a bound independent
of $f$. The maximum of the two deviations in \eqref{eq:Q} satisfies
the same estimate uniformly in $v$.
\end{lem}
\begin{proof}
Fix a set $\mathcal S$ of seven distinct primes, say the first seven.
Write $X_p=e^{\ii\theta_p}$ and put
\[
 B_p(s)=\frac{X_pp^{-s}}{1-X_pp^{-s}},\qquad
 d_\pi(\alpha,\beta)=\min_{n\in\Z}|\alpha-\beta-n\pi| .
\]
For each $p\in\mathcal S$ define a quantity that depends only on
the other six phases,
\[
 R_p=\min_{s\in K}\ \max_{q,l\in\mathcal S\setminus\{p\}}
 d_\pi(\arg B_q(s),\arg B_l(s)).
\]
Angular distance modulo $\pi$ requires no global choice of argument.
For fixed $s$, these directions are independent and have uniformly
bounded densities. Indeed, the map $\theta_q\mapsto\arg B_q(s)$ has
winding number one and derivative $\Rea((1-X_qq^{-s})^{-1})>1/2$.
Moreover, $\partial_s\log B_q=-(\log q)/(1-X_qq^{-s})$ is bounded, so
the six directions are uniformly Lipschitz on $K$ for the metric
$d_\pi$. Cover the disk by a $\rho$-net of $O_K(\rho^{-2})$ points.
If $R_p\le\rho$, at some net point all five remaining directions are
within $O_K(\rho)$ of the first. Conditioning on the first direction
at that point and summing over the net gives
\begin{equation}\label{eq:angles}
 \Prob(R_p\le\rho)\ll_K\rho^3\quad(0<\rho<1),\qquad
 \E R_p^{-8/3}<\infty .
\end{equation}

On $|Y_f-x|\le h$, choose $s\in K$ attaining the maximum and
$u\in\T$ with $\Rea(\overline u(Z(s)-f(s)))=Y_f$.
If $Y_f=0$, any $u$ will do. Write
\[
 D_q=\Rea\big(\overline u\,\ii Z(s)B_q(s)\big),\qquad q\in\mathcal S.
\]
The finitely many $|B_q(s)|$ have a common positive lower bound.
Since $Z(s)\ne0$ and $|\sin t|\ge 2d_\pi(t,0)/\pi$, we have
\[
 d_\pi(\arg B_q(s),\arg u-\arg Z(s))\le C_K |D_q|/|Z(s)|.
\]
Choose $p$ maximizing $|D_p|$. The triangle inequality yields
$|D_p|\ge c_K |Z(s)|R_p$.

For $p\in\mathcal S$ and $\nu=\pm1$, let $E_{p,\nu}$ be the part
of $\{|Y_f-x|\le h\}$ for which such a pair $s,u$ exists with
$\nu D_p\ge c_K |Z(s)|R_p$. These fourteen events cover the event
of interest. They are measurable. Indeed, the defining conditions
are closed in $Z|_K$, the seven phases, and $(s,u)$, since $R_p$
is continuous by minimization over a compact set. Projection along
the compact factor $K\times\T$ preserves closedness.

Condition on all phases except the $p$th. Outside a null set,
$R_p>0$ and the series $G^{(p)}$ obtained by omitting the $p$th
summand of $G$ converges locally
uniformly. Thus we may vary $\theta_p$ over the entire circle.
Starting from a point of $E_{p,\nu}$ and keeping a maximizing pair
$s,u$ fixed, we have
\[
 \frac{Z_{\theta_p+t}(s)}{Z_{\theta_p}(s)}
 =\frac{1-X_pp^{-s}}{1-X_pp^{-s}e^{\ii t}},\qquad
 \partial_{\theta_p}^2 Z=-ZB_p(1+2B_p).
\]
The ratio is bounded on the full circle and $B_p$ is uniformly
bounded. Thus the second derivative throughout the circle is at most
$C_K|Z_{\theta_p}(s)|$ in modulus, with the value on the right taken
at the starting point. The real part in direction $u$ at this same
point is a lower bound for the new maximum. Taylor's formula gives
\[
 Y_f(\theta_p+\nu t)\ge Y_f(\theta_p)
   +|Z_{\theta_p}(s)|(c_KR_pt-C_Kt^2)\qquad(t\ge0).
\]
Partition the circle into $O_K(1/R_p)$ arcs of length at most
$c'_K R_p$ for a sufficiently small $c'_K$. Order any two points of
$E_{p,\nu}$ on one arc in direction $\nu$ and apply the bound from
the first. Their values of $Y_f$ differ by at most $2h$. Uniformly
in the free phase,
\[
 |Z_{\theta_p}(s)|\ge \tfrac12\exp(-\norm{G^{(p)}}K).
\]
Thus the diameter on one arc is at most
$C_K h\exp(\norm{G^{(p)}}K)/R_p$, and the conditional probability is
at most $C_K h\exp(\norm{G^{(p)}}K)R_p^{-2}$.
By \eqref{eq:gauss} and $\norm{G^{(p)}}K\le\norm GK+b_p$ with
$b_p=-\log(1-p^{-a})$, the exponential has bounded fourth moment.
H\"older's inequality with exponents $4$ and $4/3$ and
\eqref{eq:angles} now prove \eqref{eq:layer} after summation.
The distribution function is therefore Lipschitz.
If a maximum of two deviations lies in an interval, at least one
deviation lies there. Translation invariance and the union bound give
the assertion for the pair.
\end{proof}

In particular, the deviations have no atoms. Almost
every sample is continuous on compact sets. Dominated convergence now
gives joint continuity of $Q(v,x)$ and of $I(\lambda,x)$ in their
respective variables for every real $x$.

\section{Finite-height comparison and the three drift regimes}\label{sec:transfer}

Let $M=\min(T,|\eta_T|^{-1})$, with $M=T$ if $\eta_T=0$.

\begin{prop}[Finite-height comparison]\label{prop:finite}
For $M$ sufficiently large, uniformly in $0<\eps<1/2$,
\begin{equation}\label{eq:transfer}
 D_T(\eps)=I(\lambda_T,\eps)+O_K\big((\log M)^{-\kappa/3}\big).
\end{equation}
\end{prop}
\begin{proof}
\key{Truncation.}
For $1/2\le d\le3/2$ and $2\le N\le T$ we claim that
\begin{equation}\label{eq:actual}
 \frac1T\int_T^{2T}\left\|\zeta(s+\ii d\tau)
  -\sum_{n\le N} n^{-s-\ii d\tau}\right\|_K^2\,\dd\tau
 \ll_K N^{1-2a}+T^{1-2a}\log T .
\end{equation}
To verify the uniformity, put $J=\lceil4T\rceil$ and
$w=s+\ii d\tau=\sigma+\ii t$, with $s\in K^+$. For sufficiently large
$T$ we have $T/4\le t\le4T$. Euler summation gives
\[
 \zeta(w)-\sum_{n\le J}n^{-w}
 =\frac{J^{1-w}}{w-1}-\frac12J^{-w}
 -w\int_J^\infty(\{x\}-1/2)x^{-w-1}\,\dd x .
\]
Replace the sawtooth in the last integral by its Fejér sums. They have
zero constant term and coefficients $O(1/|k|)$ for $k\ne0$. On $x\ge J$
the derivative of $2\pi kx-t\log x$ is monotone and has absolute
value at least $2\pi|k|-1$. The first derivative estimate and partial
integration bound the corresponding oscillatory integral by
$O(J^{-\sigma-1}/|k|)$. The Fejér sums are uniformly bounded, so dominated
convergence applies. After restoring the factor $w$, each of the three
terms is $O_K(J^{-a})$.

Expand the mean square of the sum over $N<n\le J$. The diagonal contributes
$O_K(N^{1-2a})$, and the off-diagonal terms contribute at most a constant
times
\[
 \frac1T\sum_{l<n\le J}\frac{(nl)^{-a}}{\log(n/l)}
 \ll_K\frac1T\sum_{n\le J}n^{1-2a}(1+\log n)
 \ll_K T^{1-2a}\log T .
\]
Here $\log(n/l)\ge\log2$ for $l\le n/2$. For $n/2<l<n$ use
$1/\log(n/l)\le n/(n-l)$. Integrating over $K^+$ and applying
\eqref{eq:area} proves \eqref{eq:actual}.

\key{Comparison of finitely many phases.}
Let $\symbf{v}_N=(\log p)_{p\le N}$ and $c(k)=k\cdot\symbf{v}_N$.
In angular coordinates on the torus, put
\begin{align*}
 P_N(s,x)&=\sum_{n\le N}n^{-s}\exp\left(\ii\sum_{p\le N}v_p(n)x_p\right),\\
 W(x,y)&=\max\{\norm{P_N(\cdot,x)-1}K,\norm{P_N(\cdot,y)-2}K\}.
\end{align*}
For $\tau$ uniform on $[T,2T]$ and $x$ an independent Haar variable
on the torus, compare the averages of $\psi(W)$ at the two pairs
\begin{equation}\label{eq:paircoords}
 (-\tau\symbf{v}_N,-(1+\eta_T)\tau\symbf{v}_N),\qquad
 (x,x-\eta_T\tau\symbf{v}_N).
\end{equation}
The second pair is the truncated model for \eqref{eq:I}. Indeed, given
$\tau/T=u$, the relative shift is $\lambda_T u$.

Take $0\le\psi\le1$ with Lipschitz constant at most $3/h$,
where $0<h\le1/8$. Convolve $\psi(W)$ in each angular coordinate with
the normalized Fejér kernel of order $N$. On $[-\pi,\pi]$ the kernel
is $O(\min(N,1/(Nt^2)))$, so its first absolute moment is
$O(\log(2N)/N)$. Using $|e^{\ii t}-1|\le|t|$, we bound the smoothing
error for each average by
\[
 \frac{C\log(2N)}{hN}\sum_{n\le N}n^{-a}\sum_{p\mid n}v_p(n)
 \ll_K h^{-1}N^{-a}\log^2(2N).
\]
The inner sum is at most $\log n/\log2$, so this calculation incurs
no further factor from the dimension of the torus.

After convolution, the Fourier mode $(k,l)$ at the first pair equals
$\exp(-\ii\tau[c(k+l)+\eta_T c(l)])$.
When $k+l=0$ the two averages of this mode agree exactly. If $k+l\ne0$,
the integral over $x$ for the second pair vanishes. Write
$\vartheta(N)=\sum_{p\le N}\log p\ll N$. By unique factorization the
nonzero frequency $c(k+l)$ is the logarithm of a ratio of distinct
positive integers, each at most $\exp(2N\vartheta(N))$. Hence
\[
 |c(k+l)|\ge e^{-2N\vartheta(N)},\qquad |c(l)|\le N\vartheta(N).
\]
Choose $N=\lfloor c_0\sqrt{\log M}\rfloor$, with $c_0>0$ so small that
$2N\vartheta(N)\le(\log M)/4$. Since $|\eta_T|\le M^{-1}$,
the perturbation has modulus at most $|c(k+l)|/2$ for large $M$.
Each Fourier coefficient has modulus at most $1$. Integrating in
$\tau$ and summing over modes with $k+l\ne0$ gives a total error
\[
 \ll\frac{(2N+1)^{2\pi(N)}e^{2N\vartheta(N)}}{T}\ll M^{-1/2},
\]
where we used the elementary bounds $\pi(N)\le N$ and
$N\log N=o(\log M)$.

\key{Removing the smoothing.}
By \eqref{eq:actual}, \eqref{eq:randomtail} and Markov's inequality,
the probability on either side that one of the truncation errors
exceeds $h/3$ is $O_K(h^{-2}(N^{1-2a}+T^{1-2a}\log T))$.
For the lower bound, let $\psi$ equal $1$ up to $\eps-2h/3$ and $0$
from $\eps-h/3$ onwards, with linear interpolation in between. Outside
the exceptional sets, $\psi(W)$ on the zeta side is bounded above by
the original event indicator. On the random side it majorizes the
indicator at accuracy $\eps-h$. For the upper bound, take the transition
interval $[\eps+h/3,\eps+2h/3]$ and reverse the two comparisons.
Since $a<1$, we have $N^{-a}\log^2(2N)\ll_K N^{1-2a}$. Combining the
bounds yields
\begin{equation}\label{eq:sandwich}
 I(\lambda_T,\eps-h)-E_T\le D_T(\eps)
 \le I(\lambda_T,\eps+h)+E_T,\qquad E_T=C_K h^{-2}(\log M)^{-\kappa}.
\end{equation}
When $\eps\le h$, the event at the lower threshold is empty.
Lemma~\ref{lem:layer} shows that both probabilities differ from
$I(\lambda_T,\eps)$ by $O_K(h)$. Taking $h=(\log M)^{-\kappa/3}$
proves the proposition.
\end{proof}

\begin{cor}[The drift regimes]\label{cor:drift}
If $|\lambda_T|\to b<\infty$, then $D_T(\eps)\to I(b,\eps)$, and
$I(b,\eps)>0$ if and only if $b>r$. If $|\lambda_T|\to\infty$, then
\[
 D_T(\eps)\longrightarrow
 \Prob(\norm{Z-1}K<\eps)\,\Prob(\norm{Z-2}K<\eps)>0 .
\]
Consequently, for each fixed $0<\eps<1/2$,
\[
 \liminf_{T\to\infty}D_T(\eps)>0
 \quad\Longleftrightarrow\quad
 \liminf_{T\to\infty}T|\eta_T|>r .
\]
\end{cor}
\begin{proof}
For finite drift the limit follows from \eqref{eq:even}, continuity and
Proposition~\ref{prop:finite}. If $|v|\le2r$, the disks meet and
$Q(v,\eps)=0$. For $|v|>2r$, their union has connected complement.
The compact-set version of Voronin's theorem \cite[Theorem~1]{mat}
applies to the piecewise constant target. To deduce $Q(v,\eps)>0$,
repeat the comparison in \eqref{eq:paircoords} with $\eta_T\tau$
replaced by the fixed relative shift $v$. On the zeta side the second
Dirichlet polynomial is now evaluated at $s+\ii v+\ii\tau$.
Estimate \eqref{eq:actual} applies to the fixed translated disk, and
$c(k+l)$ has no perturbation. The proportion on $[T,2T]$ therefore
converges to $Q(v,\eps)$. If this were zero, splitting $[0,T]$ into
$J$ dyadic intervals and a remainder of length $2^{-J}T$, then letting
$T\to\infty$ followed by $J\to\infty$, would contradict the positive
lower density furnished by universality. Integration over $u\in[1,2]$
gives the criterion for finite drift.

For unbounded drift, fix $N$ in the second pair of
\eqref{eq:paircoords}. The modes with $k+l\ne0$ have zero mean.
When $k+l=0$ and $l\ne0$, averaging in $u$ gives
$O(1/|\lambda_T c(l)|)=o(1)$. Thus the joint law tends to the product
of two Haar measures. Take the limit first against continuous test
functions. Then let $N\to\infty$ using \eqref{eq:randomtail}, and
remove the transition intervals by Lemma~\ref{lem:layer}.
The resulting probability is the stated product. Both factors are
positive by the two-disk result just proved. Finally, every sequence of
$|\lambda_T|$ admits a convergent subsequence in $[0,\infty]$,
which proves the last equivalence.
\end{proof}

\section{Two disks and harmonic comparison}\label{sec:geometry}

By \eqref{eq:even} it suffices to consider the relative shift $v=2r+g$ for small
$g>0$. Introduce the quantities
\[
 \ell=\log(1/\eps),\qquad A_r=\pi^2\sqrt r/2,\qquad
 S(g)=\frac{\pi^2}{2\arcosh(1+g/(2r))}
\]
to describe the dependence on accuracy and on the gap. Here $A_r$ is
the leading constant in the expansion of $S(g)$ for a single pair of
disks. The following local estimate is the main step in the proof of
Theorem~\ref{th:main}.

\begin{prop}[A single pair of disks]\label{prop:pair}
Fix $0<\eps_0<1/2$. There exist $C>0$ and $g_0>0$, depending only on
$K$ and $\eps_0$, such that for $0<g\le g_0$ and $0<\eps\le\eps_0$,
\begin{equation}\label{eq:pair}
 \ext(S(g)+\log\ell+C)\ \le\ Q(2r+g,\eps)\
 \le\ \ext(S(g)+\log\ell-C).
\end{equation}
\end{prop}

\Needspace{5\baselineskip}
\subsection{Bipolar coordinates}
Set $s(z)=s_0+\ii v/2+\ii z$. In the $z$-plane the preimages of $K_1=K$
and $K_2=K+\ii v$ are disks of radius $r$ centered at $-c_*$ and $c_*$,
respectively, where $c_*=r+g/2$. We use the original radius and
perturbations $|R-r|\le g^2$, taking $g$ so small that $0<R<c_*$
throughout this range. The bipolar coordinates are
\begin{equation}\label{eq:bipolar}
 t_R=\arcosh(c_*/R),\qquad b_R=\sqrt{c_*^2-R^2}=R\sinh t_R,\qquad
 z=b_R\coth(w/2),\quad w=x+\ii y .
\end{equation}
For the general formulas see \cite[eqs.~(11)--(13)]{bipolar}. For fixed $R$
we abbreviate $t_R$ to $t$. Since $e^w=(z+b_R)/(z-b_R)$, the level curves
$x=\pm t$ are circles with centers $\pm b_R\coth t=\pm c_*$ and radius
$b_R/\sinh t=R$. The exterior in the extended plane corresponds to the
cylinder $|x|<t$ with $y$ taken modulo $2\pi$. The point $w=0$ on this
cylinder represents $z=\infty$. Uniformly for $|R-r|\le g^2$ we have
$c_*/R=1+g/(2r)+O_K(g^2)$. Expanding $\cosh t$ at zero gives
$t_R^2=g/r+O_K(g^2)$ and hence
\begin{equation}\label{eq:scale}
 t_R=\sqrt{g/r}\,(1+O_K(g)),\qquad S_R=\frac{\pi^2}{2t_R}
 =\frac{A_r}{\sqrt g}+O_K(\sqrt g).
\end{equation}
Also $b_Rt_R=R t_R\sinh t_R=g+O_K(g^2)$, $S_r=S(g)$ and
$S_R-S(g)=O_K(\sqrt g)$ uniformly in the same range.

Set $\beta=32(1+r/m)$ and take $t<\pi/(2\beta)$. Restrict the strip in
the $w$-plane to $\beta t\le y\le2\pi-\beta t$ and make the affine change
of variables
\begin{equation}\label{eq:rect}
 X=x/t,\qquad Y=(y-\pi)/t,\qquad
 \mathscr R=\{(X,Y):|X|\le1,\ |Y|\le H_R\},\qquad H_R=\pi/t-\beta .
\end{equation}
Throughout this rectangle we have
$|z|\le b_R\cosh(t/2)/\sin(\beta t/2)$, and the right-hand side tends to
$2r/\beta<\min\{m/8,r/8\}$. Thus the image lies in $|z|<m/8$ and maps into $K'$ under
$s(z)$. The horizontal midline $Y=0$ maps to $z=b_R\tanh(tX/2)$, the
segment joining the nearest points of the two circles. The vertical midline
$X=0$ maps to $z=\ii b_R\tan(tY/2)$, a segment of the perpendicular
bisector of the line joining the centers (Figure~\ref{fig:strip}).

\begingroup
\setlength{\intextsep}{5pt plus 1pt minus 1pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=Stealth]
 \foreach \j/\outlinecolor/\diskcolor in {-1/cobalt/sky,1/sea/pale}{
 \draw[fill=\diskcolor,draw=\outlinecolor,line width=.9pt] ({1.64*\j},0) circle (1.31);
 \fill[\outlinecolor] ({1.64*\j},0) circle(1.25pt);}
 \node[below=1pt,cobalt] at (-1.64,0) {$-c_*$};
 \node[below=1pt,sea] at (1.64,0) {$c_*$};
 \draw[sea,very thick] (-.33,0)--(.33,0);
 \draw[rust,very thick] (0,-1.56)--(0,1.56);
 \draw[->,graytext] (-.45,1.52) node[left] {$X=0$}--(0,1.22);
 \draw[->,graytext] (.82,.82) node[right] {$Y=0$}--(.21,.04);
 \draw[->,navy] (3.18,0)--node[above,align=center] {Bipolar\\coordinates}(5.48,0);
 \begin{scope}[xshift=7.70cm]
 \fill[sky] (-1.08,-1.70) rectangle (0,1.70);
 \fill[pale] (0,-1.70) rectangle (1.08,1.70);
 \draw[navy] (-1.08,-1.70) rectangle (1.08,1.70);
 \draw[rust,very thick] (0,-1.70)--(0,1.70);
 \draw[sea,very thick] (-1.08,0)--(1.08,0);
 \draw[sea,line width=1.6pt] (-.54,1.70)--(.54,1.70) (-.54,-1.70)--(.54,-1.70);
 \node[right] at (1.10,1.70) {$Y=H_R$};
 \node[right] at (1.10,-1.70) {$Y=-H_R$};
 \node[below] at (-1.08,-1.70) {$-1$};
 \node[below] at (1.08,-1.70) {$1$};
 \node[left,sea] at (-1.10,0) {$Y=0$};
 \draw[<->,navy] (1.42,.05)--node[right] {$H_R$}(1.42,1.40);
 \end{scope}
\end{tikzpicture}
\caption{The two midlines and the entrances at the ends of the compressed rectangle.}
\label{fig:strip}
\end{figure}
\endgroup

\subsection{Two barriers built from finitely many modes}
Let $\omega=\pi/2$ and define the harmonic functions
\[
 \phi_n(X,Y)=\cos(n\omega X)\frac{\cosh(n\omega Y)}{\cosh(n\omega H_R)},\qquad
 B_+=4\phi_1-\phi_2,\qquad B_-=(\phi_1+\phi_3)/2 .
\]
\begin{lem}\label{lem:harmonic}
Let $U$ be subharmonic in a neighborhood of $\mathscr R$ and let $M>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $U\le0$ on the vertical sides and $U\le M$ on the horizontal
sides, then
\begin{equation}\label{eq:major}
 \max_{|X|\le1} U(X,0)\le C_K M e^{-S_R}.
\end{equation}
\item If $U\le0$ on the entire boundary and $U\le-M$ on the middle
segment $|X|\le1/2$ of each horizontal side, then
\begin{equation}\label{eq:minor}
 U(0,Y)\le -c_K M e^{-S_R}\cosh(\omega Y)\qquad (|Y|\le H_R).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
On the vertical sides $B_+\ge0$. On the horizontal sides, writing
$q=\cos(\omega X)\in[0,1]$, we have $B_+=4q-2q^2+1\ge1$. In case~(i)
the maximum principle therefore gives $U\le MB_+$. On the horizontal
midline we have $B_+\le4/\cosh(\omega H_R)+1/\cosh(2\omega H_R)$.

The function $B_-$ vanishes on the vertical sides and equals
$\cos(\omega X)\cos(2\omega X)$ on the horizontal sides. This product
is at most $1$ on the middle segment and nonpositive elsewhere on each
side. In case~(ii) we thus have $U+MB_-\le0$ on the boundary and hence,
by the maximum principle, throughout the rectangle. In particular,
\[
 U(0,Y)\le -\frac{M\cosh(\omega Y)}{2\cosh(\omega H_R)} .
\]
Both estimates now follow from
$\omega H_R=\pi^2/(2t)-\pi\beta/2=S_R-\pi\beta/2$, since $\beta$ depends
only on $K$.
\end{proof}

\section{An upper bound from the maximum modulus across the gap}\label{sec:upper}

In this section take $R=r$ and write $S=S_r$. On the event in
\eqref{eq:Q}, we have $|Z(s)-j|<\eps$ throughout each connected disk
$K_j$. Hence there are integers $k_j$ such that
\begin{equation}\label{eq:branch}
 A_j=\log j+2\pi\ii k_j,\qquad
 \norm{G-A_j}{K_j}\le-\log(1-\eps/j)\quad (j=1,2).
\end{equation}
Indeed, the principal logarithm is defined on each target disk, and
$G-\Log Z$ is constant on each $K_j$. Put $M_G=\norm{G}{K'}$.
In the comparisons below we use the coordinates in \eqref{eq:bipolar}
and \eqref{eq:rect} to pull the holomorphic functions back to
$\mathscr R$ via $s(z)$.

First suppose that $0<\eps\le1/64$. Set
\[
 W=(G-A_1)/(A_2-A_1),\qquad P=4W(1-W),\qquad
 U=\log(|P|/(13\eps)),\qquad \log 0=-\infty .
\]
Since $|A_2-A_1|\ge\log 2$, the values of $W$ on the two vertical sides
lie within $3\eps$ of $0$ and $1$, respectively. Thus $|P|\le13\eps$
and $U\le0$ there. The endpoints of the horizontal midline map to the
two circles, one on each. By continuity, $|W|=1/2$ somewhere on this
midline. At that point $|P|\ge1$, so $U\ge\log(1/(13\eps))\gg\ell$.
On the other hand, $|A_1|\le M_G+2\eps$, so on both horizontal sides
\[
 U\le C\big(\ell+\log(2+M_G)\big).
\]

Now suppose that $1/64<\eps\le\eps_0$. If $k_1\ne k_2$, keep the same
$W$. We now have $|A_2-A_1|\ge2\pi$, so on the two vertical sides $W$
lies within $\rho=\log2/(2\pi)$ of $0$ and $1$, respectively. Thus
$|4W(1-W)|\le4\rho(1+\rho)<1/2$. If $k_1=k_2$, then $G-A_1$ maps each
$K_j$ into
\[
 B_j=\{\Log w: |w-j|\le\eps_0\},\qquad j=1,2,
\]
where $\Log$ denotes the principal logarithm. These closed Jordan domains
are disjoint and their union has connected complement. By Mergelyan's
theorem~\cite{merg}, there is a polynomial $q$, depending only on $\eps_0$,
that approximates $0$ on $B_1$ and $1$ on $B_2$ to within $1/16$.
Taking $W=q(G-A_1)$ in this case, we again have $|4W(1-W)|<1/2$ on
the vertical sides. In both cases set $U=\log|8W(1-W)|$. Then $U\le0$
on the vertical sides and $U\ge\log 2\gg\ell$ at some point on the
horizontal midline. On the horizontal sides we have
$U\le C_{\eps_0}(\ell+\log(2+M_G))$ by \eqref{eq:branch}, using also
the polynomial growth of the fixed $q$ when $k_1=k_2$.

Applying \eqref{eq:major} to the subharmonic functions just constructed
gives
\[
 \ell\ll_{K,\eps_0} e^{-S}(\ell+\log(2+M_G)).
\]
For sufficiently small $g$ we can absorb the term involving $\ell$ on
the right into the left-hand side, obtaining
$\log(2+M_G)\ge c_{K,\eps_0}e^S\ell$. By \eqref{eq:gauss}, after
decreasing $c>0$ if necessary, we have
\begin{equation}\label{eq:probup}
 Q(2r+g,\eps)\le \exp\{-\exp(c e^S\ell)\}=\ext(S+\log\ell+\log c).
\end{equation}
This proves the upper bound in Proposition~\ref{prop:pair}.

\Needspace{5\baselineskip}
\section{Duality and prime estimates for the lower bound}\label{sec:dual}

To prove the lower bound we shall use a finite Euler product over primes
up to $e^L$. The key is to keep $L\ll_K e^{S_r}\ell$. We must therefore
fix the small primes before choosing $L$, with a cutoff that remains
uniform as the gap shrinks.

\subsection{Coefficients in the closed unit disk}
Let $E=K_1\cup K_2$ be the union of the two original closed disks. Set
\[
 \xi=\eps/64,\qquad
 H_j(s)=\log j+\sum_{p\le e^A}\Log(1-p^{-s}),\qquad
 H|_{K_j}=H_j,\qquad H_0=3e^A .
\]
Here $A\ge1$, and we shall set the phases of all primes up to $e^A$ equal
to $1$. Each $H_j$ is holomorphic in $\Rea s>1/2$ and satisfies
$|H_j|\le H_0$ there, since $|\Log(1-p^{-s})|\le-\log(1-2^{-1/2})<2$.
Take $L\ge2A$. To obtain
\begin{equation}\label{eq:approx}
 \left\|H-\sum_{e^A<p\le e^L} z_p p^{-s}\right\|_E\le \xi,\qquad |z_p|\le1 ,
\end{equation}
it suffices to show that every complex Borel measure $\mu$ on $E$ of total
variation $1$ satisfies
\begin{equation}\label{eq:dual}
 \left|\int_E H\,\dd\mu\right|
 \le \xi+\sum_{e^A<p\le e^L}|I_\mu(\log p)|,\qquad
 I_\mu(u)=\int_E e^{-su}\,\dd\mu(s).
\end{equation}
Indeed, in $C(E;\C)$ viewed as a real Banach space, these finite sums
form a compact convex set. Its sum with the closed ball of radius $\xi$
is closed and convex. If $H$ lay outside this sum, the Hahn--Banach
separation theorem and the Riesz representation theorem would give a
separating functional $\Rea\int_E f\,\dd\mu$, normalized so that
$\|\mu\|_{\rm TV}=1$. Its supremum over the closed convex set is precisely
the right-hand side of \eqref{eq:dual}, a contradiction.

If the prime sum on the right is at least $H_0$, the inequality holds
automatically. We may thus restrict attention to measures satisfying
\begin{equation}\label{eq:test}
 \sum_{e^A<p\le e^L}|I_\mu(\log p)|<H_0 .
\end{equation}

\subsection{From samples at primes to a uniform bound on an interval}
Put $\sigma_*=1-m/4$. The next lemma uses polynomial approximation of
entire functions of exponential type. For related estimates on projections
of prime sums in joint universality, see \cite{qual}.

\begin{lem}\label{lem:prime}
There exists $A_0$, depending only on $K$, such that if $A\ge A_0$,
$L\ge2A$, and $0<g\le r$, then \eqref{eq:test} implies
\[
 |I_\mu(u)|\le H_0 e^{-\sigma_* u}\qquad(A\le u\le L).
\]
\end{lem}
\begin{proof}
Take $[u,2u]\subset[A,L]$, write $J(y)=e^{\sigma_*y}I_\mu(y)$, and set
$M_u=\max_{[u,2u]}|J|$. Fix $C_0=16(2+|s_0|+5r)$ and put
$n=\lfloor C_0u\rfloor$. Truncating the Taylor series of
$e^{(\sigma_*-s)y}$ at degree $n$ and integrating against $\mu$ gives
a polynomial $P$. Since $|(\sigma_*-s)y|\le C_0u/8$, a lower bound for
the factorial and a comparison of successive terms give
\[
 \max_{[u,2u]}|J-P|
 \le 2\left(\frac{e C_0u}{8(n+1)}\right)^{n+1}<1/16
\]
for all sufficiently large $u$.

If $M_u<1$ there is nothing to prove. Otherwise Markov's polynomial
inequality gives
$\norm{P'}{[u,2u]}\le 2n^2\norm{P}{[u,2u]}/u\le3C_0^2 u M_u$.
For complex coefficients, at each point we first rotate $P$ to make its
derivative real there and then apply the real inequality to the real part.
Set $\gamma=1/(16C_0^2)$. Starting at a point where $|J|$ attains its
maximum, take a subinterval $[w,w+\gamma/u]$ extending toward the more
distant endpoint. The derivative bound and the two approximation errors
give $|J|\ge M_u/2$ throughout this subinterval.

Write $h=\gamma/u$. By Dusart's estimate~\cite[Theorem~5.2]{dusart},
for sufficiently large $u$ we have
\[
 \vartheta(e^{w+h})-\vartheta(e^w)
 \ge e^w\left(h-\frac{0.2(1+e^h)}{u^2}\right)\ge e^w h/2 .
\]
Since $w+h\le2u$, the half-open interval $(e^w,e^{w+h}]$ contains at
least $\gamma e^w/(4u^2)$ primes. All of them occur in \eqref{eq:test},
even when $w=A$. Hence
\[
 H_0>\sum_{e^A<p\le e^L}|I_\mu(\log p)|
 \ge M_u\,\frac{\gamma}{8e u^2}\,e^{(1-\sigma_*)u}\ge M_u
\]
provided $A_0$ is sufficiently large. The intervals $[u,2u]$ under
consideration cover $[A,L]$, which proves the lemma.
\end{proof}

\subsection{The truncated Cauchy transform}
Define
\begin{equation}\label{eq:cauchy}
 F(w)=\int_E\frac{\dd\mu(s)}{s-w},\qquad
 F_L(w)=\int_0^L e^{wu}I_\mu(u)\,\dd u,\qquad
 R_L(w)=F(w)-F_L(w) .
\end{equation}
The function $F_L$ is entire. Fix $A\ge A_0$, $L\ge2A$, and sufficiently
small $0<g\le r$. From here through Lemma~\ref{lem:entry}, we need only
$\|\mu\|_{\rm TV}=1$, $H_0\ge e^{A/2}$, and
$|I_\mu(u)|\le H_0e^{-\sigma_*u}$ on $[A,L]$. Lemma~\ref{lem:prime}
supplies this last bound under \eqref{eq:test}. Put
$\Omega=\{z:|\Ima z|<r+m/4\}$. For $z\in\Omega$ we have
$\Rea s(z)\le\sigma_*-m/2$. Using
$|I_\mu(u)|\le e^{-(\sigma_0-r)u}$ on $[0,A]$ and the stated bound
on $[A,L]$, we obtain
\begin{equation}\label{eq:FL}
 |F_L(s(z))|\le 2(e^{A/2}-1)+2H_0/m\ll_K H_0 .
\end{equation}
Set $B_0=r+m/8$. If $|z-\ii B_0|\le m/16$, then
$\Rea s(z)\le\min_E\Rea s-m/16$. Extending the integral defining $F_L$
to infinity therefore gives $F$ at $s(z)$, whence
\begin{equation}\label{eq:seed}
 |R_L(s(z))|\le(16/m)e^{-mL/16}\qquad(|z-\ii B_0|\le m/16).
\end{equation}

Take the two rectangles with real parts in $[-3r,0]$ and $[0,3r]$,
respectively, and imaginary parts in $[-B_0,B_0]$. Let $\Gamma_1,\Gamma_2$
be the images under $s(z)$ of their positively oriented boundaries.
Both curves lie in $\Rea s>1/2$, and each $\Gamma_j$ encloses $K_j$ alone.
Cauchy's formula and the fact that $F_L$ is entire give
\begin{equation}\label{eq:loops}
 \int_E H\,\dd\mu=-\frac1{2\pi\ii}\sum_{j=1}^2
     \int_{\Gamma_j} H_j(w) R_L(w)\,\dd w .
\end{equation}
The minus sign comes from the denominator $s-w$ in \eqref{eq:cauchy}.
The two contours traverse their common side in opposite directions.
Section~\ref{sec:construct} estimates their contributions separately.
In Section~\ref{sec:phasevolume} we combine them before estimating
the difference $H_1-H_2$.

\section{Propagating exponential bounds to the perpendicular bisector}\label{sec:construct}

For Proposition~\ref{prop:cutoff} we may restrict to measures satisfying
\eqref{eq:test}. The next two lemmas apply more generally under the
transform bound used in \eqref{eq:FL}. Set $R=r+g^2$ in \eqref{eq:bipolar}.
The measure $\mu$ is still supported on the original closed disks, so its
support is disjoint from the image of the closed rectangle $\mathscr R$.

\Needspace{5\baselineskip}
\subsection{Normalization and uniform bounds at the entrances}
\begin{lem}\label{lem:normalize}
In the part of the strip $\Omega$ exterior to the two original closed
disks, there is a nonvanishing holomorphic function $W_g$ such that
\[
 V_g(z)=\frac{gR_L(s(z))}{C_K H_0 W_g(z)},\qquad |V_g(z)|\le1,\qquad |W_g(z)|\ge1 .
\]
On the common side $z=\ii y$, $|y|\le B_0$, of the two rectangles we
also have $|W_g(z)|\ll_K1$.
\end{lem}
\begin{proof}
Pull $\mu$ back to the $z$-plane. On each original disk, decompose its
real and imaginary parts into positive and negative parts. This gives
at most eight positive measures $\nu_j$, each of mass at most $1$.
Let $c_j\in\{-c_*,c_*\}$ be the corresponding center and define
\[
 J_j(z)=\int \frac{z-c_j}{z-u}\,\dd\nu_j(u),\qquad
 W_g(z)=\prod_j(1+gJ_j(z)).
\]
The integrand is $1/(1-(u-c_j)/(z-c_j))$ and has real part greater
than $1/2$. Thus $\Rea J_j\ge0$, and the modulus of each factor is at
least $1$ and at least $g|J_j|$. Since $s(u)-s(z)=\ii(u-z)$, we have
\[
 F(s(z))=\ii\sum_j \alpha_j\,\frac{J_j(z)}{z-c_j},
 \qquad \alpha_j\in\{1,-1,\ii,-\ii\}.
\]
It follows that $g|F(s(z))|\le(8/r)|W_g(z)|$. Together with
\eqref{eq:FL} this gives the first set of bounds. On the common side,
$|z-u|\ge g/2$. The identity $(z-c_j)/(z-u)=1+(u-c_j)/(z-u)$ therefore
gives $|J_j|\le1+2r/g$ and $|W_g|\le(1+g+2r)^8$.
\end{proof}

\begin{lem}[Propagation over a fixed distance]\label{lem:entry}
For all sufficiently small $g$, we have the uniform bound
\begin{equation}\label{eq:outer}
 |R_L(s(z))|\le C_K H_0\exp(-c_K L).
\end{equation}
Here $z$ ranges over two sets. The first consists of the images of
the middle segments $Y=\pm H_R$, $|X|\le1/2$, of the horizontal sides
of $\mathscr R$ (the heavy segments in Figure~\ref{fig:strip}).
The second consists of the boundaries of the two
rectangles used in \eqref{eq:loops}, with the portion of their common
side parametrized by $X=0$ in $\mathscr R$ removed.
\end{lem}
\begin{proof}
Let $E_0$ be the union of the two tangent closed disks of radius $r$
centered at $\pm r$. By \eqref{eq:bipolar}, as $g\downarrow0$ the two
parametrized arcs corresponding to the middle segments converge uniformly
to
\[
 z_\pm(X)=\frac{2r}{X\mp\ii\beta},\qquad |X|\le1/2 .
\]
For each $\nu=\pm1$ we have
\[
 |z_\pm(X)-\nu r|^2-r^2
   =\frac{4r^2(1-\nu X)}{X^2+\beta^2}>0 .
\]
Thus the arcs stay a fixed positive distance from $E_0$. The parametrized
portion of the common side has half-length
$b_R\cot(\beta t/2)\to 2r/\beta>0$, so both remaining end segments also
stay a fixed positive distance from $E_0$. The choice of $3r$ and $B_0$
ensures the same for the other three sides of each rectangle.

The open set $\Omega\setminus E_0$ is connected, since one can pass
around the disks on either side. For all sufficiently small $g$, the
arcs and segments above lie in a fixed compact subset of this open set.
We can cover this compact set by finitely many chains of disks starting
in the disk of \eqref{eq:seed} such that the concentric disks of four
times the radius still lie in the open set. Indeed, join each point of
the compact set to the center of the initial disk by a polygonal path.
By compactness of the path, we may choose a common radius along it small
enough that the first disk has radius at most $m/16$ and every
fourfold enlargement stays inside the open set. Space successive centers
at most one radius apart. The interiors of the final disks cover the
compact set, so we may take a finite subcover.

As the two original closed disks in the $z$-plane tend to $E_0$, the
finitely many enlarged disks remain a uniform positive distance from the
actual support. Hence \eqref{eq:FL} gives $|R_L|\le C_KH_0$ there.
Apply Hadamard's three-circles theorem at each step with radii $d,2d,4d$,
where $d$ is the radius along the chain. If the normalized bound on one
disk is $\exp(-cL)$, the bound on the next is at most $\exp(-cL/2)$.
The chain lengths are independent of $g$, which proves \eqref{eq:outer}.
\end{proof}

\subsection{Integration along the bisector and the prime cutoff}
\begin{prop}\label{prop:cutoff}
Suppose that $A\ge A_0$. With
\begin{equation}\label{eq:L}
 L=C_K e^{S_R}\bigl(A+\log(1/\xi)\bigr),\qquad R=r+g^2 ,
\end{equation}
there exist coefficients satisfying \eqref{eq:approx}, provided $C_K$ is
sufficiently large. The constant can be chosen independently of $g,A,\xi$.
\end{prop}
\begin{proof}
Each factor of $W_g$ in the denominator in Lemma~\ref{lem:normalize}
has real part at least $1$. Since the auxiliary radius strictly exceeds
$r$, the function $V_g$ is holomorphic in a neighborhood of the image
of the closed rectangle $\mathscr R$, even if $\mu$ has atoms on the
boundaries of the original disks. If $V_g$ vanishes identically on this
image, the integral over the central segment of the common side vanishes.
Otherwise, with $\log0=-\infty$, \eqref{eq:outer} gives
$\log|V_g|\le-c_K L$ at both entrances once $L$ exceeds a fixed constant.
On the rest of the boundary we have $\log|V_g|\le0$. Applying
\eqref{eq:minor} to the resulting subharmonic function on $\mathscr R$
and using the bound for $W_g$ on the common side gives
\begin{equation}\label{eq:axis}
 |R_L(s(z))|\le\frac{C_K H_0}{g}
   \exp\{-B\cosh(\omega Y)\},\qquad B=c_K L e^{-S_R},\quad X=0 .
\end{equation}

Take $B\ge1$. On the common side $|\dd s|=|\dd z|$. On its central
portion $|Y|\le\pi/(2t)$ we have
\begin{equation}\label{eq:jac}
 |\dd z|=\frac{b_R t}{2\cos^2(tY/2)}\,\dd Y\le C_K g\,\dd Y ,
\end{equation}
since $b_Rt=R t\sinh t=O_K(g)$. The factor $g$ in \eqref{eq:jac}
exactly cancels the denominator $g$ in \eqref{eq:axis}. Thus this portion
contributes to $\int |R_L|\,|\dd s|$ at most
\[
 C_KH_0\int_{\R} e^{-B\cosh(\omega Y)}\,\dd Y\ll_K H_0e^{-B},
\]
where we used $\cosh u\ge1+u^2/2$. On $\pi/(2t)\le|Y|\le H_R$ we have
$\cosh(\omega Y)\ge\tfrac12\exp(S_R/2)$, and the images of these two
segments have total length at most $2B_0$. Their contribution is at most
\[
 C_K H_0g^{-1}\exp\{-\tfrac12 B e^{S_R/2}\}\ll_K H_0 e^{-B}.
\]
This estimate is uniform for $B\ge1$, since
$\tfrac12 e^{S_R/2}-1\ge\log(1/g)$ for small $g$. Lemma~\ref{lem:entry}
covers the remaining portions of the contours.

Substituting these estimates into \eqref{eq:loops} and using
$|H_j|\le H_0$, we obtain
\[
 \left|\int_E H\,\dd\mu\right|
 \le C_K H_0^2\exp\{-c_K L e^{-S_R}\}.
\]
Since $H_0=3e^A$, we can choose the constant in \eqref{eq:L} large enough
that $L\ge2A$, $B\ge1$, and the last bound is at most $\xi$. Hence
every measure satisfying \eqref{eq:test} satisfies \eqref{eq:dual}. The other
measures already satisfy this inequality, so the conclusion follows by
convex separation.
\end{proof}

\Needspace{5\baselineskip}
\subsection{From complex coefficients to unit phases}
\begin{proof}[Proof of the lower bound in Proposition~\ref{prop:pair}]
Set
\[
 D_0=\frac{2(r+m/2)^2}{(m/2)^2},\qquad
 U_A=\frac{2e^{-(2a-1)A}}{2a-1}.
\]
Choose $A\ge A_0$ so that $U_A\le\xi^2/(4D_0)$. Since $a>1/2$, we
can do this with $A\ll_K\ell$, and we have $\sum_{n>e^A}n^{-2a}\le U_A$.
Choose $L$ and $z_p$ by Proposition~\ref{prop:cutoff} and write $P_*=e^L$.

For $e^A<p\le P_*$ choose independent unit phases $\omega_p$ with
$\E\omega_p=z_p$. For instance, if $z_p=\rho e^{\ii\theta}$, let $\omega_p$
take the values $\pm e^{\ii\theta}$ with probabilities $(1\pm\rho)/2$,
respectively. Put
$V(s)=\sum_{e^A<p\le P_*}(\omega_p-z_p)p^{-s}$. By independence and
$\E|\omega_p-z_p|^2\le1$, we have $\E|V|^2\le U_A$ pointwise on $K^+$
and $K^++\ii v$. Applying \eqref{eq:area} on each disk and adding gives
\begin{equation}\label{eq:round}
 \E\norm VE^2\le D_0 U_A\le\xi^2/4 .
\end{equation}
The two enlarged disks may overlap. We are estimating the holomorphic
random difference $V$, and we use the piecewise defined target $H$ only
on the original disks. Thus we can fix a choice of unit phases for which
$\norm VE<\xi$. For $p\le e^A$ set $\omega_p=1$.

In the original random model, require each $X_p$ with $p\le P_*$ to lie
on the arc centered at $\omega_p$ with angular half-width $\xi/(4P_*)$.
For any $s\in E$, the derivative of the logarithm of a single Euler factor
with respect to its phase angle has modulus at most $(p^a-1)^{-1}<3$,
so the total change is less than $\xi$. The terms of degree two and
higher for $p>e^A$ satisfy
\[
 \sum_{p>e^A}\sum_{k\ge2}\frac{p^{-ka}}k\le4 U_A<\xi .
\]
The tail $\sum_{p>P_*}X_pp^{-s}$ is independent of the event specified
by the arcs. As in \eqref{eq:round}, the second moment of its maximum
modulus on $E$ is at most $\xi^2/4$. Hence with conditional probability
at least $3/4$ this maximum is less than $\xi$.

Adding the five errors from \eqref{eq:approx}, rounding to unit phases,
varying the phases within the arcs, the higher powers, and the tail gives
$\norm{G-\log j}{K_j}\le5\xi$. Since $2(e^{5\xi}-1)<\eps$, we obtain
\begin{equation}\label{eq:phase}
 Q(v,\eps)\ge\frac12\left(\frac{\xi}{4\pi P_*}\right)^{\pi(P_*)}
 \ge\frac12\left(\frac{\xi}{4\pi P_*}\right)^{P_*}.
\end{equation}
By \eqref{eq:L} and \eqref{eq:scale}, $\ell\ll_K L\ll_K e^{S_r}\ell$.
Consequently,
\[
 \log(1/Q)\le\log2+e^L\bigl(L+\log(4\pi/\xi)\bigr),\qquad
 \log_2(1/Q)\le L+O_K(\log L).
\]
The upper bound \eqref{eq:probup} and the lower bound \eqref{eq:phase}
ensure that $0<Q<e^{-1}$ uniformly for sufficiently small $g$. Taking
one more logarithm gives $\trilog(Q)\le S_r+\log\ell+O_K(1)$, which is
the left-hand inequality in \eqref{eq:pair}. Together with
\eqref{eq:probup}, this proves the proposition.
\end{proof}

\section{Time averaging and the exact constant}\label{sec:end}
\subsection{From a single pair of disks to the average probability}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Corollary~\ref{cor:drift} gives the existence of the limit and the
criterion for positivity. Take $0<\delta<r$ with $2\delta\le g_0$ and
put $b=r+\delta$. For $1\le u\le2$ we have $Q(bu,\eps)=0$ whenever
$bu\le2r$. The change of variables $g=bu-2r$ gives the exact identity
\begin{equation}\label{eq:time}
 D_\infty(\delta,\eps)=\frac1{r+\delta}\int_0^{2\delta}Q(2r+g,\eps)\,\dd g .
\end{equation}
Set $M_\delta=A_r/\sqrt{2\delta}+\log\ell$. By \eqref{eq:scale} and
Proposition~\ref{prop:pair}, $Q(2r+g,\eps)\le\ext(M_\delta-C)$ throughout
$0<g\le2\delta$. On the other hand, for $2\delta-\delta^2\le g\le2\delta$
the mean value theorem gives
\[
 0\le \frac{A_r}{\sqrt g}-\frac{A_r}{\sqrt{2\delta}}\le C_K\sqrt\delta .
\]
Hence $Q(2r+g,\eps)\ge\ext(M_\delta+C)$ on this interval. Increasing
$C=C(K,\eps_0)$ if necessary, we obtain
\begin{equation}\label{eq:avgpair}
 \frac{\delta^2}{r+\delta}\ext(M_\delta+C)
 \le D_\infty(\delta,\eps)
 \le\frac{2\delta}{r+\delta}\ext(M_\delta-C).
\end{equation}
The lower bound uses only a uniform estimate on an interval of positive
length at the right endpoint. We have made no monotonicity assumption
on the probability as a function of the relative shift.

Let $p_\delta$ denote either of the two length factors in
\eqref{eq:avgpair}. For $y=M_\delta\pm C$ we have
\[
 \log\frac1{p_\delta\ext(y)}=\exp(\exp y)+O_K(\log(1/\delta)).
\]
Since $\ell\ge\log 2$, the main term dominates the error uniformly.
Taking two more logarithms gives $y+o(1)$. As $\trilog$ is decreasing,
\eqref{eq:avgpair} yields
\[
 \trilog(D_\infty)=M_\delta+O_{K,\eps_0}(1)
  =\frac{\pi^2\sqrt r}{2\sqrt{2\delta}}+\log_2(1/\eps)+O_{K,\eps_0}(1).
\]
At fixed accuracy $\eps$, multiplying by $\sqrt\delta$ and passing to
the limit gives \eqref{eq:constant}.
\end{proof}

\subsection{Finite-height consequences}
\begin{cor}\label{cor:finite}
Suppose that $0<\eps<1/2$ and $0<\delta=|\lambda_T|-r\le \delta_0$,
where $\delta_0$ is sufficiently small. Put
\[
 \mathcal E_T(\eps)=C'_K\min\{(\log T)^{-\kappa/3},\,\eps^{-2}(\log T)^{-\kappa}\}.
\]
For all sufficiently large $T$ and any $0<d\le\delta$ we have
\begin{equation}\label{eq:height}
 D_T(\eps)\ge\frac{d}{r+\delta}
 \exp\!\left\{-(1/\eps)^{\exp(A_r/\sqrt{2\delta-d}+C)}\right\}
 -\mathcal E_T(\eps).
\end{equation}
Here $C,C'_K,\delta_0$ depend only on $K$. The choice $d=\delta$ retains
an interval of length $\delta$. Taking $d=\delta^2$ and increasing $C$
gives
\[
 D_T(\eps)\ge
 \frac{\delta^2}{r+\delta}
 \exp\!\left\{-(1/\eps)^{\exp(C_r/\sqrt\delta+C)}\right\}
  -\mathcal E_T(\eps).
\]
We also have $D_T(\eps)\le 2\delta/(r+\delta)$. When the right-hand side
of the lower bound is negative, this estimate alone gives only the trivial
lower bound $0$.
\end{cor}
\begin{proof}
Since $|\lambda_T|=r+\delta<1$, we have $M=T$ in
Proposition~\ref{prop:finite}. Equation~\eqref{eq:transfer} and
monotonicity in the tolerance give one error bound. Taking $h=\eps/4$
in \eqref{eq:sandwich} gives a second bound with the same main term.
Using the smaller error and the symmetry in the drift, we obtain
\[
 D_T(\eps)\ge I(|\lambda_T|,3\eps/4)-\mathcal E_T(\eps) .
\]
Restrict the integral in \eqref{eq:time} to $2\delta-d\le g\le2\delta$
and apply \eqref{eq:pair} and \eqref{eq:scale} with accuracy
$3\eps/4\le3/8$. Since $\log(4/(3\eps))\le 2\ell$, we can absorb the
constant factor into $C$. Expanding $\ext$ gives \eqref{eq:height}.
For $d=\delta^2$ we have
$A_r/\sqrt{2\delta-\delta^2}=C_r/\sqrt\delta+O_K(\sqrt\delta)$. The
upper bound follows directly from the necessary condition
$|\eta_T|\tau>2r$.
\end{proof}

\begin{cor}[Relative comparison at varying accuracy]\label{cor:relvary}
Let $\delta_T=|\lambda_T|-r\to0^+$ and $0<\eps_T\le\eps_0<1/2$.
If
\begin{equation}\label{eq:relvary}
 \log_4 T-A_T-\log_2(1/\eps_T)\longrightarrow+\infty ,
\end{equation}
then $D_T(\eps_T)/I(|\lambda_T|,\eps_T)\to1$.
\end{cor}
\begin{proof}
Set $I_T=I(|\lambda_T|,\eps_T)$. The uniformity in \eqref{eq:sharp}
gives
\[
 \trilog(I_T)=\frac{C_r}{\sqrt{\delta_T}}+\log_2(1/\eps_T)+O_{K,\eps_0}(1).
\]
By \eqref{eq:relvary}, $\exp(\trilog(I_T))=o(\log_3 T)$, so
\[
 \log(1/I_T)=\exp(o(\log_3 T))=o(\log_2 T).
\]
Thus $(\log T)^{-\kappa/3}=o(I_T)$, and Proposition~\ref{prop:finite}
yields $D_T(\eps_T)=I_T(1+o(1))$.
\end{proof}

\subsection{Three contributions to the leading constant}
The normalized rectangle has width $2$, so its first transverse frequency
is $\pi/2$. The distance from either end to the horizontal midline is the
half-height $\pi/t_R-\beta$. The contributions from the two ends add in
the hyperbolic cosine. This gives the leading constant $\pi^2\sqrt r/2$
for a single pair of disks. The largest gap in \eqref{eq:time} is
$2\delta$, so time averaging introduces an additional factor of
$1/\sqrt2$. For example, when $r=1/10$ the limit is
$\pi^2/(4\sqrt5)\approx1.1034553$.

For fixed $\eps$, the condition
$\liminf_{T\to\infty}\sqrt{\delta_T}\log_4 T>C_r$
suffices for \eqref{eq:relvary}. Equality in the scaled condition is
also compatible with \eqref{eq:relvary}. For example, take
$A_T=\log_4 T-\sqrt{\log_4 T}$ and $\eta_T=(r+\delta_T)/T$.
The fixed-accuracy second term will give a further improvement of the
relative comparison in Corollary~\ref{cor:secondjoint}.

\section{The second-order term at fixed accuracy}\label{sec:second}

Fix $0<\eps<1/2$ throughout. Identifying the bounded remainder in Section~\ref{sec:end} requires us to answer two questions. How much influence do the outer boundary values exert at the closest points of the two circles? How rapidly must a holomorphic function grow in order to take values in the prescribed target on each side? Separating these questions allows us to express the second-order constant in terms of a fixed Dirichlet problem and an extremal problem for entire functions that depends only on $\eps$.

\subsection{Definition of the constants}
In the $z$-coordinate of Section~\ref{sec:geometry}, write $s_m=s_0+\ii v/2$, $s=s_m+\ii z$,
$\sigma(z)=\sigma_0-\Ima z$, and $\omega=\pi/2$. Let $h_0$ be the bounded harmonic function on
\[
 \mathcal D_0=\{1/2<\sigma(z)<1\}
 \setminus\bigl(\{|z+r|\le r\}\cup\{|z-r|\le r\}\bigr)
\]
with boundary values $0$ on the two circles and $1-\sigma(z)$ on the two lines. We establish existence, uniqueness, and boundary regularity below. For $\beta$ as in \eqref{eq:rect}, set
\begin{equation}\label{eq:geomcoeff}
 a_\pm=e^{\omega\beta}\int_{-1}^{1}
 h_0\left(\frac{2r}{X\mp\ii\beta}\right)\cos(\omega X)\,\dd X,
 \qquad \Gamma_K=2\sqrt{a_+a_-}.
\end{equation}
Both integrals are strictly positive. The coefficients $a_\pm$ depend only on $\sigma_0$ and $r$ and are independent of the choice of $\beta$ once it is sufficiently large.

To avoid confusion with the Riemann zeta function, we denote a point in the limiting plane by $\zeta_*=X+\ii Y$. The variables here refer to the limit. At positive gap we distinguish linear coordinates from bipolar coordinates in \eqref{eq:localcoords} below. Define
\[
 \Pi_1=\{X\le-1\},\qquad \Pi_2=\{X\ge1\},\qquad
 \mathcal B_j(x)=\{\Log w:|w-j|\le x\}\quad(j=1,2),
\]
\[
 p(\zeta_*)=
 \begin{cases}
 \cos(\omega X)\cosh(\omega Y),& |X|<1,\\
 0,&|X|\ge1 .
 \end{cases}
\]
For $0<x<1/2$ the images $\mathcal B_j(x)$ under the principal logarithm are strictly convex compact sets. Indeed, $f(u)=\Log(j+xu)$ is univalent in a neighborhood of the closed unit disk, and $\Rea(1+uf''/f')=\Rea(j/(j+xu))>0$, so the tangent angle increases strictly along the image of the unit circle. Set
\begin{equation}\label{eq:univtype}
 \Theta_\eps=\inf\left\{q\ge0:
 \begin{array}{l}
 \text{there exists an entire function } f \text{ with}\\
 f(\Pi_j)\subset\mathcal B_j(\eps)\ (j=1,2),\\
 |f(\zeta_*)|\le C_f\exp(q p(\zeta_*))\quad(\zeta_*\in\C)
 \end{array}\right\}.
\end{equation}
Neither the original disks nor the primes enter this definition. Section~\ref{sec:typeeval} gives finite-dimensional approximations and explicit two-sided bounds. First observe that in \eqref{eq:univtype} we can always take
$C_f=M_\eps=\max_{j,w\in\mathcal B_j(\eps)}|w|$.
Indeed, $f(\zeta_*)e^{-q\cos(\omega\zeta_*)}$ is bounded in the open strip $|X|<1$ and has modulus at most $M_\eps$ on both boundary lines. Apply the maximum principle on rectangles expanding toward both ends of the strip. By the argument proving \eqref{eq:major}, the contribution of the horizontal sides tends to zero. Thus, as soon as the admissible class is nonempty, a normal family argument shows that the infimum is attained. It is positive, since at $q=0$ Liouville's theorem would give a constant belonging to two disjoint sets.

\begin{thm}[Second-order limit]\label{th:second}
Under the hypotheses of Theorem~\ref{th:main}, for fixed $\eps$ we have
\begin{align}
 \lim_{g\downarrow0}\bigl\{\trilog(Q(2r+g,\eps))-S(g)\bigr\}
 &\color{cobalt}=\log\frac{\Theta_\eps}{\Gamma_K},\label{eq:secondq}\\
 \lim_{\delta\downarrow0}\left\{\trilog(D_\infty(\delta,\eps))-\frac{C_r}{\sqrt\delta}\right\}
 &\color{cobalt}=\log\frac{\Theta_\eps}{\Gamma_K}.\label{eq:secondd}
\end{align}
Both factors are finite and strictly positive. If we also subtract
$\log_2(1/\eps)$ as in \eqref{eq:sharp}, the limit in
\eqref{eq:secondd} is $\log\Theta_\eps-\log\Gamma_K-\log_2(1/\eps)$.
\end{thm}

\subsection{The limiting geometric coefficients}\label{sec:profile}
We use three choices of outer domain. The first is the infinite strip in the definition of $h_0$. For the second, we restrict this strip to the rectangle
$1/2+\alpha<\sigma(z)<1$, $|\Rea z|<D_1$, prescribing $1-\sigma(z)$ on the entire outer boundary. The third is the infinite strip $1/2-\alpha<\sigma(z)<1-\alpha$, with boundary value $1/2+\alpha$ on the left ($\sigma=1/2-\alpha$) and $0$ on the right. Here $0<\alpha<m/4$ and $D_1>3r+1$. From each domain we remove the closed disks of radius $R$ with $|R-r|\le g^2$ centered at $\pm c_*$ and prescribe zero boundary values on both circles. Denote the bounded harmonic solution by $h_g$. For each choice of outer domain we define $a_\pm$ by \eqref{eq:geomcoeff} using the corresponding limiting solution at $g=0$. We use the same notation for all three choices, although only the coefficients for the first occur in Theorem~\ref{th:second}.

We construct these bounded solutions by exhaustion with rectangles. On finite rectangles we prescribe continuous, piecewise defined boundary data, interpolating linearly on the artificial sides. Each boundary point admits an exterior disk meeting the closure of the domain only there. At a point of a removed circle we may take a smaller disk inside the removed one, tangent at that point. At the point of contact either removed disk allows this construction. These exterior disks give strict barriers. For uniform estimates we use the original circle. More precisely, if $q_0$ is its center and $d_0>0$ is fixed and sufficiently small, then in the part of the domain where $R<|z-q_0|<R+d_0$ we have
\[
 0\le h_g(z)\le
 \frac{\log(|z-q_0|/R)}{\log(1+d_0/R)} .
\]
The boundary value on the other disk is zero, so the estimate holds even where the two annuli overlap. Near either boundary line of an infinite strip, the difference from the prescribed value is bounded in modulus by a constant times the distance to that line. On the outer boundary of the rectangle of the second kind the data are the trace of the harmonic function $1-\sigma$. In a narrow strip along each side, we apply the same comparison to the difference between the solution and this function. To justify comparison on an infinite strip, we first add
$\nu\cos(\sigma(z)-3/4)\cosh(\Rea z)$ to the majorant and compare on finite rectangles. We then let the ends of the rectangles tend to infinity and finally let $\nu\downarrow0$. This also proves uniqueness. Interior compactness for bounded harmonic functions and the boundary estimates now give locally uniform convergence as $g\downarrow0$. The limiting solutions for the second and third domains likewise converge to $h_0$ as $\alpha\downarrow0$ and, for the rectangle, $D_1\to\infty$. Their coefficients therefore converge to those in \eqref{eq:geomcoeff}.

\begin{lem}[Coefficients of the first mode]\label{lem:profile}
Let $S=S(g)$ and use the coordinates of \eqref{eq:bipolar}--\eqref{eq:rect}. For any of the three fixed outer domains, uniformly for $|X|\le1$ and bounded $Y$, we have
\begin{equation}\label{eq:profile}
 e^S h_g(z)\ \longrightarrow\
 \Phi(X,Y)=\cos(\omega X)(a_+e^{\omega Y}+a_-e^{-\omega Y}).
\end{equation}
On $X=0$, $|Y|\le H_R$, we also have $h_g(z)\ge c e^{-S}\cosh(\omega Y)$, where $c>0$ may depend on the fixed outer domain.
\end{lem}
\begin{proof}
Write $H=H_R$ and $b_n(X)=\sin(n\omega(X+1))$. Denote by $d_{n,\pm}(g)$ the integral of the boundary values at $Y=\pm H$ against $b_n$ over $[-1,1]$. Since $\int_{-1}^1 b_n^2\,\dd X=1$, separation of variables gives
\[
 h_g(z)=\sum_{n\ge1} b_n(X)
 \frac{d_{n,+}(g)\sinh(n\omega(H+Y))
       +d_{n,-}(g)\sinh(n\omega(H-Y))}{\sinh(2n\omega H)} .
\]
The curves corresponding to the ends converge to $2r/(X\mp\ii\beta)$. Dominated convergence gives
$e^{\omega\beta}d_{1,\pm}(g)\to a_\pm$, and the strong maximum principle gives strict positivity of both limits. The coefficients are uniformly bounded, and $\omega H=S-\omega\beta+O_K(\sqrt g)$. For $|Y|\le H-1$ the sum of all modes of order at least two is $O(e^{-2\omega(H-|Y|)})$. This proves \eqref{eq:profile} and gives the uniform estimate
\[
 e^S h_g(z)=\Phi(X,Y)+o(1)e^{\omega|Y|}
\]
even for $|Y|\le 3\log(1/g)$. On $X=0$, $|Y|\le H-D_2$, the remainder is at most half the first term in modulus if we choose the fixed constant $D_2$ sufficiently large. In the $z$-plane the two remaining segments lie in a fixed compact subset of the outer domain at a uniformly positive distance from the tangent closed disks. There the solutions have a uniform positive lower bound. This proves the last assertion.
\end{proof}

Now magnify the gap using the linear coordinate $\zeta_*=2z/g$.
In the next formula $X,Y$ are the bipolar coordinates at positive gap.
For $W=X+\ii Y$ with $|W|\le 5\log(1/g)$ we have
$z=b_R\tanh(t_RW/2)$. Since $b_Rt_R=g+O_K(g^2)$, this gives
$2z/g=W+O_K(g(1+|W|)^3)$ uniformly for $|R-r|\le g^2$.
Expanding the inverse on the branch near zero gives
\begin{equation}\label{eq:localcoords}
 X+\ii Y=\frac2{t_R}\operatorname{artanh}\frac{g\zeta_*}{2b_R}
 =\zeta_*+O_K(g(1+|\zeta_*|)^3)
\end{equation}
for $|\zeta_*|\le 4\log(1/g)$. Thus the local limit in \eqref{eq:profile} is independent of $\beta$, which also proves the asserted independence in \eqref{eq:geomcoeff}. For the global growth condition extend $\Phi$ by zero outside the strip and put $Y_c=(2\omega)^{-1}\log(a_-/a_+)$. Then
\begin{equation}\label{eq:translate}
 \Phi(X,Y+Y_c)=2\sqrt{a_+a_-}\,p(X+\ii Y).
\end{equation}
Translation in $Y$ preserves both half-planes. Hence the critical parameter for the growth bound $e^{\lambda\Phi}$ is $\Theta_\eps/(2\sqrt{a_+a_-})$.

\section{Extracting an entire function from the probability upper bound}\label{sec:necess}
Write $Q_g=Q(2r+g,\eps)$ and
\[
 \rho_g=e^{-S(g)}\log_2(1/Q_g).
\]
By \eqref{eq:pair}, for fixed $\eps$ the quantity $\rho_g$ is bounded above and below by positive constants. Our goal is to prove that $\rho_g\to\Theta_\eps/\Gamma_K$. In this section we prove
\begin{equation}\label{eq:necess}
 \Theta_\eps\le\Gamma_K\liminf_{g\downarrow0}\rho_g .
\end{equation}
This will also show that the admissible class in \eqref{eq:univtype} is nonempty.

Fix any $\lambda>\liminf\rho_g$ and choose a sequence $g\downarrow0$ along which $\rho_g<\lambda$. Set
\[
 L=\lambda e^S,\qquad P=e^L .
\]
Along this sequence $Q_g>\exp(-P)$. Fix an outer rectangle of the second kind in Section~\ref{sec:profile}. We first seek a successful realization for which
\begin{equation}\label{eq:primegrowth}
 |G'(s)|\le C L^2 e^{(1-\Rea s)L}
\end{equation}
holds throughout the closed rectangle.

\subsection{The probability cost and the outer boundary}
The contribution of the primes $p\le P$ satisfies this bound for every realization, since
$\sum_{n\le P}(\log n)n^{-\sigma}\ll L^2 P^{1-\sigma}$ for $1/2+\alpha\le\sigma\le1$. For the remaining primes put
$T_L(s)=e^{L(s-1)}G'_{>P}(s)$. On a slightly larger fixed rectangle we still have $\sigma>1/2+\alpha/2$, and the independent centered summands admit bounds whose squares sum to at most
\[
 C e^{2L(\sigma-1)}
 \sum_{n>P}(\log n)^2 n^{-2\sigma}\le C_\alpha L^2 e^{-L}.
\]
As in the proof of \eqref{eq:gauss}, we apply Hoeffding's inequality and then the area mean-value inequality to the exponential. This gives
$\Prob(\sup|T_L|>L^2)\le C\exp(-cL^2e^L)<\exp(-P)$.
Thus a successful realization satisfying \eqref{eq:primegrowth} exists. We choose one such realization for each $g$ in the sequence.

With $A_j$ as in \eqref{eq:branch}, let $d=\log2$, $\gamma=d/(A_2-A_1)$, and $F(s)=\gamma(G(s)-A_1)$. Then $F(s)\in\mathcal B_j(\eps)$ on each $K_j$. This is immediate when the branch indices agree. When they differ, $|\gamma|\le d/(2\pi)$ and
\[
 |F(s)-\log j|\le \frac{d}{2\pi}\bigl(-\log(1-\eps/j)\bigr)
 <\log(1+\eps/j).
\]
The open disk centered at $\log j$ with radius $\log(1+\eps/j)$ lies in $\mathcal B_j(\eps)$. This normalization removes the discrepancy between the branches. Since the common branch index can be arbitrarily large, we estimate the derivative first.

\subsection{From the derivative to the function}
Take $R=r-g^2$. Cauchy's estimate gives $|F'|\le C_\eps g^{-2}$ on the two smaller disks. Let $h_g^-$ be the harmonic solution for the second outer domain with these disks removed. Using $|\gamma|\le1$ and \eqref{eq:primegrowth} in the maximum principle for $\log|F'|$, we find that
\begin{equation}\label{eq:derprop}
 \log|F'(s_m+\ii z)|\le L h_g^-(z)+O(\log L+\log(1/g))
\end{equation}
outside the smaller disks in the rectangle. The additive error diverges, so this estimate alone does not give a normal family at the center.

Return to the bipolar coordinates for $R=r$ and put $Y_0=2\log(1/g)$. On each line $Y=\pm Y_0$, integrate horizontally from the nearer vertical side to $X$. At the starting point $F$ is bounded, the path in the $s$-plane has length $O_K(g)$, and $\cos(\omega X)$ increases monotonically along the path. By \eqref{eq:localcoords}, the coordinates for the smaller disks and those for the original disks differ by $O_K(g(1+Y_0)^3)=o(1)$. Lemma~\ref{lem:profile} and the uniform estimate in its proof show that the maximum of $L h_g^-$ along the path is at most
$\lambda\Phi(X,\pm Y_0)+o(e^{\omega Y_0})$, where $\Phi$ corresponds to the second outer domain. Since $\log L=O_K(g^{-1/2})=o(e^{\omega Y_0})$, it follows that
\[
 \log(|F|/M_\eps)\le \lambda\Phi(X,\pm Y_0)+o(e^{\omega Y_0}).
\]
On the rectangle $|X|\le1$, $|Y|\le Y_0$, we now make a second comparison, this time for $\log(|F|/M_\eps)-\lambda\Phi$. For this comparison only, use the harmonic expression on the right of \eqref{eq:profile} in a neighborhood of the closed rectangle. The zero extension is reserved for the global growth bound. The resulting subharmonic function is nonpositive on the vertical sides and bounded above by $o(e^{\omega Y_0})$ on the horizontal sides. Using $B_+$ from Lemma~\ref{lem:harmonic} with half-height $Y_0$, we obtain, uniformly on every fixed range $|Y|\le Y_1$,
\begin{equation}\label{eq:sharpF}
 |F|\le M_\eps\exp\{\lambda\Phi(X,Y)+o(1)\}.
\end{equation}
This second comparison removes the divergent error in \eqref{eq:derprop} while preserving the coefficient of the first mode.

Consider the functions $F(s_m+\ii g\zeta_*/2)$ in the $\zeta_*$-plane. On a neighborhood of any given compact set they are holomorphic for all sufficiently small $g$. We already have a uniform bound inside the two disks, and \eqref{eq:localcoords} and \eqref{eq:sharpF} control the remaining points. Passing to a diagonal subsequence gives an entire limit. Every compact subset of either open half-plane $X<-1$ or $X>1$ eventually lies in the corresponding rescaled disk. Since the target sets are closed, continuity shows that the limit maps $\Pi_j$ into $\mathcal B_j(\eps)$. Its growth in the strip is bounded by $M_\eps e^{\lambda\Phi}$. By \eqref{eq:translate},
$\Theta_\eps\le 2\lambda\sqrt{a_+a_-}$. Letting the outer rectangle expand to the first strip and then letting $\lambda\downarrow\liminf\rho_g$ proves \eqref{eq:necess}.

\section{A square-sum constraint on the prime coefficients}\label{sec:energy}

To prove the reverse inequality we need the correct boundary value on the left of the critical strip. Discarding all primes larger than $e^L$ would lose this information. We therefore control both the maximum modulus of the coefficients and the sum of their squared moduli. Fix
$\lambda>\Theta_\eps/\Gamma_K$ and again put $L=\lambda e^{S(g)}$, $P=e^L$. For sufficiently large $A$, define
\begin{equation}\label{eq:energy}
 G_A(s)=-\sum_{p\le e^A}\Log(1-p^{-s}),\qquad
 \mathcal C_{A,L}=\left\{
 \sum_{p>e^A}z_p p^{-s}:\ |z_p|\le1/2,\quad \sum_{p>e^A}|z_p|^2\le P\right\}.
\end{equation}
For fixed parameters, $\mathcal C_{A,L}$ is a compact convex subset of $C(E;\C)$. Indeed, from any sequence we can extract a subsequence along which every coefficient converges. Fatou's lemma gives the square-sum bound for the limiting coefficients, and the Cauchy--Schwarz inequality controls the tails uniformly on $E$.

\begin{prop}[Approximation with a margin of error]\label{prop:slack}
Let $\eps_n\uparrow\eps$ with $0<\eps_n<\eps$, and let $A_n\to\infty$. For any such prescribed sequences there is a fixed $n$ such that for every sufficiently small $g>0$ some $U\in\mathcal C_{A_n,L}$ satisfies
\begin{equation}\label{eq:slack}
 G_{A_n}(s)+U(s)\in\mathcal B_j(\eps_n)\qquad(s\in K_j,\ j=1,2).
\end{equation}
\end{prop}

\subsection{Separating measures and two weights}
Suppose the proposition is false. For each $n$ choose $g=g_n$ for which the approximation fails, taking $g_n\downarrow0$ so rapidly that $g_ne^{10A_n}\to0$. We suppress the subscript and write $A=A_n$. Strict separation of the compact convex set in \eqref{eq:energy} from the translated closed convex target set gives a complex measure $\mu=\mu_n$ of total variation $1$ such that, for every continuous $V$ with $V(s)\in\mathcal B_j(\eps_n)$ on $K_j$,
\begin{equation}\label{eq:enSep}
 \Rea\int_E(V-G_A)\,\dd\mu
 \ \ge\ \sup_{U\in\mathcal C_{A,L}}\Rea\int_E U\,\dd\mu .
\end{equation}
The right-hand side is nonnegative, and the choice $V|_{K_j}=\log j$ shows that it is at most $C e^A$. We return to the notation $I_\mu,F,F_L,R_L$ of \eqref{eq:dual} and \eqref{eq:cauchy}. In particular, $F$ again denotes the Cauchy transform.

\begin{lem}\label{lem:twoweights}
Under the separation condition above,
\begin{equation}\label{eq:twoweights}
 |I_\mu(y)|\le C_K e^A (1+y)^2
 \begin{cases}
 e^{-y},& A\le y\le L,\\
 e^{-(y+L)/2},& y\ge L .
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
On $[u,2u]\subset[A,L]$ put $J(y)=e^y I_\mu(y)$, and on $[u,2u]\subset[L,\infty)$ put $J(y)=e^{(y+L)/2}I_\mu(y)$. In both cases the proof of Lemma~\ref{lem:prime} gives a polynomial of degree $O_K(u)$ approximating $J$ with error at most $1/16$. In the second case we need only increase the constant in the Taylor truncation so that the remainder is less than $e^{-2u}$ before multiplication by $e^{L/2}\le e^{u/2}$. If $M_u=\max|J|\ge1$, the same argument gives a subinterval $(w,w+\gamma/u]$ on which $|J|\ge M_u/2$ and which contains the logarithms of $N\gg_K e^w/u^2$ primes.

For these $N$ primes choose $|z_p|=\min(1/2,\sqrt{P/N})$ and take the phases so that $z_p I_\mu(\log p)$ is nonnegative. Set all other coefficients to zero. In the first case $N\le P$, so the support function is at least $c_K M_u/u^2$. In the second case it is at least
\[
 c M_u e^{-(w+L)/2}\min(N,\sqrt{PN})
 \ \gg_K\ M_u\min(e^{(w-L)/2}/u^2,1/u)
 \ \ge\ c_K M_u/u^2 .
\]
Comparing with $C e^A$ proves the desired bound in both cases. The bound is immediate when $M_u<1$, and the intervals under consideration cover both ranges.
\end{proof}

\subsection{Propagation across the full strip}
Choose $\alpha>0$ for the third outer domain small enough that its coefficients still satisfy
$2\lambda\sqrt{a_+a_-}>\Theta_\eps$. In this section and the next, $h_g$ and $\Phi$ refer to this fixed outer domain with $R=r$. From \eqref{eq:twoweights} we obtain
\begin{align}
 |F_L(s)|&\le C_\alpha e^{2A} &&(\Rea s\le1-\alpha),\label{eq:boundFL2}\\
 |R_L(s)|&\le C_\alpha e^A(1+L)^2e^{-(1/2+\alpha)L}
       &&(\Rea s=1/2-\alpha).\label{eq:leftedge}
\end{align}
For the first bound we use the trivial estimate on $[0,A]$ and integrate $(1+y)^2 e^{-\alpha y}$ on $[A,L]$. For the second we use $\int_L^\infty e^{sy}I_\mu(y)\,\dd y$ directly, since the left boundary lies to the left of the support. This is the boundary estimate supplied by the square-sum constraint.

To keep the normalizing factor locally integrable after passage to the limit, we retain the positive measures $\nu_j$ and the functions $J_j$ from Lemma~\ref{lem:normalize} and set
\[
 W(z)=\left(1+\sum_j\sqrt{gJ_j(z)}\right)^2 .
\]
We omit terms of zero mass and take square roots with positive real part. Since $\Rea J_j>0$, each square root has argument in $(-\pi/4,\pi/4)$, so
$|W|\asymp1+\sum_j g|J_j|$. Hence $g|F(s_m+\ii z)|\le C_K|W|$. As $g e^{2A}\to0$, it follows that
$g|R_L|/(C_K|W|)\le1$ throughout the strip outside the two original disks, with a constant independent of $n$. On the left boundary, \eqref{eq:leftedge} bounds this ratio by
$\exp(-(1/2+\alpha)L+o(L))$. Applying the maximum principle to its logarithm gives
\begin{equation}\label{eq:fullprop}
 g|R_L(s_m+\ii z)|\le C_K |W(z)|\exp\{-(1-o(1))Lh_g(z)\}.
\end{equation}
On the two circles it suffices to use upper limits. The normalized function is bounded throughout the open domain, so the argument applies even if the measure has atoms on the boundary. At infinity we use the comparison argument of Section~\ref{sec:profile}. This refines \eqref{eq:axis} by determining the multiplicative coefficient in the exponent up to a factor $1-o(1)$.

\Needspace{5\baselineskip}
\section{Limiting measures and the reverse inequality}\label{sec:limitdual}

\subsection{Rescaling and recovery of the masses}
Push $\mu_n$ and $|\mu_n|$ forward to the local plane under $\zeta_*=2z/g$, and denote the resulting measures by $\widetilde\mu_n$ and $\widetilde\nu_n$. Both are supported on $\Pi_1\cup\Pi_2$. Passing to a subsequence, we may assume that they converge weak-* in the dual of $C_0(\C)$ to $\mu_*$ and $\nu_*$, respectively, each of total variation at most $1$. For $|\Rea\zeta_*|<1$ we have
\begin{equation}\label{eq:limitC}
 \frac{\ii g}{2}R_L(s_m+\ii g\zeta_*/2)
 \ \longrightarrow\ \mathcal A(\zeta_*)=
 \int\frac{\dd\mu_*(u)}{u-\zeta_*}.
\end{equation}
Indeed, on any compact subset of the open strip, at distance $d_0>0$
from $\Pi_1\cup\Pi_2$, both $(u-\zeta_*)^{-1}$ and $|u-\zeta_*|^{-1}$
are continuous kernels on this closed support that vanish at infinity.
They are Lipschitz in $\zeta_*$ with constant at most $d_0^{-2}$.
One can extend each kernel to $C_0(\C)$ by a cutoff away from its
singularity. A finite net and the uniform mass bound therefore give
locally uniform convergence of the integrals. Also $gF_L\to0$
by \eqref{eq:boundFL2}. If $\widetilde\nu_{j,n}$ denotes the rescaling
of the positive measure $\nu_j$ in $J_j$, then
\[
 g|J_j(g\zeta_*/2)|\le g+
  2r\int\frac{\dd\widetilde\nu_{j,n}(u)}{|u-\zeta_*|}.
\]
The sum of these measures is dominated by $2\widetilde\nu_n$.
Thus \eqref{eq:profile}, \eqref{eq:localcoords} and
\eqref{eq:fullprop} yield
\begin{equation}\label{eq:limitDecay}
 |\mathcal A(\zeta_*)|\le C_K
 \left(1+\int\frac{\dd\nu_*(u)}{|u-\zeta_*|}\right)
 e^{-\lambda\Phi(X,Y)}\qquad (|X|<1).
\end{equation}
The same Cauchy integral defines $\mathcal A$ as a locally integrable function on the whole plane.

\begin{lem}[The masses on the two sides]\label{lem:masses}
We have $\mu_*(\C)=0$ and
\begin{equation}\label{eq:masses}
 \int_E G_A\,\dd\mu_n\to0,\qquad
 \mu_n(K_j)\to\mu_*(\Pi_j)\quad(j=1,2).
\end{equation}
\end{lem}
\begin{proof}
We first derive two identities by integration along the imaginary axis. For $\chi\in C_c^\infty(\R)$ and $B>0$, Fubini's theorem gives
\[
 \int_{\R}\chi(y/B)\mathcal A(\ii y)\,\dd y
 =\int\left(\int_{\R}\frac{\chi(t)}{u/B-\ii t}\,\dd t\right)\dd\mu_*(u).
\]
Write $x=\Rea(u/B)$ and $v=\Ima(u/B)$. In the inner integral put
$t=v+w$. On $|w|\le1$ subtract $\chi(v)$ from the numerator.
The difference quotient is bounded by $\|\chi'\|_\infty$, and the
constant part integrates to
$2\chi(v)\operatorname{sgn}(x)\arctan(1/|x|)$. On $|w|>1$ the
integral is bounded in modulus by $\|\chi\|_1$. This gives a uniform
bound for integration against $\mu_*$.

First take $\chi$ nonnegative, nonzero and supported in $(1,2)$.
As $B\to\infty$ the left-hand side tends to zero by
\eqref{eq:limitDecay}. For each fixed $u$ the inner integral tends
to $\ii\int\chi(t)/t\,\dd t$. Hence $\mu_*(\C)=0$.
Next take an even cutoff equal to $1$ near the origin. For fixed $u$
the constant part above tends to $\pi\operatorname{sgn}(\Rea u)$.
The two remaining integrals converge by dominated convergence after
the translation, since $v\to0$ and their supports stay bounded for
large $B$. Their limiting integrands are odd. Applying the uniform
bound once more to the outer integral gives
\begin{equation}\label{eq:sign}
 \int_{\R}\mathcal A(\ii y)\,\dd y
   =\pi\bigl(\mu_*(\Pi_2)-\mu_*(\Pi_1)\bigr).
\end{equation}

Consider the two rectangles of \eqref{eq:loops}. The outer boundary of their union lies inside the third outer domain at a fixed positive distance from the tangent closed disks, so $h_g\ge c>0$ and $|W|\le C$ there. By \eqref{eq:fullprop}, $|R_L|\le Cg^{-1}e^{-c'L}$ on this entire boundary. Taking $G_A$ or the constant $1$ as a common holomorphic target on both disks cancels the two integrals along the shared side. As $|G_A|\le C e^A$, we obtain the first asserted limit and $\mu_n(E)\to0$.

Finally, apply \eqref{eq:loops} to the piecewise constant target equal to $1$ on the left disk and $0$ on the right. The shared side is oriented upward in the $z$-plane. Writing $z=\ii gy/2$ and $w=s_m+\ii z$, we have $\dd w=-g\,\dd y/2$. We see from \eqref{eq:limitC} that on any fixed interval of $y$ the integral tends to $-(2\pi)^{-1}\int\mathcal A(\ii y)\,\dd y$ over that interval. To pass to the entire axis, parametrize the central portion of the shared side by $X=0$ in bipolar coordinates. There $|W|\le C$ and
$Lh_g\ge c\lambda\cosh(\omega Y)$. For $|Y|\le\pi/(2t_r)$, \eqref{eq:jac} gives the integrable majorant $C\exp(-c'\lambda\cosh(\omega Y))\,\dd Y$. On every fixed interval, $y=(2b_r/g)\tan(t_rY/2)\to Y$ and its derivative tends to $1$. The rest of the parametrized portion contributes at most $Cg^{-1}\exp(-c'\lambda e^{S/2})=o(1)$, and the two ends outside the parametrization remain in a fixed compact subset of the limiting domain. By \eqref{eq:sign} and the vanishing of the total mass, the limit for the left disk is $\mu_*(\Pi_1)$. Subtraction gives the limit for the right disk.
\end{proof}

\subsection{Vanishing of the limiting functional}
\begin{lem}\label{lem:annihilate}
If an entire function $f$ satisfies $|f|\le C_f e^{\lambda'\Phi}$ for some $0\le\lambda'<\lambda$, then $\int f\,\dd\mu_*=0$. Here $\Phi$ is zero on both outer half-planes.
\end{lem}
\begin{proof}
Choose a smooth cutoff $\chi_B$ equal to $1$ on $|\zeta_*|\le B$ and zero on $|\zeta_*|\ge2B$, with first derivatives of order $O(1/B)$. The distributional identity $\bar\partial\mathcal A=-\pi\mu_*$, or equivalently the Cauchy--Pompeiu formula, gives
\[
 \left|\int f\chi_B\,\dd\mu_*\right|\le
 \frac{C}{B}\int_{B<|\zeta_*|<2B}|f(\zeta_*)\mathcal A(\zeta_*)|\,\dd A(\zeta_*).
\]
Over the full annulus we have $\int|\mathcal A|\,\dd A=o(B)$. Indeed, since $\mu_*(\C)=0$, we may add $1/\zeta_*$ to the kernel. After rescaling by $\zeta_*=Bw$, the integral divided by $B$ is bounded by
\[
 \int\left(\int_{1<|w|<2}
 \left|\frac1{u/B-w}+\frac1w\right|\,\dd A(w)\right)\dd|\mu_*|(u)=o(1).
\]
The inner integral is uniformly bounded and tends to zero for each fixed $u$. This deals with the contribution from outside the strip. Inside the strip, \eqref{eq:limitDecay} gives the weight $e^{-(\lambda-\lambda')\Phi}$. The intersection of the annulus with the strip has area $O(B)$, and over this intersection
$\int |u-\zeta_*|^{-1}\,\dd A(\zeta_*)=O(\sqrt B)$ uniformly in $u$, as is seen by splitting at distance $\sqrt B$ from $u$. The weighted area corresponding to the constant term $1$ is $o(B)$ by dominated convergence after rescaling $Y$ by $B$, since the weight then tends to zero for almost every point with $|X|<1$. Thus the right-hand side tends to zero. Since $f$ is bounded on the support, removing the cutoff proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:slack}]
By \eqref{eq:translate} and the choice of the third outer domain, there is an entire function $f$ mapping $\Pi_j$ into $\mathcal B_j(\eps)$ and satisfying the strict growth condition of Lemma~\ref{lem:annihilate}. For sufficiently small $b>0$, form the average
\[
 f_b(\zeta_*)=\frac1{2b}\int_{-b}^{b}f(\zeta_*+\ii t)\,\dd t.
\]
The growth parameter increases to at most $\lambda'e^{\omega b}<\lambda$. Since $f$ is nonconstant, strict convexity and the identity theorem imply that for each $\zeta_*\in\Pi_j$ the average lies in the interior of the corresponding target set. Thus on every fixed compact subset of $\Pi_j$ its values stay a positive distance from the boundary.

Suppose $\mu_*=0$. Take $V|_{K_j}=\log j$ and allow arbitrary continuous perturbations of sufficiently small norm. Since eventually $\eps_n\ge\eps/2$, a ball of perturbations of fixed positive radius still lies in the target set. Since $\sup_{\|u\|_E\le1}\Rea\int u\,\dd\mu_n=\|\mu_n\|_{\rm TV}=1$, we may take the infimum over all such perturbations in \eqref{eq:enSep}, irrespective of norm attainment. Thus the real part of the pairing of the unperturbed target minus $G_A$ with $\mu_n$ is at least this radius, contradicting \eqref{eq:masses}. Hence $\mu_*\ne0$, and we can choose a compactly supported continuous function $\psi$ such that $\Rea\int\psi\,\dd\mu_*<0$.

Take $\chi_B$ as before with $0\le\chi_B\le1$ and $B$ large enough that $\chi_B=1$ on the support of $\psi$. On the rescaled disks set
\[
 V=\log j+\chi_B(f_b-\log j)+\eta\psi .
\]
By convexity and the positive margin on the support of $\psi$, we may first choose $\eta>0$ sufficiently small independently of $B$ and then fix $B$. For this fixed $B$ the image on $\Pi_j\cap\{|\zeta_*|\le2B\}$ is a compact subset of the interior of $\mathcal B_j(\eps)$, and elsewhere the value is $\log j$. Thus for all sufficiently large $n$ the values on the rescaled disk belong to $\mathcal B_j(\eps_n)$. Pull this choice back to the original disks and substitute it in \eqref{eq:enSep}. Apply \eqref{eq:masses} to the constant values $\log j$. For the remaining terms, extend the function equal to $\log j$ on $\Pi_j$ by linear interpolation in the real coordinate across the intervening strip. After multiplication by $\chi_B$ this gives a test function in $C_0(\mathbb C)$, so weak-* convergence applies to all the compactly supported terms. Letting $n\to\infty$ and then $B\to\infty$ gives
\[
 0\le\Rea\int (f_b+\eta\psi)\,\dd\mu_*<0 ,
\]
where the last inequality follows from Lemma~\ref{lem:annihilate}. This contradiction proves the proposition. The order of the limits avoids any assumption of a uniform positive margin on the unbounded half-planes.
\end{proof}

\subsection{From the square-sum bound to the probability of success}
\begin{proof}[Proof of Theorem~\ref{th:second}]
Fix $\lambda>\Theta_\eps/\Gamma_K$. Choose any sequence $0<\eps_n<\eps$ with $\eps_n\uparrow\eps$, and write $b_n=\log(1+(\eps-\eps_n)/4)>0$. If $w\in\mathcal B_j(\eps_n)$ and $|w'-w|< b_n$, then
$|e^{w'}-j|\le\eps_n+(2+\eps_n)(e^{b_n}-1)<\eps$. Choose $A_n\to\infty$ in advance, taking each $A_n$ sufficiently large that
\[
 4U_{A_n}<b_n/4,\qquad D_0 U_{A_n}<b_n^2/128 ,
\]
where $U_A$ and $D_0$ were defined just before \eqref{eq:round}. Fix $n$ by Proposition~\ref{prop:slack}. All constants depending on $n$ are now independent of $g$. Truncate the resulting $U$ to a finite sum with remainder of modulus less than $b_n/4$ on $E$. The length may depend on $g$, and the sum of squared moduli is still at most $P$.

Denote the original probability measure by $\Prob$ and introduce a product probability measure $\Prob_1$. For $p\le e^{A_n}$ take the phases uniformly distributed on fixed small arcs about $1$, chosen so that this part of the logarithm of the Euler product differs from $G_{A_n}$ by less than $b_n/4$ on $E$. For the other primes in the finite sum use the density
\[
 w_p(X_p)=1+2\Rea(\overline{z_p}X_p)
\]
with respect to the original uniform measure. It is nonnegative, integrates to $1$, and gives $\E_1 X_p=z_p$. Leave the remaining phase distributions unchanged. By the same area estimate as in \eqref{eq:round}, the second moment of the maximum modulus on $E$ of the sum of the centered linear terms over all $p>e^{A_n}$, including the infinite tail with unchanged distributions, is at most $D_0 U_{A_n}$. The sum of the moduli of the terms of order two and higher is at most $4U_{A_n}$. Thus, with $\Prob_1$-probability at least $1/2$, the four errors sum to less than $b_n$ and the success event occurs.

Since $\log t\le t-1$, we have $\int w_p\log w_p\le\int(w_p-1)^2=2|z_p|^2$. The relative entropy therefore satisfies
\[
 \mathrm{KL}(\Prob_1\Vert\Prob)
 =\E_1\log\frac{\dd\Prob_1}{\dd\Prob}\le C_n+2P .
\]
Let $q\ge1/2$ be the probability of success under $\Prob_1$. Applying Jensen's inequality separately on the success event and its complement bounds the relative entropy below by $q\log(1/Q_g)-\log2$. Consequently,
\[
 \log(1/Q_g)\le 2(C_n+2e^L+\log2),\qquad
 \log_2(1/Q_g)\le L+O_n(1).
\]
We obtain $\limsup\rho_g\le\lambda$. Letting $\lambda\downarrow\Theta_\eps/\Gamma_K$ and using \eqref{eq:necess} proves \eqref{eq:secondq}.

Finally, put $B=\log(\Theta_\eps/\Gamma_K)$. For every $\eta>0$ and all sufficiently small $g$ we have
\[
 \ext(S(g)+B+\eta)\le Q_g\le\ext(S(g)+B-\eta).
\]
Throughout the interval in \eqref{eq:time}, $S(g)\ge S(2\delta)$. On the terminal interval $2\delta-\delta^2\le g\le2\delta$ we have $S(g)=S(2\delta)+O_K(\sqrt\delta)$. Repeating the calculation for the length factors following \eqref{eq:avgpair} gives
\[
 \left|\trilog(D_\infty)-S(2\delta)-B\right|\le\eta+o(1).
\]
Since $S(2\delta)=C_r/\sqrt\delta+O_K(\sqrt\delta)$, letting $\eta\downarrow0$ proves \eqref{eq:secondd}. In particular, time averaging contributes no additional constant.
\end{proof}

\begin{cor}[Relative comparison at fixed accuracy]\label{cor:secondjoint}
Suppose $0<\eps<1/2$ is fixed, $\delta_T=T|\eta_T|-r\to0^+$, and
\[
 \liminf_{T\to\infty}\left(\log_4 T-\frac{C_r}{\sqrt{\delta_T}}\right)
 > B_{K,\eps},\qquad B_{K,\eps}=\log\frac{\Theta_\eps}{\Gamma_K}.
\]
Then $D_T(\eps)/I(|\lambda_T|,\eps)\to1$. In particular $D_T(\eps)$
is eventually positive and $\trilog(D_T(\eps))-A_T\to B_{K,\eps}$.
\end{cor}
\begin{proof}
Write $I_T=I(|\lambda_T|,\eps)$. By \eqref{eq:secondd}, there is a fixed $\theta<1$ such that
$\exp(\trilog(I_T))\le\theta\log_3 T$ for all sufficiently large $T$.
Thus $\log(1/I_T)\le(\log_2T)^\theta=o(\log_2T)$.
By \eqref{eq:transfer}, $D_T(\eps)/I_T\to1$, proving both conclusions.
\end{proof}

For example, choosing $A_T=\log_4 T-M$ for any fixed $M>B_{K,\eps}$
gives the relative estimate even though the expression in
\eqref{eq:relvary} stays bounded. Both corollaries follow directly from
\eqref{eq:transfer}. Theorem~\ref{th:relative}\textup{(i)} also covers
$M=B_{K,\eps}$ and reaches smaller gaps, with a rate for the relative error.

\section{Determining the accuracy factor}\label{sec:typeeval}
The geometric factor in Theorem~\ref{th:second} is determined by a harmonic boundary value problem on a fixed domain. We express the other factor, $\Theta_\eps$, as a monotone limit of thresholds for finite-dimensional convex feasibility problems. We also derive independent integral tests. Neither approach requires an estimate of the small probability of successful approximation.

\subsection{A sequence of finite-dimensional problems}
Fix a computable enumeration $u_1,u_2,\ldots$ of $\mathbb Q+\ii\mathbb Q$ and set $R_j=\lceil 2|u_j|\rceil+1$. For $q\ge0$, write $M_q(k)=M_\eps\exp(q\cosh(\omega k))$. At step $N$, we seek the coefficients of a complex polynomial $P_N(u)=\sum_{m=0}^N c_m u^m$ subject to the constraints
\begin{align}
 |c_m|&\le M_q(k) k^{-m}
 &&(0\le m\le N,\ 1\le k\le N,\ k\in\mathbb N),\label{eq:coefcheck}\\
 |P_N(u_j)|&\le M_\eps e^{q p(u_j)}+2^{-N}M_q(R_j)
 &&(j\le N,\ R_j\le N),\label{eq:valuecheck}\\
 \dist(P_N(u_j),\mathcal B_l(\eps))&\le 2^{-N}M_q(R_j)
 &&(j\le N,\ R_j\le N,\ u_j\in\Pi_l).\label{eq:targetcheck}
\end{align}
For fixed $q$ these constraints are convex. Let $q_N$ be the infimum of the nonnegative $q$ for which they are feasible. Then
\begin{equation}\label{eq:finiteconstant}
 \resultbox{\Theta_\eps=\lim_{N\to\infty}q_N,\qquad q_N\le q_{N+1}.}
\end{equation}
Indeed, the Taylor polynomial of degree $N$ of any admissible entire function satisfies the constraints. At each test point, $|u_j|/R_j\le1/2$, so the Cauchy coefficient estimates on the circle of radius $R_j$ bound the tail by $M_q(R_j)\sum_{m>N}2^{-m}=2^{-N}M_q(R_j)$. Thus $q_N\le\Theta_\eps$. Conversely, deleting the term of degree $N+1$ from any solution at step $N+1$ gives a solution at step $N$. At each of the old test points the deleted term has modulus at most $2^{-N-1}M_q(R_j)$, exactly the difference between the two error allowances. This proves monotonicity.

Put $q_*=\sup_N q_N$. Each finite infimum is attained. Indeed,
a bounded minimizing sequence of parameters gives bounded coefficients
by the constraints with $k=1$, and the constraints are closed.
Since feasibility is monotone in $q$, choose a solution at $q_*$
at every step. On any fixed disk centered at the origin, choose an
integer $k$ larger than twice the radius. For all sufficiently large
$N$, \eqref{eq:coefcheck} gives a common geometric majorant.
A subsequence converges locally uniformly to an entire function.
Pass to the limit in \eqref{eq:valuecheck}--\eqref{eq:targetcheck}
at every test point. Density and continuity give an admissible
function for $q_*$, proving \eqref{eq:finiteconstant}. This argument
gives no rate of convergence for $q_N$.

\Needspace{5\baselineskip}
\subsection{Necessary and sufficient integral bounds}
Write $d=\log2$ and $I_q=\int_{\R} e^{-q\cosh(\omega y)}\,\dd y$. For $q>0$ we have the following two implications.
\begin{align}
& q\ge\Theta_\eps\quad\Longrightarrow\quad
 \frac{d\sqrt{b^2-1}}{\pi}\int_{\R}
 \frac{e^{-q\cosh(\omega y)}}{b^2+y^2}\,\dd y
 \le-\log(1-\eps)-\log(1-\eps/2)\quad (b>1),\label{eq:integralnecessary}\\
& \frac{d I_q}{2\pi}\left(1+\frac{I_q}{2\pi}\right)
 \le\log(1+\eps/2)\quad\Longrightarrow\quad q\ge\Theta_\eps .
 \label{eq:integralsufficient}
\end{align}

\begin{proof}
Suppose that $f$ is admissible for $q$. Around a rectangle with vertical sides on $\Rea u=\pm1$, integrate
\[
 \frac{f(u)e^{-q\cos(\omega u)}}{b^2-u^2}.
\]
The numerator is bounded throughout the strip, so the integrals over the horizontal sides tend to zero as their heights tend to $\pm\infty$. On the two vertical sides write $f=\log j+O_j$, where $j=1$ on the left and $j=2$ on the right. Here $|O_j|\le-\log(1-\eps/j)$ and the exponential factor has modulus $1$. Moving the integrals of the constant terms to the imaginary axis gives their difference as $d$ times the integral in the necessary condition, up to a factor of modulus one. Since $|b^2-(\pm1+\ii y)^2|\ge b^2-1+y^2$, the sum of the two error bounds is multiplied by at most $\pi/\sqrt{b^2-1}$ upon integration. This proves \eqref{eq:integralnecessary}.

For sufficiency, take $E_q(u)=\exp(q\cos(\omega u))$ and orient the imaginary axis upwards. Define $J$ off the imaginary axis and $U$ on the two open half-strips by
\[
 J(u)=\frac{d}{2\pi\ii}\int_{\ii\R}
 \frac{E_q(w)^{-1}}{w-u}\,\dd w,\qquad
 U(u)=d\,\mathbf1_{\{\Rea u>0\}}+E_q(u)J(u)
 \quad (0<|\Rea u|<2).
\]
For a Cauchy integral on an upward vertical line, the boundary value on the left minus that on the right equals the density. Here this follows directly from the residue theorem by deforming the contour locally past the point in question. In particular $J_{\rm left}-J_{\rm right}=d/E_q$ on the axis.
The jump of $E_qJ$ cancels that of the step function.
We use $U$ for the resulting holomorphic continuation. For $1\le|\Rea u|\le2$ we have $|E_q|\le1$ and $|J|\le d I_q/(2\pi|\Rea u|)$. The two branches of $J$ are also uniformly bounded for $|\Rea u|<1$. To see this, subtract the value of the density at the projection of $u$ onto the imaginary axis over the segment of radius $1$ about that point. The derivative of the density is bounded, the integral of the constant term over the symmetric segment is bounded, and the remaining integral is controlled by integrability of the density. Hence $|U|\ll_q e^{q p}$ in the central strip.

Extend $U$ by $0$ for $\Rea u<-2$ and by $d$ for $\Rea u>2$. Let $j_\pm$ denote the left boundary value minus the right boundary value on the upward lines $\Rea u=\pm2$. Then
\[
 |j_\pm(\pm2+\ii y)|\le \frac{d I_q}{4\pi}e^{-q\cosh(\omega y)} .
\]
For $\Rea u\ne\pm2$ subtract the correction
\[
 \frac{1}{2\pi\ii}\sum_\pm \int_{\pm2+\ii\R}
 \frac{j_\pm(w)}{w-u}\,\dd w
\]
from the piecewise function.
The difference extends to an entire function $f$. Indeed, each jump density is analytic near its line, so local contour deformation gives the continuation across each line. The densities are bounded and integrable, with bounded tangential derivatives. The same subtraction of a constant therefore bounds the correction on both sides of each line. In particular, $f$ is bounded in the two outer half-planes and satisfies the required growth condition in the central strip.

On $\Rea u=\pm1$, both contours of correction are at distance at least $1$, whence
\[
 |f(u)-\log j|\le\frac{d I_q}{2\pi}+\frac{d I_q^2}{4\pi^2}.
\]
The maximum principle for bounded holomorphic functions on a half-plane extends this estimate to all of $\Pi_j$. The closed disk of radius $\log(1+\eps/2)$ centered at $\log j$ lies in $\mathcal B_j(\eps)$, since $|e^z-1|\le e^{|z|}-1$. This proves \eqref{eq:integralsufficient}.
\end{proof}

For example, when $\eps=1/10$ these tests give $0.28<\Theta_{1/10}\le1.25$. For the lower bound, take $b=3/2$ and $q=0.28$ in \eqref{eq:integralnecessary} and divide both sides by $d$. The integrand is even and decreases on the positive real axis. The right-endpoint sum on $[0,5]$ with step $0.01$, multiplied by $2\sqrt{b^2-1}/\pi$, gives a lower bound greater than $0.230$, whereas the right-hand side is less than $0.227$. For the upper bound, take $q=1.25$ and use $I_q\le e^{-q}\sqrt{2\pi/q}/\omega$. The left-hand side of \eqref{eq:integralsufficient} is then less than $0.0481$. These estimates use a simple choice of kernel. Section~\ref{sec:numtype} sharpens the bounds to $0.59760610<\Theta_{1/10}\le0.60830$.

\subsection{Approximating the extremal value from above}\label{sec:above}
Equation~\eqref{eq:finiteconstant} gives approximations from below. To approach the same value from above to arbitrary precision, we construct a family of trial functions that need only be tested on two lines. Denote the entire function constructed in the preceding proof by $F_q$. The construction works for every $q>0$, irrespective of whether \eqref{eq:integralsufficient} holds. Repeat the construction with the piecewise defined function
\[
 E_q(u)\mathbf1_{\{|\Rea u|<2\}},
\]
and subtract the Cauchy integrals of its jumps along the same two upward lines. Denote the resulting entire function by $W_q$. The preceding estimates show that $W_q-E_q$ is bounded in the central strip and that $W_q$ is bounded on the two outer half-planes. For $|\Rea v|<1$ define
\[
 T_v(u)=\frac{W_q(u)-W_q(v)}{u-v}
\]
with the removable singularity at $v$ filled in. Both $T_v$ and $F_q$ satisfy the growth bound $O(e^{q p})$. On $\Pi_j$, both $T_v$ and $F_q-\log j$ tend to zero at infinity. For the latter, first use the Cauchy integrals on the boundary line and then the Poisson formula in the half-plane. Indeed, on the boundary line the real part of each denominator has absolute value at least $1$. Multiplying an integral with density $\rho(t)$ by $1+|\Ima u|$ thus gives a bound in terms of $\int(2+|t|)|\rho(t)|\,\dd t$. For the Poisson integral one can first restrict the boundary data to a compact interval and bound the contribution of the omitted data by their supremum norm.

\begin{prop}[A test for upper bounds]\label{prop:uppercert}
Let $q$ range over the positive rationals and let $c_l,v_l$ have rational real and imaginary parts, with $|\Rea v_l|<1$. For every finite sum
\[
 f=F_q+\sum_{l=1}^N c_l T_{v_l}
\]
test whether $\sup|e^{f(u)}-j|<\eps$ on each of the lines $\Rea u=-1,1$, taking $j=1$ on the left and $j=2$ on the right. The infimum of the $q$ for which some sum passes this test is precisely $\Theta_\eps$.
\end{prop}
\begin{proof}
If a sum passes the test, the maximum principle gives the same bounds on the outer half-planes. Since $f$ tends to $\log j$ at infinity in $\Pi_j$, connectedness gives $f(\Pi_j)\subset\mathcal B_j(\eps)$. Hence $q\ge\Theta_\eps$.

Conversely, fix $q>\Theta_\eps$. Write $\Pi=\Pi_1\cup\Pi_2$ and $D|_{\Pi_j}=\log j$. Let $\mathcal U$ consist of the functions $u\in C_0(\Pi;\C)$ for which $D+u$ takes values in the interior of the corresponding target on each half-plane. Since $u$ vanishes at infinity, this is an open convex set containing zero. For now let $v$ range over the entire open strip. If the affine space $F_q-D+\operatorname{span}_{\C}\{T_v\}$ were disjoint from $\mathcal U$, separation over the reals would give a nonzero finite complex measure $\mu$ on $\Pi$ such that
\[
 \int T_v\,\dd\mu=0,\qquad
 \Rea\int(F_q-D)\,\dd\mu\ge \sup_{u\in\mathcal U}\Rea\int u\,\dd\mu .
\]
Here the integral of $T_v$ vanishes because both $T_v$ and $\ii T_v$ belong to the direction space. Put $\mathcal A(v)=\int(u-v)^{-1}\,\dd\mu(u)$. Substituting the definition of $T_v$ gives
\[
 W_q(v)\mathcal A(v)=\int\frac{W_q(u)}{u-v}\,\dd\mu(u).
\]
Since $|E_q(v)|=e^{q p(v)}$ and $W_q-E_q$ is bounded in the strip, we obtain
\[
 e^{q p(v)}|\mathcal A(v)|\le C_q\int\frac{\dd|\mu|(u)}{|u-v|}\qquad (|\Rea v|<1).
\]
The smooth cutoff argument of Lemma~\ref{lem:masses} gives $\mu(\Pi)=0$. The annular estimate in Lemma~\ref{lem:annihilate} now shows that $\int H\,\dd\mu=0$ for every entire function $H$ satisfying $|H|\le C e^{q p}$. We can allow the growth parameter to equal $q$ here. The right-hand side of the last inequality has no additive constant, so the area integral over the part of the annulus in the strip is directly bounded by $O(\sqrt B)$. In particular, $\int F_q\,\dd\mu=0$.

Choose an entire function admissible for some parameter strictly less than $q$. Average over a short vertical segment as in the proof of Proposition~\ref{prop:slack}. The resulting $f_b$ still has growth parameter less than $q$ and lies strictly inside the appropriate target at each point. Hence $\int f_b\,\dd\mu=0$. Choose a compactly supported continuous function $\psi$ with $\Rea\int\psi\,\dd\mu>0$. For all sufficiently large $B$, the function $\chi_B(f_b-D)+\eta\psi$ lies in $\mathcal U$ for a fixed sufficiently small $\eta>0$ independent of $B$. Indeed, $\chi_B=1$ on the support of $\psi$, where $f_b$ has a uniform positive margin, and elsewhere we use convexity. Substitution into the separating inequality followed by passage to the limit $B\to\infty$ yields $0\ge\eta\Rea\int\psi\,\dd\mu>0$, a contradiction. Thus some finite sum is strictly admissible. The map $v\mapsto T_v$ is continuous into $C_0(\Pi)$ for $v$ in the open strip. Since the margin is uniformly positive, we can perturb the parameters and coefficients to have rational real and imaginary parts. Finally let rational $q$ decrease to $\Theta_\eps$.
\end{proof}

For computable $\eps$ the two characterizations give a procedure
for enclosing $\Theta_\eps$. We make the truncation for the upper
test explicit. Put $J_l=\int_{\R}|t|^l e^{-q\cosh(\omega t)}\,\dd t$
for $l=0,1$, so $J_0=I_q$. Gaussian comparison gives
\[
 J_0\le e^{-q}\sqrt{2\pi/q}/\omega,\qquad
 J_1\le 2e^{-q}/(q\omega^2).
\]
For $u=\pm1+\ii y$ and the corresponding $j$, use
$(1+|y|)/|x+\ii t-u|\le2+|t|$ for $x=0,\pm2$.
The main integral and the two jump bounds for $F_q$ give
\[
 (1+|y|)|F_q(u)-\log j|
 \le\frac{d}{2\pi}(2J_0+J_1)\left(1+\frac{J_0}{2\pi}\right).
\]
The two correcting integrals for $W_q$ have densities of modulus
$e^{-q\cosh(\omega t)}$, so $|W_q(v)-E_q(v)|\le J_0/\pi$
for $|\Rea v|\le1$. Hence
\[
 |T_v(u)|\le\frac{1+e^{q p(v)}+2J_0/\pi}{|y|-|\Ima v|}
 \qquad (|y|>|\Ima v|).
\]
These bounds give a computable height beyond which
$|f(u)-\log j|<\log(1+\eps/2)$ for each fixed trial sum.
On the remaining compact intervals all denominators stay away from
zero. Truncation of the integrals, interval quadrature and derivative
bounds certify every strict test once the mesh is sufficiently fine.

For a lower bound, fix $N$ and a nonnegative rational $q<q_N$.
Restrict the coefficients to a closed rational box containing
the disks given by \eqref{eq:coefcheck} at $k=1$. On this box the
maximum of the constraint violations (left sides minus right sides)
has a strictly positive minimum. The distances in \eqref{eq:targetcheck}
are computable by covering $|v|\le1$ by a finite net and using the
Lipschitz bound $\eps/(l-\eps)$ for $v\mapsto\Log(l+\eps v)$, where
$l\in\{1,2\}$ indexes the target in \eqref{eq:targetcheck}. The same
argument computes $M_\eps$. Subdivision and interval bounds thus
eventually certify infeasibility. Interleaving the searches over
all rational candidates and all finite dimensions gives converging
bounds from both sides without deciding feasibility at equality.
No practical complexity bound follows.

\Needspace{8\baselineskip}
\begin{lem}[Continuity in the tolerance]\label{lem:cont}
The function $\eps\mapsto\Theta_\eps$ is continuous on $(0,1/2)$.
\end{lem}
\begin{proof}
The function is nonincreasing. For $\eps_j\downarrow\eps$ take
extremizers at $\eps_j$. The bound following \eqref{eq:univtype}
gives a common prefactor $M_{\eps_1}$. A subsequential limit is
admissible at $\eps$ with growth parameter $\lim_j\Theta_{\eps_j}$,
which proves right continuity. For every $\nu>0$,
Proposition~\ref{prop:uppercert} gives a trial function with
parameter less than $\Theta_\eps+\nu$ passing both strict supremum
tests. The same function passes at some smaller positive tolerance.
Monotonicity followed by $\nu\downarrow0$ proves left continuity.
\end{proof}

\begin{cor}[Uniformity on compact intervals of tolerances]\label{cor:compact}
Both limits in \eqref{eq:secondq} and \eqref{eq:secondd} hold
uniformly for $\eps$ in each closed interval
$J\subset(0,1/2)$.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:cont} and positivity of $\Theta_\eps$,
$B_{K,\eps}$ is uniformly continuous on $J$. For any $\eta>0$
partition $J$ into finitely many intervals on each of which the
oscillation of $B_{K,\eps}$ is at most $\eta$. The two probabilities
are nondecreasing in $\eps$. Throughout $J$ they belong to
$(0,e^{-1})$ for sufficiently small gaps, by the bounds at the two
endpoints. Both expressions inside the limits are then nonincreasing
in $\eps$. At every partition point their errors are at most $\eta$
once $g$ and $\delta$ are sufficiently small. The two endpoint
values on each subinterval bracket every intermediate value, giving
an error at most $2\eta$ throughout $J$.
\end{proof}

\subsection{Approximating the geometric factor by integrals}
The quantities in \eqref{eq:geomcoeff} can also be determined by a sequence of finite-dimensional integrals. Let $d_1(z)$ be the distance from $z$ to the union of the two tangent closed disks and $d_2(z)$ the distance to the boundary of the outer strip. Write $\Delta=\min(d_1,d_2)$ and define
\[
 H(z)=(1-\sigma(z))\frac{d_1(z)}{d_1(z)+d_2(z)},\qquad
 \mathcal M f(z)=\frac1{2\pi}\int_0^{2\pi}
 f\bigl(z+\tfrac12\Delta(z)e^{\ii t}\bigr)\,\dd t .
\]
Since $d_1+d_2\ge m$, the function $H$ is bounded and Lipschitz and has the prescribed boundary values. The barriers in Section~\ref{sec:profile} give $|H-h_0|\le C_K\Delta$ throughout the domain. For instance, one may take $C_K=2+4/m+1/(r\log(1+m/(2r)))$. Near either circle use the logarithmic barrier with $d_0=m/2$. Near either line compare the deviation from the constant boundary value with a multiple of the distance to that line in a strip of width $m/2$. Where $\Delta\ge m/2$, boundedness alone suffices.

The mean value property gives $\mathcal M h_0=h_0$, while direct integration gives $\mathcal M(\sigma^2)=\sigma^2+\Delta^2/8$. Applying successive powers of $\mathcal M$ to the latter identity and summing yields the telescoping bound $\sum_{k=0}^{N-1}\mathcal M^k(\Delta^2)\le8$. By the Cauchy--Schwarz inequality,
\[
 \sup_{z\in\mathcal D_0}
 \left|h_0(z)-\frac1N\sum_{k=0}^{N-1}\mathcal M^k H(z)\right|
 \le C_K\sqrt{8/N}.
\]
Substituting this average into \eqref{eq:geomcoeff} gives an absolute error of at most $(4/\pi)e^{\omega\beta}C_K\sqrt{8/N}$ for each $a_\pm$. A large value of $\beta$ amplifies this error. It suffices to choose $\beta$ so that the part of the gap beyond the cross section lies in the outer strip. At tangency, for instance, it suffices that $2r/\beta<\min(\sigma_0-1/2,1-\sigma_0)$. In the coordinate $2r/z$, the region beyond either of two admissible cross sections is a half-strip with zero data on its long sides. The first mode of a bounded harmonic solution there decays as $e^{-\omega\beta}$, so the choice of cross section leaves $a_\pm$ unchanged.

\subsection{Asymptotics as the accuracy increases}
Fix $b=2$. For $q\ge1$, both the integral in \eqref{eq:integralnecessary} and $I_q$ are comparable to $e^{-q}/\sqrt q$. For the upper bounds use $\cosh x\ge1+x^2/2$, and for the lower bounds restrict the integrals to $|y|\le q^{-1/2}$. The necessary condition thus implies that $\Theta_\eps\to\infty$ as $\eps\to0$.

We can also determine the constant term in the expansion of $\Theta_\eps$. Set $\alpha_0=(\log 2)/2$. In the proof of \eqref{eq:integralnecessary}, replace the kernel $(b^2-u^2)^{-1}$ by
\[
 K_0(u)=e^{\alpha_0 u}\sec^2(\pi u/4).
\]
This kernel has no poles in $|\Rea u|\le1$. On $\Rea u=\pm1$ its modulus is $2e^{\pm\alpha_0}/\cosh(\omega y)$, where $y=\Ima u$. Its $L^1$ norms on the left and right boundary lines are therefore $4e^{-\alpha_0}$ and $4e^{\alpha_0}$, respectively. As $\eps\to0$ and $q=\Theta_\eps\to\infty$, the integral on the shifted contour concentrates at $y=0$. Since $K_0(0)=1$, we obtain
\begin{equation}\label{eq:sharpneed}
 d I_q(1+o(1))\le
 4e^{-\alpha_0}(\eps+O(\eps^2))+4e^{\alpha_0}(\eps/2+O(\eps^2))
 =4\sqrt2\,\eps(1+o(1)).
\end{equation}

For a matching bound, replace $E_q$ by $E_q V$ in both $U$ and $J$ in the proof of sufficiency, where
\[
 V(u)=e^{-\alpha_0 u}\frac{\pi u}{4}\cot(\pi u/4),\qquad V(0)=1 .
\]
The function $V$ is analytic on $|\Rea u|\le2$, grows at most as $O(1+|\Ima u|)$, and satisfies $|V(\ii t)|\ge1$. Its reciprocal occurs only in the density on the imaginary axis. The jumps cancel as before. The two branches of the modified $J$ are $O_q((1+|\Ima u|)^{-1})$ on $|\Rea u|\le2$. Indeed, for large $|\Ima u|$ use the denominator to bound the integral over $|t|\le|\Ima u|/2$. On the complement use the rapid decay of the density and its derivative, again subtracting a constant near the projection of $u$. Thus the linear growth of $V$ preserves the required growth bound for the entire function.

On the boundary lines we have $|V(\pm1+\ii y)|=e^{\mp\alpha_0}\pi|u|/4$ and $|u|/|u-\ii t|\le1+|t|$. Since $\int |t|e^{-q\cosh(\omega t)}\,\dd t=o(I_q)$, the errors before correction on the left and right lines are at most $e^{\alpha_0}d I_q(1+o(1))/8$ and $e^{-\alpha_0}d I_q(1+o(1))/8$, respectively. 
The correction can be bounded uniformly in $q\ge1$.
The Gaussian majorant gives
\[
 \int_{\R}|t|e^{-q\cosh(\omega t)}\,\dd t
 \le \frac{2e^{-q}}{q\omega^2}\ll I_q/\sqrt q .
\]
On $\Rea u=\pm2$ the bound $|V(\ii t)|\ge1$ yields
$|J(u)|\le d I_q/(4\pi)$. Since $|V(\pm2+\ii t)|\ll1+|t|$,
\[
 \|j_\pm\|_1\ll I_q\int_{\R}(1+|t|)e^{-q\cosh(\omega t)}\,\dd t
 \ll I_q^2 .
\]
The correction lines are at distance at least one from both test
lines. Thus the correction on either test line is $O(I_q^2)$ with an
absolute constant. Fix $0<\nu<1$. For all sufficiently small $\eps$ and sufficiently large $q$ satisfying $d I_q\le4\sqrt2(1-\nu)\eps$, the error on each side is at most $\log(1+\eps/j)$. This suffices for admissibility.

The substitution $y=x/\sqrt q$, the inequality $\cosh t\ge1+t^2/2$, and dominated convergence give $I_q\sim\sqrt{8/\pi}\,e^{-q}/\sqrt q$ and justify the concentration estimates used above. Since $I_q$ is continuous and strictly decreasing, the solution of $d I_q=4\sqrt2(1-\nu)\eps$ is an upper bound for $\Theta_\eps$. Combining this with \eqref{eq:sharpneed} and letting $\nu\downarrow0$ gives $d I_{\Theta_\eps}\sim4\sqrt2\,\eps$. Hence, with $c_0=\log((\log2)/(2\sqrt\pi))$,
\[
 \Theta_\eps=\ell-\tfrac12\log\ell+c_0+o(1),\qquad
 \log\frac{\Theta_\eps}{\Gamma_K}
 =\log\ell-\log\Gamma_K-\frac{\log\ell}{2\ell}+\frac{c_0}{\ell}+o(1/\ell)
 \qquad(\ell=\log(1/\eps)\to\infty).
\]
Here we first take the second-order limit at fixed accuracy and then let $\eps$ tend to zero. The argument gives no uniform remainder for arbitrary simultaneous limits of the two small parameters.

\section{Simultaneous limits at finite height}\label{sec:height}

For Theorems~\ref{th:simul} and~\ref{th:relative} we need an additive
error smaller than the probability under study. We obtain it by allowing
a small change of tolerance in Proposition~\ref{prop:finite}. A separate
argument in Sections~\ref{sec:phasevolume} and~\ref{sec:volume} then
compares the volumes of the two events in the random model.

\subsection{Comparison with a separate smoothing scale for each prime}
Write $U=\log T$. Throughout this section $|\lambda_T|\le1$, which
holds eventually whenever $|\lambda_T|\to r$. A gain in the additive
error requires high moments, whereas a small change in tolerance
requires narrow angular kernels. We balance the two by estimating the
first powers of the primes in mean and the higher powers absolutely.

\begin{prop}[Comparison at two nearby tolerances]\label{prop:nearby}
Fix $\nu,\rho>0$ satisfying
\begin{equation}\label{eq:admissible}
 \color{cobalt}(1+2\bar\kappa)\nu+2\rho<2\bar\kappa .
\end{equation}
Put $h=U^{-\rho}$. For all sufficiently large $T$ and
$h<\eps<1/2-h$,
\begin{equation}\label{eq:nearby}
 I(\lambda_T,\eps-h)-E_T\le D_T(\eps)
 \le I(\lambda_T,\eps+h)+E_T,\qquad
 E_T=C\exp(-c_1 U^\nu).
\end{equation}
Here $c_1,C>0$ and the lower threshold for $T$ depend only on
$K,\nu,\rho$. The estimate is uniform in $\eps$ and $\lambda_T$.
\end{prop}

\begin{proof}
\key{Choice of an auxiliary disk.}
Choose $0<\xi<m/2$ and put
$K_\xi=\{s:|s-s_0|\le r+\xi\}$,
$a_\xi=\sigma_0-r-\xi$ and $\kappa_\xi=a_\xi-1/2=\bar\kappa-\xi$.
Since $\nu+2\rho<2\bar\kappa(1-\nu)$, we may first choose $\xi$
sufficiently small and then fix $b$ and $\chi$ so that
\begin{equation}\label{eq:chooseb}
 \frac{\nu+2\rho}{2\kappa_\xi}<b<1-\nu,\qquad
 0<2\chi<1-\nu-b .
\end{equation}
In this proof the constants may depend on these choices, all made
in terms of $K,\nu,\rho$. In particular
$\nu<\beta_\sharp<1/2$ since $\bar\kappa<1/2$. Set
\[
 N=\lfloor U^b\rfloor,\qquad J=\lfloor e^{\sqrt U}\rfloor,\qquad
 k=\lfloor U^\nu\rfloor .
\]

\key{Mean squares.}
For one of the two coordinates let $Y(n)$ denote its multiplicative
phase. In the observed pair it is $n^{-\ii d\tau}$ with
$d=1$ or $1+\eta_T$. In the random pair it is $X(n)$ or
$X(n)n^{-\ii\eta_T\tau}$, with $\tau$ independent of the prime phases
and uniform on $[T,2T]$. The full function $F$ in that coordinate is
respectively $\zeta(s+\ii d\tau)$, $Z(s)$ or $Z(s+\ii\eta_T\tau)$.
We use $\E$ for the corresponding average. No independence between
the two coordinates is needed.

For any deterministic coefficients $b_n$ and $H=T^{o(1)}$ we have
\begin{equation}\label{eq:msfinite}
 \E\left\|\sum_{n\le H} b_nY(n)n^{-s}\right\|_K^2
 \ll \sum_{n\le H}|b_n|^2n^{-2a_\xi}.
\end{equation}
For the observed pair, at a point of $K_\xi$ the off-diagonal terms
are at most $O(H^2/T)$ times the diagonal. Indeed,
$|\log(n/m)|\ge 1/H$ for distinct indices and $d\ge1/2$,
so the claim follows by Cauchy--Schwarz. In the random pair,
condition on $\tau$ and use orthogonality. Integrating over $K_\xi$
and applying \eqref{eq:area} with radius $\xi$ gives \eqref{eq:msfinite}.
The same disk gives, in either model,
\[
 \E\left\|F-\sum_{n\le J}Y(n)n^{-s}\right\|_K^2
 \ll J^{-2\kappa_\xi}+T^{-2\kappa_\xi}\log T .
\]
Indeed, the proof of \eqref{eq:actual} now uses
$\Rea s\ge a_\xi$ and $a_\xi<1$ in the diagonal and off-diagonal
sums, and the pointwise Euler summation error is $O(T^{-a_\xi})$.
In \eqref{eq:randomtail}, conditional on $\tau$, the integrated
tail is bounded by a constant times $\sum_{n>J}n^{-2a_\xi}$.
Only these mean square estimates require the change of auxiliary disk.

\key{Removing the small primes.}
Put
\[
 M_N(s)=\prod_{p\le N}(1-Y(p)p^{-s}),\qquad
 S_J(s)=\sum_{n\le J}Y(n)n^{-s}.
\]
Since $\norm{M_N}K\le\exp(C N^{1-a_\xi})$ and
$b(1-a_\xi)<1/2$, we have
\[
 \E\norm{(F-S_J)M_N}K^2
 \ll e^{2C N^{1-a_\xi}}\big(J^{-2\kappa_\xi}
       +T^{-2\kappa_\xi}\log T\big)
 \ll e^{-c_2\sqrt U}
\]
for some $c_2>0$.
The product $S_J M_N$ has length at most
$J\prod_{p\le N}p\le\exp(\sqrt U+O(U^{b}))=T^{o(1)}$, since $b<1$.
For $n\le J$ its arithmetic coefficient, after factoring out $Y(n)$,
is $\sum_{d\mid n,\,d\mid\prod_{p\le N}p}\mu(d)$, with $\mu$ the
M\"obius function. This is one if $n$ has no prime factor at most $N$,
and zero otherwise. For $n>J$ the coefficient is at most the divisor
function $\tau_2(n)$ in modulus. We have $\tau_2(n)^2\ll n^{\kappa_\xi}$.
Indeed $(j+1)^2\le4^j\le p^{\kappa_\xi j}$ for all sufficiently large primes,
and each of the finitely many smaller primes contributes a bounded
factor. By \eqref{eq:msfinite} the terms above $J$ have mean square
in the norm on $K$ bounded by a constant times
$\sum_{n>J} n^{-2a_\xi+\kappa_\xi}\ll J^{-\kappa_\xi}$.

Let $\mathcal R$ be the integers $1<n\le J$ whose prime factors all
exceed $N$, and put $R(s)=\sum_{n\in\mathcal R}Y(n)n^{-s}$. Thus
\[
 \E\norm{FM_N-1-R}K^2\ll e^{-c_3\sqrt U}.
\]
Since $\nu<1/2$, the $k$th power of $R$ has length
$J^k\le\exp(U^{1/2+\nu})=T^{o(1)}$. Its coefficient $c_k(n)$ after
removing $Y(n)$ counts ordered factorizations into $k$ members of
$\mathcal R$. If $c_k(n)>0$, then
\[
 c_k(n)\le k^{\Omega(n)}\le n^{\nu/b},
\]
where $\Omega(n)$ counts prime factors with multiplicities. For the
first inequality, label all prime factors and distribute them among
$k$ boxes. For the second, each prime factor exceeds
$\lfloor U^{b}\rfloor$ and hence exceeds $U^{b}$, while $k\le U^\nu$.
Put $\alpha=2\kappa_\xi-\nu/b>0$. Applying \eqref{eq:msfinite}
to $R^k$ and bounding only one of the two factors $c_k(n)$ gives
\begin{align*}
 \E\norm RK^{2k}
 &\ll\sum_n c_k(n)^2 n^{-2a_\xi}
 \le\sum_n c_k(n)n^{-2a_\xi+\nu/b}\\
 &=\left(\sum_{m\in\mathcal R}m^{-1-\alpha}\right)^k
 \le (C N^{-\alpha})^k .
\end{align*}
The logarithm of the Markov bound at $h/200$ is at most
\[
 (\nu+2\rho-2\kappa_\xi b+o(1))k\log U .
\]
Its leading coefficient is strictly negative by \eqref{eq:chooseb}.
For $FM_N-1-R$ the mean square bound at the same threshold costs
$O(h^{-2}e^{-c_3\sqrt U})$. Since $\nu<1/2$, for each coordinate
of either pair we obtain
\begin{equation}\label{eq:relproduct}
 \Prob\big(\norm{FM_N-1}K>h/100\big)\ll \exp(-c_4 U^\nu)
\end{equation}
with $c_4>0$.

\key{Angular perturbations.}
For a vector of angles $x$ put
$\mathcal P_N(s,x)=\prod_{p\le N}(1-e^{\ii x_p}p^{-s})^{-1}$,
with logarithm given by its Euler series. For the original angles
of a coordinate we have $\mathcal P_N=1/M_N$. For each $p\le N$ set
\begin{equation}\label{eq:weightedscales}
 u_p=U^{-\chi}(p/N)^{a_\xi},\qquad
 m_p=\left\lfloor U^{2\chi}(N/p)^{a_\xi}\right\rfloor .
\end{equation}
Independently of all original variables, perturb each angle in
\eqref{eq:paircoords} by an independent $t_p$ with density proportional
to $F_{m_p}(t)^k$ relative to normalized Haar measure, where
\[
 F_l(t)=\frac1l\left|\sum_{j=0}^{l-1}e^{\ii jt}\right|^2 .
\]
Use separate perturbations for the two coordinates. We have
$F_l(t)\ge4l/\pi^2$ for $|t|\le1/l$ and
$F_l(t)\le\pi^2/(lt^2)$ for $0<|t|\le\pi$ by the sine formula.
Dividing the tail integral by the integral over $[-1/l,1/l]$ gives
\[
 \Prob(|t_p|>u_p)\le
 \pi m_p\left(\frac{\pi^4}{4m_p^2u_p^2}\right)^k .
\]
Uniformly in $p$, $m_pu_p\ge U^\chi/2$ eventually, and
$m_p\le U^{2\chi}N^{a_\xi}$. Summing over all angles of either
pair costs $O(\exp(-c_5 U^\nu))$ for some $c_5>0$.

\key{Change in the logarithm.}
Fix any perturbation vector with $|t_p|\le u_p$ in every coordinate.
Independence leaves the original averages over $\tau$ and the random
phases unchanged. For one coordinate the first powers contribute
\[
 P(s)=\sum_{p\le N}d_p Y(p)p^{-s},\qquad
 d_p=e^{\ii t_p}-1,\qquad |d_p|\le u_p .
\]
For the other powers use $|e^{\ii jt_p}-1|\le j u_p$ and keep the
weight in \eqref{eq:weightedscales} inside the sum. Uniformly on $K$
their total contribution in modulus is at most
\begin{align*}
 \sum_{p\le N}u_p\frac{p^{-2a_\xi}}{1-p^{-a_\xi}}
 &\ll U^{-\chi}N^{-a_\xi}\sum_{p\le N}p^{-a_\xi}\\
 &\ll U^{-\chi}N^{-2\kappa_\xi}=o(h).
\end{align*}
Here $a_\xi<1$ and $2\kappa_\xi b>\nu+2\rho$. In particular,
individual perturbations need not be $o(h)$.

The polynomial $P^k$ has length $N^k=T^{o(1)}$. Group the ordered
$k$-tuples of primes by their product $n$. Unique factorization gives
at most $k!$ tuples in each group. Cauchy--Schwarz in each group,
followed by summation in \eqref{eq:msfinite}, yields
\begin{align*}
 \E\norm PK^{2k}
 &\ll \sum_n n^{-2a_\xi}
 \left|\sum_{\substack{p_1\cdots p_k=n\\p_i\le N}}d_{p_1}\cdots d_{p_k}\right|^2\\
 &\le k!\left(\sum_{p\le N} u_p^2 p^{-2a_\xi}\right)^k
 \le k!\left(U^{-2\chi}N^{-2\kappa_\xi}\right)^k .
\end{align*}
Indeed, the weight $u_p^2p^{-2a_\xi}=U^{-2\chi}N^{-2a_\xi}$
is independent of $p$. Using $k!\le k^k$, the logarithm of the
Markov bound at $h/200$ is at most
\[
 (\nu+2\rho-2\chi-2\kappa_\xi b+o(1))k\log U .
\]
Again the coefficient is negative. This estimate is uniform in the
fixed perturbations, so we may integrate over them and restore the
exceptional angles. A union bound now shows that both logarithms
change by at most $h/100$ outside an event of probability
$O(\exp(-c_6 U^\nu))$ in each model.

Together with \eqref{eq:relproduct}, this compares the full function
$F$ with the perturbed product $\mathcal P_N'$ in either coordinate.
Indeed $F/\mathcal P_N'=(FM_N)e^{-z}$ with
$|FM_N-1|\le h/100$ and $|z|\le h/100$ off the exceptional sets.
Both this ratio and its reciprocal differ from one by at most $h/10$
for all large $T$. If either function is within a tolerance below
$1/2$ of its target, its modulus is at most $5/2$. The other is
then within an additional $h/4$ of the same target.

\key{Counting the Fourier frequencies.}
Let $A_x$ and $B_x$ be the probabilities of success at tolerance $x$
for the perturbed products in the observed and random pairs,
respectively. After averaging over the perturbations both use the
same convolution of an indicator on the torus. Its coefficients have
modulus at most one, and the two degrees at $p$ are at most
$D_p=k(m_p-1)$. Since $\vartheta(y)=\sum_{p\le y}\log p\ll y$,
partial summation gives
$\sum_{p\le N}p^{-a_\xi}\log p\ll N^{1-a_\xi}$. Thus
\begin{equation}\label{eq:weightedfreq}
 B'=\sum_{p\le N}D_p\log p
 \ll U^{\nu+2\chi}N^{a_\xi}\sum_{p\le N}p^{-a_\xi}\log p
 \ll U^{b+\nu+2\chi}=o(U).
\end{equation}
The number of modes is at most $\prod_{p\le N}(2D_p+1)^2$,
whose logarithm is $O(N\log U)=o(U)$.

For a mode $(v,w)$ write $c(v)=\sum v_p\log p$. In
\eqref{eq:paircoords} the factor $e^{-\ii\tau\eta_T c(w)}$
occurs in both pairs. If $v+w=0$ the remaining factor is one
in both. Otherwise its Haar average vanishes and
$|c(v+w)|\ge e^{-2B'}$. Indeed this is the absolute logarithm
of a ratio of distinct positive integers at most $e^{2B'}$.
Since $|\eta_T c(w)|\le B'/T$, the observed frequency then has
modulus at least $e^{-2B'}/2$ eventually. Integrating over $\tau$
and summing shows that, uniformly in $x$,
\[
 |A_x-B_x|\ll T^{-1}e^{2B'}\prod_{p\le N}(2D_p+1)^2
 =T^{-1+o(1)} .
\]
Take $E=O(\exp(-c_7 U^\nu))$ nonnegative and large enough to
cover each error above. The event inclusions give
\begin{align*}
 I(\lambda_T,\eps-h)&\le B_{\eps-h/2}+E
 \le A_{\eps-h/2}+2E\le D_T(\eps)+3E,\\
 D_T(\eps)&\le A_{\eps+h/2}+E\le B_{\eps+h/2}+2E
 \le I(\lambda_T,\eps+h)+3E .
\end{align*}
This proves \eqref{eq:nearby} after adjusting the constants.
\end{proof}

\subsection{The offset for the second term}
\begin{proof}[Proof of Theorem~\ref{th:simul}]
By \eqref{eq:offset} choose $0<\nu<\beta_\sharp$ sufficiently
close to $\beta_\sharp$ and then $\gamma>0$ such that eventually
\[
 A_T+B_{K,\eps_T}\le\log_3 T+\log\nu-2\gamma .
\]
Since $(1+2\bar\kappa)\nu<2\bar\kappa$, we can now choose $\rho>0$
satisfying \eqref{eq:admissible}. Both exponents remain fixed.
With $h=U^{-\rho}$ put $I_\pm=I(\lambda_T,\eps_T\pm h)$.
These probabilities equal $D_\infty(\delta_T,\eps_T\pm h)$ by
\eqref{eq:even} and Corollary~\ref{cor:drift}. The two tolerances
eventually lie in a slightly larger compact subinterval of $(0,1/2)$.
Corollary~\ref{cor:compact} and uniform continuity of $B_{K,\eps}$
on that interval give
\[
 \trilog(I_\pm)=A_T+B_{K,\eps_T\pm h}+o(1)
               =A_T+B_{K,\eps_T}+o(1).
\]
Since $\exp(\log_3 T)=\log U$, eventually
$\log_2(1/I_-)\le\nu'\log U$ with $\nu'=\nu e^{-\gamma}<\nu$.
Consequently
\[
 E_T/I_-\le C\exp(U^{\nu'}-c_1 U^\nu)=o(1).
\]
Both $I_\pm$ tend to zero. The two bounds in \eqref{eq:nearby}
are positive and below $e^{-1}$ eventually. Their triple logarithms
differ from those of $I_\pm$ by $o(1)$, since multiplication by
$1+o(1)$ changes the first logarithm of the reciprocal by $o(1)$.
The squeeze proves \eqref{eq:jointsecond}.
\end{proof}

The lower and upper restrictions on $b$ in \eqref{eq:chooseb}
cease to overlap at $\nu=\beta_\sharp$. Thus this proof requires
a strict margin in \eqref{eq:offset} and does not establish optimality.

\subsection{A necessary condition for a successful shift}
\begin{prop}\label{prop:obstruction}
Suppose $\delta_T=|\lambda_T|-r\to0^+$ and $0<\eps_T\le\eps_0<1/2$.
For all sufficiently large $T$, the existence of even one successful
shift in \eqref{eq:event} implies
\begin{equation}\label{eq:obstruction}
 A_T+\log_2(1/\eps_T)\le \log_2 T+O_{K,\eps_0}(1).
\end{equation}
\end{prop}
\begin{proof}
At such a $\tau$ the gap $g=|\eta_T|\tau-2r$ lies in $(0,2\delta_T]$.
Order the two disks from lower to upper. Absorb the lower shift into
$V(s)=\zeta(s+\ii\min\{\tau,(1+\eta_T)\tau\})$. The two targets may
be interchanged. Use the rectangle of Section~\ref{sec:geometry} for
$R=r$. Its image lies in $K'$, and all heights after translation are
comparable to $T$. The pointwise Euler summation estimate in the proof
of Proposition~\ref{prop:finite} therefore gives
$|V|\ll_K T^{1-a}$ throughout the rectangle.

Write $\ell=\log(1/\eps_T)$. If $\eps_T\le1/64$, put
\[
 W=V-1,\qquad U_0=\log\bigl(|4W(1-W)|/(5\eps_T)\bigr).
\]
On the vertical sides $|4W(1-W)|\le4\eps_T(1+\eps_T)<5\eps_T$.
At some point of the horizontal midline $|W|=1/2$, giving
$U_0\ge\ell-\log5\gg\ell$. For $1/64<\eps_T\le\eps_0$, choose a
polynomial $q$ by Mergelyan's theorem that approximates $0$ and $1$
within $1/16$ on the disjoint closed disks of radius $\eps_0$ about
$1$ and $2$, respectively. Set $W=q(V)$ and $U_0=\log|8W(1-W)|$.
Again $U_0\le0$ on both vertical sides, and $U_0\ge\log2\gg\ell$
somewhere on the midline.

In both cases $U_0\le C_{K,\eps_0}(\ell+\log T)$ on the horizontal
sides. The subharmonic comparison \eqref{eq:major} gives
$\ell\ll_{K,\eps_0}e^{-S(g)}(\ell+\log T)$. For small $g$ we can
absorb the first term on the right, obtaining $e^{S(g)}\ell\ll_{K,\eps_0}
\log T$. Taking logarithms and using
$S(g)\ge S(2\delta_T)=A_T+O_K(\sqrt{\delta_T})$ proves the assertion.
\end{proof}

\subsection{Real coefficients for a common logarithm}\label{sec:phasevolume}

The phase translation in the next subsection requires an approximation
to $H_j=c_j-G$ on $K_j$, where the same analytic function $G$ occurs on
both disks. Two facts reduce the length of the prime sum. The common
part cancels along the shared side in \eqref{eq:loops}, and harmonic
comparison across the gap controls the difference $c_1-c_2$.
Write
\[
 \mathfrak R=\{z:|\Rea z|\le3r,\ |\Ima z|\le B_0\},\quad
 B_0=r+m/8,\qquad s(z)=s_0+\ii(2r+g)/2+\ii z .
\]
This rectangle is the union of the two boxes used in \eqref{eq:loops}.

\begin{lem}[Simultaneous approximation for real phase increments]\label{lem:pvreal}
There is a $g_0=g_0(K)>0$ with the following property.
Fix $a_1>0$. For $C_2=C_2(K,a_1)\ge2$ sufficiently large
and all $A\ge A_0(K,C_2)$, put
\[
 L=C_2 A,\qquad P=e^L,\qquad \mathcal S_T=\{p:e^A<p\le P\}.
\]
Except on an event of probability at most $\exp(-e^{A/2})$ in the
phases of $\mathcal S_T$, the following holds simultaneously for
$0<g\le g_0$ and $0<\eps<1/2$ satisfying
\begin{equation}\label{eq:pvbudget}
 A e^{-S_R}\ge a_1\ell,\qquad R=r+g^2,\qquad \ell=\log(1/\eps).
\end{equation}
Suppose $G$ is holomorphic near $s(\mathfrak R)$ with
$\norm{G}{s(\mathfrak R)}\le e^A$ and
$\norm{G-c_j}{K_j}\le\log 2$ for constants $c_j\in\C$.
Set $H|_{K_j}=H_j|_{K_j}$ with $H_j=c_j-G$. There exist
$b_p\in[-1,1]$ such that
\begin{equation}\label{eq:pvreal}
 \left\|H-\sum_{p\in\mathcal S_T}b_p\ii X_p p^{-s}\right\|_E
 \le\xi,\qquad \xi=\eps/64 .
\end{equation}
\end{lem}
\begin{proof}
\key{The difference of the constants.}
Put $D=|c_2-c_1|$. We claim that
\begin{equation}\label{eq:pvjump}
 D\le4\exp(C_K A e^{-S(g)}).
\end{equation}
It suffices to treat $D\ge4$. In the bipolar rectangle for the
\emph{original} radius $r$, apply \eqref{eq:major} to
\[
 u=\log\left|\frac{(G-c_1)(G-c_2)}{D}\right|,
\]
with the coordinate maps understood. The image in the $z$-plane
lies in $\mathfrak R$ since $2r/\beta<\min\{m/8,r/8\}$ in
Section~\ref{sec:geometry}. On the vertical sides we have
$u\le\log((\log2)(1+(\log2)/D))<0$. On the horizontal sides
$u\le2A+O(1)$ since $|c_j|\le e^A+\log2$. The two endpoints of the
horizontal midline give values of $|G-c_1|$ on opposite sides of
$D/2$. At an intermediate point $|G-c_1|=D/2$, hence
$|G-c_2|\ge D/2$ and $u\ge\log(D/4)$. This proves \eqref{eq:pvjump}.

\key{Sector counts and separation.}
Set $H_0=3e^A$, so $|H_j|\le H_0$ on $s(\mathfrak R)$.
Cover $[A,L]$ by the intervals $[u,2u]$ with
$u=2^j A$, $j\ge0$, $2u\le L$, and the additional interval $[L/2,L]$.
With $\gamma$ from Lemma~\ref{lem:prime}, divide each interval into
$\lceil10u^2/\gamma\rceil$ equal cells, open on the left and closed on
the right, ignoring the left endpoint of the whole interval.
Their lengths are between $\gamma/(11u)$ and $\gamma/(10u)$ for
large $A$. By exactly the estimate for $\vartheta$ in that lemma,
a cell starting at $w$ contains the logarithms of
$N_w\gg_K e^w/u^2$ primes of $\mathcal S_T$.
Partition the unit circle into sixteen equal sectors. For each cell
and sector the number of $\ii X_p$ in that sector is binomial with
parameters $N_w$ and $1/16$. By Hoeffding's inequality \cite{hoeff}
the probability that this number is less than $N_w/32$ is at most
$\exp(-N_w/512)$. There are $O_K(L^2)$ cells in total and
$N_w\gg_K e^A/A^2$ for every cell. With $C_2$ fixed, a union bound
gives an exceptional probability at most $\exp(-e^{A/2})$.
Fix phases for which all the counts hold. These conditions depend
only on the block phases and precede any choice of $g,G$ or $\mu$.

For a complex measure $\mu$ on $E$ of total variation one, the support
function of the real coefficient box in \eqref{eq:pvreal} is
\[
 \mathcal H(\mu)=\sum_{p\in\mathcal S_T}
        |\Rea(\ii X_p I_\mu(\log p))|.
\]
Assume this sum is smaller than $H_0$. On any of the covering
intervals set $J(y)=e^{\sigma_* y}I_\mu(y)$,
$M=\max|J|$ and $|J(y_*)|=M$. For $M\ge1$ the polynomial derivative
bound of Lemma~\ref{lem:prime} gives, on a one-sided interval of
length $\gamma/u$ starting at $y_*$ and lying in $[u,2u]$,
\[
 |J(y)-J(y_*)|\le 2/16+3M/16\le5M/16 .
\]
Here the two Taylor errors each contribute $1/16$, and the variation
of the polynomial contributes at most $3M/16$. The interval contains
a full cell.
For the sector containing $e^{-\ii\arg J(y_*)}$, every prime counted
in that sector and cell satisfies
\[
 \Rea(\ii X_p J(\log p))
 \ge\bigl(\cos(\pi/8)-5/16\bigr)M>M/2 .
\]
Thus the support function is at least
$c_K M e^{(1-\sigma_*)w}/u^2\ge M$ for large $A$.
This proves $|I_\mu(y)|\le H_0e^{-\sigma_* y}$ on $[A,L]$,
including intervals with $M<1$.

\key{Control of the entire truncation.}
Use $F,F_L$ and $R_L=F-F_L$ from \eqref{eq:cauchy}. The transform
bound just obtained suffices for \eqref{eq:FL} and \eqref{eq:seed},
and hence for the propagation in Lemma~\ref{lem:entry}. In particular,
\begin{equation}\label{eq:pvouter}
 |R_L(s(z))|\le C_K e^{A-c_K L}
\end{equation}
on $\partial\mathfrak R$, on the two entrances for $R=r+g^2$ and
on the end segments of the shared side specified in that lemma.
On $\partial\mathfrak R$ the distance to the original disks is bounded
below independently of $g$. Thus $F(s(z))=O_K(1)$ there.
Taking $C_2$ sufficiently large gives $F_L(s(z))=O_K(1)$ on this
outer boundary. The maximum modulus principle for the entire function
$F_L$ now gives
\begin{equation}\label{eq:pvmaximum}
 \sup_{z\in\mathfrak R}|F_L(s(z))|\le C_K .
\end{equation}
This step uses holomorphy across the disks, which need not hold for $F$.

\key{Integration on the shared side.}
Work in the bipolar rectangle for the \emph{enlarged} radius $R=r+g^2$.
Its image lies in $\mathfrak R$ and avoids the original disks.
The proof of Lemma~\ref{lem:normalize} gives
$g|F(s(z))|\le (8/r)|W_g(z)|$, with $|W_g|\ge1$ and
$|W_g|\ll_K1$ on the shared side. By \eqref{eq:pvmaximum} we may use
the normalization
\[
 \widetilde V(z)=\frac{g R_L(s(z))}{C_K W_g(z)},\qquad
 |\widetilde V(z)|\le1
\]
throughout the image, with a constant independent of $A$.
At the two entrances \eqref{eq:pvouter} gives
$|\widetilde V|\le\exp(-c'_K L)$ for all sufficiently large $C_2$.
Applying \eqref{eq:minor} to $\log|\widetilde V|$ gives, on $X=0$,
\[
 |R_L(s(z))|\le C_Kg^{-1}\exp(-B\cosh(\omega Y)),\qquad
 B=c''_K L e^{-S_R}.
\]
The bound also holds if $\widetilde V$ vanishes identically.
By \eqref{eq:pvbudget} and $\ell\ge\log2$ we can take $B\ge1$.
Let $J_g$ denote the part of the shared side parametrized by $X=0$
in the $s$-plane. For $|Y|\le\pi/(2t_R)$, \eqref{eq:jac} bounds the
line element by $C_Kg\,\dd Y$. On the rest of $J_g$ the image has
bounded length and $\cosh(\omega Y)\ge e^{S_R/2}/2$. Thus
\[
 \int_{J_g}|R_L(w)|\,|\dd w|
 \ll_K \int_{\R} e^{-B\cosh(\omega Y)}\,\dd Y
       +g^{-1}e^{-B e^{S_R/2}/2}\ll_K e^{-B},
\]
using $\cosh x\ge1+x^2/2$ and $e^{S_R/2}/2\ge1+\log(1/g)$.

In \eqref{eq:loops} the two orientations along $J_g$ are opposite.
Combining the integrals there leaves $H_1-H_2=c_1-c_2$.
Use \eqref{eq:pvouter} on the remaining parts of both contours.
By \eqref{eq:pvjump} and $S_R-S(g)=O_K(\sqrt g)$, we obtain
\begin{align*}
 \left|\int_E H\,\dd\mu\right|
 &\le C e^{2A-cL}+C D\exp(-c' L e^{-S_R})\\
 &\le C e^{-(c C_2-2)A}
       +4C\exp\bigl(-(c'C_2-C')A e^{-S_R}\bigr)
 \le \eps/64 .
\end{align*}
Here $c,c',C,C'$ depend only on $K$. For the last step use
$A\ge A e^{-S_R}\ge a_1\ell$ and $\ell\ge\log2$, increasing $C_2$
once in terms of $K,a_1$. This completes the case $\mathcal H(\mu)<H_0$.
If $\mathcal H(\mu)\ge H_0$, then $\Rea\int H\,\dd\mu\le\mathcal H(\mu)$
directly. In both cases the pairing is at most $\mathcal H(\mu)+\xi$
in real part. Real Hahn--Banach separation as in \eqref{eq:dual}
proves \eqref{eq:pvreal}.
\end{proof}

\subsection{Relative error from translation of prime phases}\label{sec:volume}
\begin{proof}[Proof of Theorem~\ref{th:relative}]
\key{Choice of parameters.}
Fix $0<c<\bar\kappa$. First choose $c<\rho<\bar\kappa$ and then
\[
 0<\nu<\frac{2(\bar\kappa-\rho)}{1+2\bar\kappa}.
\]
For definiteness one can take the midpoint in each choice.
Proposition~\ref{prop:nearby} applies with $h=U^{-\rho}$.
The geometric estimates of Lemma~\ref{lem:pvreal} retain the
original $a,\kappa$ from \eqref{eq:parameters}.
Write $\eps=\eps_T$, $\ell=\log(1/\eps)$ and
\[
 I=I(\lambda_T,\eps)=D_\infty(\delta_T,\eps),\qquad
 I_\pm=I(\lambda_T,\eps\pm h),\qquad V=\log_2(1/I).
\]
Here $I>0$ by Corollary~\ref{cor:drift} and \eqref{eq:even}.
By Theorem~\ref{th:main} and \eqref{eq:joint} we have
\begin{equation}\label{eq:pvscale}
 V\asymp_{K,\eps_0} e^{A_T}\ell=e^{-\Delta_T}\log U,\qquad
 V\to\infty,\qquad \ell=o(V),\qquad I=\exp(-e^V).
\end{equation}
Let $C_V=C_V(K,\eps_0)$ be an upper comparison constant in
\eqref{eq:pvscale}. For now suppose $\Delta_T\ge0$ eventually.
Then $V\le C_V\log U$, $\ell=o(\log U)$ and $h=o(\eps)$.
Hence $\eps+h$ is eventually less than $\eps_1=(\eps_0+1/2)/2$.

\key{Discarding small gaps.}
Put $A=4\max\{V,\log\log U\}$. By \eqref{eq:even} and \eqref{eq:time},
$I_\pm$ are integrals over $0<g\le2\delta_T$, with factor $1/(r+\delta_T)$.
Retain the gaps for which
\[
 e^{S(g)}\ell\le C_1 A .
\]
On all other gaps Proposition~\ref{prop:pair} gives
\[
 \log_2(1/Q(2r+g,\eps+h))\ge
 c_{K,\eps_1}e^{S(g)}\log(1/(\eps+h))\ge 2A
\]
if $C_1$ is large enough, since $\log(1/(\eps+h))=\ell+o(1)$ and
$\ell\ge\log2$. The discarded contribution to $I_+$ is
$O_K(\exp(-e^{2A}))$. For each retained gap, \eqref{eq:scale}
gives $A e^{-S_R}\ge\ell/(2C_1)$ with $R=r+g^2$.
Choose $C_2$ from Lemma~\ref{lem:pvreal} for $a_1=1/(2C_1)$ and
put $L=C_2 A$, $P=e^L$ and $\xi=\eps/64$.

Only after fixing $\eps_1,C_1,C_2$ choose $M=M(K,\eps_0,c)>0$ so that
\[
 C_V e^{-M}\le\min\left\{\frac{\nu}{2},\frac{\rho-c}{24C_2}\right\}.
\]
Under $\Delta_T\ge M$, we have $V\le C_V e^{-M}\log U$.
Since $\log\log U=o(\log U)$, the definition of $A$ gives
$3L=12 C_2\max\{V,\log\log U\}\le(\rho-c)(\log U)/2$
eventually. Using $\ell=o(\log U)$, we obtain
\begin{equation}\label{eq:pvsize}
 V\le(\nu/2)\log U,\qquad 3L+2\ell\le(\rho-c)\log U .
\end{equation}
This choice also applies when $\Delta_T\to+\infty$. In that case
$V+L+\ell=o(\log U)$. The choice of $M$ depends on $c$ and gives
no numerical threshold for the relative estimate.

\key{One translation on each small cube.}
Fix a retained gap. All sets $s(\mathfrak R)$ for these gaps lie in
a fixed compact subset of $\Rea s>1/2$. By the proof of \eqref{eq:gauss}
on a slightly larger compact set, the probability that the random
logarithm $G$ exceeds $e^A$ in norm there is at most
$C_K\exp(-c_K e^{2A})$. Call a configuration good if the norm is
at most $e^A$ and the sector counts of Lemma~\ref{lem:pvreal} hold.
Thus the unconditional probability of a bad configuration satisfies
\[
 \Prob(\mathrm{bad})\le \exp(-e^{A/2})+C_K\exp(-c_K e^{2A}).
\]

Let $\mathcal S_T=\{p:e^A<p\le P\}$ and condition on all phases
outside $\mathcal S_T$. For almost every choice
the remaining infinite series converges locally uniformly, and we may
vary all the block angles $\theta=(\theta_p)_{p\in\mathcal S_T}$.
Let $d=|\mathcal S_T|\le P$. On this $d$-dimensional torus use a
translated product grid of half-open cubes with side
$\Delta=2\pi/\lceil 2\pi P^2\rceil$. Lift each cube to a box in
$\R^d$ for the estimates below, including cubes that cross angle zero.
Consider a cube containing a good configuration $\theta^0$ that
succeeds at tolerance $x=\eps+h$. Fix one such $\theta^0$. On $K_j$
we have
\[
 G_{\theta^0}=\Log Z_{\theta^0}+2\pi\ii k_j
\]
for an integer $k_j$, constant on $K_j$ by connectedness. Put
$c_j=\log j+2\pi\ii k_j$. Then
\[
 \norm{G_{\theta^0}-c_j}{K_j}\le -\log(1-x/j)<\log 2 .
\]
The same $G_{\theta^0}$ is analytic near $s(\mathfrak R)$ and has
norm at most $e^A$ on $s(\mathfrak R)$. Lemma~\ref{lem:pvreal}
therefore gives a direction $b=(b_p)$ via \eqref{eq:pvreal} for
$H_j=c_j-G_{\theta^0}$.

Write $D_b$ for differentiation in direction $b$. Then
\[
 D_b G_\theta(s)=\sum_{p\in\mathcal S_T}
 b_p\frac{\ii e^{\ii\theta_p}p^{-s}}{1-e^{\ii\theta_p}p^{-s}} .
\]
At $\theta^0$ the difference from the linear sum in \eqref{eq:pvreal}
has norm on $E$ at most $C_K\sum_{p>e^A}p^{-2a}
\ll_K e^{-2\kappa A}=o(\eps)$. The first two angular derivatives
of each term of the logarithm are uniformly bounded on $E$,
and mixed derivatives between different primes vanish.
Consequently both $G_\theta$ and $D_bG_\theta$ differ from their
values at $\theta^0$ by $O_K(P\Delta)=O_K(P^{-1})=o(\eps)$.
Both small error estimates use $\ell=o(A)$.
Put $t=32h/\eps$. By \eqref{eq:pvsize}, $t\to0$ and
\begin{equation}\label{eq:pvloss}
 \frac{tP}{\eps}+tP^3\le64\exp(3L+2\ell-\rho\log U)
 \le64U^{-c}.
\end{equation}
Taylor's formula, with remainder
$O_K(t^2P)$, now gives on each $K_j$ for all points of the cube
\begin{equation}\label{eq:pvdeform}
 \left|G_{\theta+tb}-
   \big((1-t)G_\theta+t(\log j+2\pi\ii k_j)\big)\right|
 \le t(\xi+o(\eps))\le t\eps/32 .
\end{equation}
Indeed, the error in the derivative is at most $\xi+o(\eps)$ at
$\theta^0$. Moving to $\theta$ changes both the derivative and the
desired increment by $O_K(P\Delta)$. After division by $t$ the
Taylor remainder is $O_K(tP)=o(\eps)$.

If $\theta$ is successful at $x$ in the same cube, it has the
same branch indices as $\theta^0$. Indeed both principal logarithms
have imaginary parts in $(-\pi/2,\pi/2)$ and
$\|G_\theta-G_{\theta^0}\|_E=o(1)$. Write
$Z_\theta=j(1+z)$ on $K_j$, so $|z|<x/j<1/2$.
The exponential of the central expression in \eqref{eq:pvdeform}
is $j(1+z)^{1-t}$ on the principal branch. On the segment from $0$ to $z$
we have $|1+w|\ge1/2$, so integrating the derivative gives
\[
 j|(1+z)^{1-t}-1|\le x(1-t)2^t\le x(1-t/4)
 \qquad (0\le t\le1).
\]
For the last inequality use concavity of $(1-t)2^t$ and
$\log 2-1<-1/4$. Since $|j(1+z)^{1-t}|\le5/2$ and $|e^w-1|\le2|w|$
for $|w|\le1/2$, equation \eqref{eq:pvdeform} gives
\[
 \|Z_{\theta+tb}-j\|_{K_j}
 \le x(1-t/4)+5t\eps/32
 \le x-3t\eps/32=\eps-2h<\eps-h .
\]
Thus one translation works for every successful point of the cube.

\Needspace{7\baselineskip}
\key{Relative volume and averaging.}
Since $tP^3=o(1)$, we have $2t<\Delta$ eventually.
For a fixed grid retain only the points of each cube whose angular
distances from every face exceed $t$. The translated retained points
stay in their original cubes. Translation preserves Haar volume and
the images from distinct cubes are disjoint. Hence for the fixed
outside phases the conditional probability of success at $\eps-h$
dominates the conditional volume of the good successful points at
$\eps+h$ retained by the grid. Average this inequality over the
grid origin uniformly in $[0,\Delta)^d$. Each point is retained
with probability
\[
 (1-2t/\Delta)^d\ge1-O(tP^3)=1-o(1).
\]
Only the measure of the original retained set occurs on the right
of the volume inequality, so no measurable choice of representatives
or directions across different grids or outside phases is required.

Now integrate over the outside phases. Writing
$Q_\pm(g)=Q(2r+g,\eps\pm h)$ and denoting success at the wider
tolerance by $\mathcal A_+(g)$, we obtain
\begin{align*}
 Q_-(g)
 &\ge (1-2t/\Delta)^d
       \Prob\bigl(\mathcal A_+(g)\cap\{\mathrm{good}\}\bigr)\\
 &\ge (1-2t/\Delta)^d
       \bigl(Q_+(g)-\Prob(\mathrm{bad})\bigr).
\end{align*}
The last probability is unconditional. No bound on it for each
fixed choice of the outside phases is needed. On integrating over the
retained gaps and restoring the discarded part of $I_+$, we find
\[
 I_-\ge (1-O(tP^3))(I_+-\mathcal E),\qquad
 0\le\mathcal E\ll_K e^{-e^{2A}}+e^{-e^{A/2}}+e^{-c_K e^{2A}} .
\]
Since $I=\exp(-e^V)$ and
$e^{A/2}\ge\max\{e^{2V},(\log U)^2\}$, we have
$\mathcal E/I=O_{K,N}(U^{-N})$ for every fixed $N>0$.
Using $I_-\le I\le I_+$, we conclude that
\[
 \frac{I_\pm}{I}=1+O(tP^3)+O_{K,N}(U^{-N}).
\]

\key{Return to finite height.}
By \eqref{eq:pvsize}, $e^V\le U^{\nu/2}$. Proposition~\ref{prop:nearby}
therefore gives, for every fixed $N>0$,
\[
 \frac{E_T}{I}\le C\exp(U^{\nu/2}-c_1 U^\nu)
 =O_{K,\eps_0,c,N}(U^{-N}).
\]
Insert these estimates in
\[
 \frac{I_--E_T}{I}\le\frac{D_T(\eps_T)}{I}\le
 \frac{I_++E_T}{I}.
\]
Taking $N>c$ and using \eqref{eq:pvloss} proves part~\textup{(ii)}.
For part~\textup{(i)}, each fixed $c$ gives a fixed $M$ which
$\Delta_T$ eventually exceeds.
Finally $I\to0$ by \eqref{eq:pvscale}. The relative estimate gives
eventual positivity and $\trilog(D_T(\eps_T))=\trilog(I)+o(1)$.
The remaining assertion follows from Theorem~\ref{th:main}.
\end{proof}

\section{The second-order constant for a symmetric pair of disks}\label{sec:numeric}
Take $s_0=3/4$, $r=1/10$, and $\eps=1/10$. Then $C_r=\pi^2/(4\sqrt5)$. The disk radius determines the leading term. The sign of the second-order term depends on the ratio of the accuracy factor to the geometric factor. We give rigorous numerical bounds for both.

\begin{thm}[A positive second-order term]\label{th:example}
For these parameters, the quantities defined in \eqref{eq:geomcoeff} and \eqref{eq:univtype} satisfy
\begin{align}
 0.20204677014922841&\color{cobalt}<\Gamma_K<0.20204677014922843,\label{eq:numGamma}\\
 0.59760610&\color{cobalt}<\Theta_{1/10}\le0.60830.\label{eq:numTheta}
\end{align}
Consequently, taking limits in the order specified in Theorem~\ref{th:second}, we have
\begin{equation}\label{eq:numB}
 \resultbox{ 1.08443263<
 \lim_{\delta\downarrow0}\left(\trilog(D_\infty(\delta,1/10))-
 \frac{\pi^2}{4\sqrt{5\delta}}\right)<1.10216898 .}
\end{equation}
\end{thm}

Appendices~\ref{app:constants} and~\ref{app:upper} contain the two programs used in the proof. The first verifies the geometric factor, the lower bound for the accuracy factor and the logarithmic conversions. The second tests the upper bound for the accuracy factor. Section~\ref{sec:audit} gives an independent verification of all three numerical bounds, with the complete program in Appendix~\ref{app:independent}.

\subsection{The geometric factor from harmonic functions on two strips}
For this section only, put
\[
 \xi=-4\ii z,\qquad \lambda_0=4/5,\qquad w=\lambda_0/\xi,\qquad
 k_0=\pi/4,\qquad\omega=\pi/2 .
\]
By the definitions in Section~\ref{sec:second}, the outer strip is $|\Rea\xi|<1$ and its boundary values are $(1+\Rea\xi)/4$. The exterior of the two tangent disks is described by $|\Ima w|<1$. In the $\xi$-plane both circles lie in $|\xi|\le\lambda_0$. The annulus $\lambda_0<|\xi|<1$ thus admits expansions of both families of harmonic functions.

Let $b_m$ and $v_m$ be the coefficients of $x^m$ in $\omega x\csc(\omega x)$ and $\omega x\cot(\omega x)$, respectively. Both functions are even with constant term $1$. The partial fraction expansion of the cotangent and the identity $\csc u=\cot(u/2)-\cot u$ give, for positive even $m$,
\[
 v_m=-2^{1-m}\zeta(m),\qquad b_m=-(1-2^{1-m})v_m,\qquad
 |b_m|\le 2^{1-m},\quad |v_m|\le4\cdot 2^{-m}.
\]
The bound for $|b_m|$ also follows directly from the alternating series estimate $\sum_{l\ge1}(-1)^{l-1}l^{-m}\le1$. Define
\[
 G_0(\xi)=\log|\tan(k_0\xi)|,\qquad
 D_n=\frac{(-1)^{n-1}}{(n-1)!}\left(\frac{\dd}{\dd \xi}\right)^{n-1}\quad (n\ge1),
\]
\[
 G_n(\xi)=
 \begin{cases}
 D_n(\omega\cot(\omega\xi)),& n\text{ odd},\\
 D_n(\omega\csc(\omega\xi)),& n\text{ even}.
 \end{cases}
\]
On $\Rea\xi=\pm1$, the functions $G_0$ and $\Rea G_n$ all vanish. The distinction between odd and even $n$ is essential. The cotangent is purely imaginary on these lines and the cosecant is real, so the asserted vanishing follows by differentiation in the imaginary direction. For the second family put
\[
 F_0(w)=\log|\coth(k_0 w)|,\qquad
 F_n(w)=(\ii\lambda_0)^n
   \left[D_n(\omega\csc(\omega\xi))\right]_{\xi=\ii w}\quad(n\ge1).
\]
On $\Ima w=\pm1$, the functions $F_0$ and $\Rea F_n$ all vanish. Indeed, $F_1=\lambda_0\omega/\sinh(\omega w)$, and $F_n$ is the derivative of order $n-1$ of $F_1$ multiplied by $(-\lambda_0)^{n-1}/(n-1)!$.

In the common annulus write, for $n\ge1$,
\[
 G_n=\xi^{-n}+\sum_{k\ge0}B_{nk}\xi^k,\qquad
 F_n=\xi^n+\sum_{k\ge0}A_{nk}\xi^{-k}.
\]
For $n=0$ the leading terms are $\log|k_0\xi|$ and $\log|\xi/(\lambda_0 k_0)|$, respectively, and the remainders are the real parts of the corresponding series. Expansion gives $A_{00}=B_{00}=0$, $B_{0k}=b_k/k$, $A_{0k}=-(\ii\lambda_0)^k b_k/k$ for $k\ge1$, and, for $n\ge1$,
\begin{align*}
 B_{nk}&=(-1)^{n-1}\binom{n+k-1}{n-1}
 \begin{cases}v_{n+k},& n\text{ odd},\\ b_{n+k},& n\text{ even},\end{cases}\\
 A_{nk}&=(\ii\lambda_0)^{n+k}(-1)^{n-1}\binom{n+k-1}{n-1}b_{n+k}
 \qquad(k\ge0).
\end{align*}
All the coefficients are real. In particular the constant terms $A_{n0}$ must be retained. For example, the expansion $F_2=\xi^2+\lambda_0^2 b_2+O(\xi^{-2})$ at infinity has a nonzero constant term.

\Needspace{5\baselineskip}
\subsection{Matching equations and truncation errors}
Choose real coefficients $c_n,d_n$ with $d_0=c_0$ to match the logarithmic terms in
\[
 U_{\rm in}=c_0 F_0+\sum_{n=1}^N c_n\Rea F_n,\qquad
 U_{\rm out}=\frac{1+\Rea\xi}{4}+d_0 G_0+\sum_{n=1}^N d_n\Rea G_n .
\]
Equating the constant terms and the coefficients of the first $N$ positive and negative powers gives
\begin{equation}\label{eq:match}
 \begin{aligned}
 c_0\log(\lambda_0 k_0^2)+\sum_{n=1}^N(d_nB_{n0}-c_n A_{n0})&=-1/4,\\
 c_k&=\mathbf1_{\{k=1\}}/4+\sum_{n=0}^N d_n B_{nk},\\
 d_k&=\sum_{n=0}^N c_n A_{nk}\qquad(1\le k\le N).
 \end{aligned}
\end{equation}
\key{Harmonic continuation.} In the new coordinates the domain and the two open sets covering it are
\[
 D=\{\xi\ne0:|\Rea\xi|<1,\ |\Ima(\lambda_0/\xi)|<1\},\qquad
 D_i=D\cap\{|\xi|<1\},\qquad D_o=D\cap\{|\xi|>\lambda_0\}.
\]
On $D_o$ the possible singularities of the $G$ family lie in $2\Z$ and are excluded by $|\Rea\xi|<1$ and $|\xi|>\lambda_0$. At either infinite end the tangent and cotangent have finite nonzero limits and the cosecant tends to zero. Thus $G_0$ and each $\Rea G_n$ are bounded there. On $D_i$ we have $|w|>\lambda_0$ and $|\Ima w|<1$, which exclude all possible singularities in $2\ii\Z$ of the $F$ family. Here $F_0$ and each $F_n$ for $n\ge1$ tend to zero exponentially as $|\Rea w|\to\infty$. Both logarithms of moduli are locally real parts of holomorphic logarithms, so no global choice of branch is needed.

Let $P_{>N}$ be the series of positive powers of degree $k>N$ from the $G$ family in $U_{\rm out}$, with its coefficients $d_n$, and let $Q_{>N}$ collect the powers $\xi^{-k}$ with $k>N$ from the $F$ family in $U_{\rm in}$. For fixed $N$ the coefficient estimates above give normal convergence for $|\xi|<2$ and $|\xi|>\lambda_0/2$, respectively. In particular both corrections are bounded on their respective patches. On the full open annulus $\lambda_0<|\xi|<1$, equation~\eqref{eq:match} gives
\[
 U_{\rm in}+\Rea P_{>N}=U_{\rm out}+\Rea Q_{>N}.
\]
The left side on $D_i$ and the right side on $D_o$ therefore define a single bounded harmonic function $U$ on $D$. It extends continuously to the finite boundary, including the contact point $\xi=0$, where the inner expression tends to zero.

Set $M=N+1$ and write
\begin{align*}
 T_o&=10(2/5)^M\left(\frac{|c_0|}{M}+
 \sum_{n=1}^N|c_n|\binom{n+M-1}{n-1}(2/5)^n\right),\\
 T_i&=20(2/5)^M\left(\frac{|d_0|}{M}+
 \sum_{n=1}^N|d_n|\binom{n+M-1}{n-1}2^{-n}\right).
\end{align*}
For $|\xi|\ge1$ the negative power tail is bounded by $T_o$, and for $|\xi|\le\lambda_0$ the positive power tail is bounded by $T_i$. Indeed, for fixed $n\ge1$ and $k\ge M$, the ratio of successive majorants is at most $(2/5)(n+k)/(k+1)\le4/5$. The logarithmic terms have tails with successive ratios at most $2/5$. Thus five times the first majorant bounds each tail. The inner circles and outer lines lie in these respective ranges for the positive and negative tails. Thus on the finite boundary $|U-h_0|\le L:=\max(T_o,T_i)$, with $h_0$ in the $\xi$-coordinate. For $\eta>0$ the harmonic function
\[
 L+\eta\cos(\Rea\xi)\cosh(\Ima\xi)
\]
dominates both signs of $U-h_0$ also on the artificial ends $|\Ima\xi|=R$ for all sufficiently large $R$, since $\cos(\Rea\xi)\ge\cos 1>0$. Apply the maximum principle on the truncated domain, let $R\to\infty$ and then $\eta\downarrow0$. This proves $|U-h_0|\le L$ throughout $D$.

\key{The first mode at either end.} For $\nu=\pm1$, the section
$z=2r/(X-\nu\ii t)$ corresponds to $w=\nu t+\ii X$. For all $t>\lambda_0$
and $|X|\le1$ we have $|\xi|\le\lambda_0/t<1$. Write
\[
 H_\nu(t,X)=h_0\left(\frac{2r}{X-\nu\ii t}\right),\qquad
 u_\nu(t)=\int_{-1}^1 H_\nu(t,X)\cos(\omega X)\,\dd X.
\]
The change of variables preserves harmonicity. The function $H_\nu$ has continuous zero data on $X=\pm1$. Odd reflection across each straight side gives a harmonic extension near every finite point of either side for $t>\lambda_0$. We may therefore differentiate on compact $t$-intervals and integrate twice by parts. With $\phi(X)=\cos(\omega X)$,
\[
 u_\nu''=-\int_{-1}^1\partial_X^2 H_\nu\,\phi\,\dd X
 =[-\partial_X H_\nu\,\phi+H_\nu\phi']_{-1}^1
   -\int_{-1}^1H_\nu\phi''\,\dd X
 =\omega^2 u_\nu .
\]
The two boundary terms vanish separately. Boundedness excludes the growing exponential. Hence $e^{\omega t}u_\nu(t)$ equals $a_\nu$ from \eqref{eq:geomcoeff} even at $t=1$.

At $w=\nu t+\ii X$ one has the absolutely convergent expansions
\[
 F_0=2\Rea\sum_{\substack{l\ge1\\l\ {\rm odd}}}
 \frac{e^{-\nu l\omega w}}{l},\qquad
 F_1=2\nu\lambda_0\omega\sum_{\substack{l\ge1\\l\ {\rm odd}}}e^{-\nu l\omega w}.
\]
The series for $F_1$ can be differentiated term by term near $t=1$. Only $l=1$ survives projection onto $\phi$, whose squared integral is one. On this section $|\xi|\le\lambda_0$, so $|h_0-U_{\rm in}|\le L+T_i$. We obtain
\begin{equation}\label{eq:geotail}
 \left|a_\pm-2c_0-2\sum_{n=1}^N
 \frac{(\pm\lambda_0\omega)^n c_n}{(n-1)!}\right|
 \le \frac4\pi e^\omega\big(T_i+\max(T_o,T_i)\big).
\end{equation}
The factor $4/\pi$ is $\int_{-1}^1\phi(X)\,\dd X$, and the sign in the $n$th power follows from applying $(-\lambda_0\partial_w)^{n-1}/(n-1)!$ to $F_1$.

The script takes $N=64$ and performs Gaussian elimination with interval endpoints that are integer multiples of $10^{-100}$. At each step it checks that the pivot interval excludes zero. The initial coefficient table is obtained by inverting the power series for $\sin(\omega x)/(\omega x)$. The resulting bounds are $T_o<3.23\cdot10^{-21}$ and $T_i<1.59\cdot10^{-20}$. By \eqref{eq:geotail} and $(4/\pi)e^\omega<7$,
\[
 \begin{aligned}
 1.5971574195769986150&<a_+<1.5971574195769986155,\\
 0.0063899301389068676&<a_-<0.0063899301389068681 .
 \end{aligned}
\]
Evaluating $2\sqrt{a_+a_-}$ now gives \eqref{eq:numGamma}.

\section{Numerical bounds for the accuracy factor}\label{sec:numtype}
Set $x_j=\eps/j$ and write
\[
 m_j=\tfrac12\log(j^2-\eps^2),\qquad r_j=\operatorname{artanh}(x_j),
 \qquad s_j=\arcsin(x_j)
\]
for the real center, circumradius, and inradius of the $j$th logarithmic target, respectively. Indeed, writing $w=m_j+X+\ii Y$, we have for $|Y|<\pi/2$
\[
 w\in\mathcal B_j(\eps)\quad\Longleftrightarrow\quad
 \log\cosh X-\log\cos Y\le\log\cosh r_j .
\]
This follows by expanding $|e^w-j|^2\le\eps^2$. With $X^2+Y^2$ fixed, the left-hand side of the inequality increases with $Y^2$, since $\tan Y/Y\ge1\ge\tanh X/X$. As $\cos s_j=1/\cosh r_j$, the closed disk of radius $s_j$ centered at $m_j$ lies in the target, which in turn lies in the concentric closed disk of radius $r_j$.
\Needspace{6\baselineskip}
\subsection{A polynomial test for the lower bound}
Put $d=m_2-m_1$, $a=\tfrac12\log(r_1/r_2)$, and $k_0=\pi/4$. If $q\ge\Theta_\eps$, then for every real polynomial $P(v)=\sum p_n v^n$ we have
\begin{equation}\label{eq:polytest}
 d\left|\int_{\R}
 \frac{e^{-q\cosh(\omega y)+\ii ay}}{\cosh^2(k_0 y)}
 P(\ii\tanh(k_0 y))^2\,\dd y\right|
 \ \le\ 8\sqrt{r_1r_2}\sum_n p_n^2 .
\end{equation}
To obtain the left-hand side, repeat the proof of \eqref{eq:integralnecessary} with the kernel $e^{au}\sec^2(k_0u)P(\tan(k_0u))^2$ and the constants $m_j$ on the two boundary lines. The map $v=\tan(k_0u)$ takes these lines to complementary semicircles of the unit circle, with $|\dd v|=k_0|\sec^2(k_0u)|\,|\dd u|$. Since $e^{-a}r_1=e^a r_2$, the sum of the error bounds is $\sqrt{r_1r_2}/k_0$ times the integral of $|P|^2$ around the unit circle. Orthogonality gives the right-hand side.

Take $\eps=1/10$ and $q=0.59760610$. The first column of the table gives the initial degree in each row. The remaining entries are the coefficients in ascending order, multiplied by $10^6$.
\begin{center}\small\color{navy}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{rrrrrr}
\toprule
\rowcolor{sky}
$n$ & $10^6p_n$ & $10^6p_{n+1}$ & $10^6p_{n+2}$ & $10^6p_{n+3}$ & $10^6p_{n+4}$\\
\midrule
0 & 1000000 & $-66478$ & $-148187$ & 22477 & 47000\\
5 & $-9774$ & $-19487$ & 4871 & 9352 & $-2652$\\
10 & $-4932$ & 1536 & 2782 & $-933$ & $-1651$\\
15 & 589 & 1019 & $-383$ & $-650$ & 255\\
\bottomrule
\end{tabular}
\end{center}
By conjugate symmetry, it suffices to integrate the real part. The complex integrand extends analytically to $|\Ima y|\le3/4$ and has modulus less than $12$ there. Indeed, $|\tanh(k_0 y)|\le1$, $|\cosh(k_0y)|^{-2}\le2$, $\sum|p_n|<2$, $a<0.36$, and $\Rea\cosh(\omega y)\ge0$. Cauchy's estimate therefore bounds the modulus of its fourth derivative on the real axis by $12\cdot4!/(3/4)^4$. We use the composite Simpson rule with $1800$ subintervals on each half of $[-3,3]$, so that $h=1/600$. For each tail we bound $\cosh$ from below by its tangent at the endpoint, using $q\cosh(3\omega)>33$ and $q\omega\sinh(3\omega)>50$. The total error is at most
\[
 \frac{6h^4}{180}\frac{12\cdot4!}{(3/4)^4}+\frac{8e^{-33}}{50}.
\]
With this error included, the ratio of the two sides of \eqref{eq:polytest}
lies in the interval
\[
 [1.000000001939722,\,1.000000002498748].
\]
The ratio exceeds one, so $q=0.59760610$ is inadmissible.
Since the infimum is attained, this proves the strict lower bound
in \eqref{eq:numTheta}.

\Needspace{5\baselineskip}
\subsection{An entire function for the upper bound}
Now take $q=60830/100000=0.60830$, $a_0=34720147/10^8$, and $b=\pi/8$. Set $E_q(u)=e^{q\cos(\omega u)}$. For $0<|\Rea u|<4$ define
\begin{equation}\label{eq:numA}
 A(u)=e^{-a_0u}\left[
 \frac d{2\pi}\int_{\R}
 \frac{e^{\ii a_0t-q\cosh(\omega t)}k_0}{\sin(k_0(\ii t-u))}\,\dd t
 +\sec^2(bu)P_1(\tan(bu))\right].
\end{equation}
\Needspace{9\baselineskip}
The table gives the coefficients of $P_1$ in ascending order, multiplied by $10^7$.
\begin{center}\small\color{navy}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{rrrrr}
\toprule
\rowcolor{sky}
$n$ & $10^7p'_n$ & $10^7p'_{n+1}$ & $10^7p'_{n+2}$ & $10^7p'_{n+3}$\\
\midrule
0 &670628&2288688&7839879&19589288\\
4 &32571351&98444020&72563357&253713060\\
8 &87077620&375039602&53479736&297215467\\
12 &12160073&102267878&0&0\\
\bottomrule
\end{tabular}
\end{center}
Take $m_j+E_q A$ on the left and right half-strips, with $j=1$ and $j=2$, respectively. The kernel $k_0/\sin(k_0 w)$ has residue $1$ at $w=0$, so the jump across the imaginary axis, taken as the left value minus the right value, is exactly $m_1-m_2+d=0$. As in the proof of \eqref{eq:integralsufficient}, replace the function by the constant $m_j$ where $|\Rea u|>2$ and, initially for $\Rea u\ne\pm2$, subtract the correction
\begin{equation}\label{eq:numC}
 C(u)=\sum_{x=\pm2}\frac{\operatorname{sgn}(x)}{2\pi}
 \int_{\R}\frac{e^{-q\cosh(\omega t)} A(x+\ii t)}
 {x+\ii t-u}\,\dd t .
\end{equation}
At $x=2$ the left trace minus the right trace of the piecewise
function is $e^{-q\cosh(\omega t)}A(2+\ii t)$, and at $x=-2$ it
is $-e^{-q\cosh(\omega t)}A(-2+\ii t)$. These are exactly the jumps
of $C$ on the two upward lines. The difference thus extends to an
entire function $f$. The kernel $k_0/\sin(k_0w)$ decays exponentially as $|\Ima w|\to\infty$, and its difference from $1/w$ is bounded near zero. The same subtraction of a constant from the density as before shows that $A$ is bounded on both sides of the imaginary axis in $|\Rea u|\le2$. The densities defining $C$ are bounded and integrable with bounded derivatives, so $f$ satisfies the growth condition for $q$. It remains to show that
\[
 |E_q(u)A(u)-C(u)|<s_j\qquad(\Rea u=-1,1\ \text{for }j=1,2,\ \text{respectively}).
\]
The maximum principle in the two outer half-planes and the inclusion of the inscribed disks in the targets will then give the upper bound for the accuracy factor.

\subsection{Extending the bounds from finitely many nodes to both lines}
We give the error estimates used in \texttt{verify\_upper.py}. By conjugate symmetry it suffices to consider $u=x+\ii y$ with $x=\pm1$ and $y\ge0$.

\key{Quadrature.} In both integrals use the step $h=1/16$ and the nodes $nh$, $-48\le n\le48$, with weight $h$. Denote the resulting functions by $A_*,C_*$. We prove that the combined error in the boundary expression is less than $10^{-10}$.

Suppose $F$ is holomorphic in a neighborhood of $|\Ima t|\le\tau$ and decreases faster than every power of $|\Rea t|^{-1}$ there, uniformly across the closed strip. Then
\begin{equation}\label{eq:striprule}
 \left|h\sum_{m\in\Z}F(mh)-\int_{\R}F(t)\,\dd t\right|
 \le \frac{\|F(\cdot+\ii\tau)\|_1+\|F(\cdot-\ii\tau)\|_1}
 {e^{2\pi\tau/h}-1}.
\end{equation}
Indeed, the continuous $h$-periodic function $h\sum_m F(t+mh)$ has Fourier coefficients $\int_{\R}F(t)e^{-2\pi\ii nt/h}\,\dd t$ by uniform convergence on a period. For $n>0$ shift to $\Ima t=-\tau$, and for $n<0$ to $\Ima t=\tau$. Uniform decay makes the vertical end integrals tend to zero. Each nonzero coefficient is bounded by the corresponding line norm times $e^{-2\pi|n|\tau/h}$. The Fourier series thus converges absolutely to the periodization. Evaluate at zero, remove the constant term and sum the two geometric series.

We apply \eqref{eq:striprule} with $\tau=1/2$ to the inner integrand for $|\Rea u|=1,2$ and to the outer integrand with the exact $A$ for $|\Rea u|=1$. Both are analytic on a slightly wider strip. Indeed, for $t=v+\ii s$ the real part of $\ii t-u$ is $-s-\Rea u$, separated from $4\Z$, and the outer argument $\pm2+\ii t$ stays inside one of the two components of $0<|\Rea z|<4$ and away from $u$. The integral in \eqref{eq:numA} is locally uniformly convergent there. On $|s|\le1/2$ the common weight satisfies
\[
 |e^{-q\cosh(\omega t)}|\le e^{-(q/\sqrt2)\cosh(\omega v)} .
\]
The other factors are uniformly bounded as shown below. Thus the decay hypothesis holds for both integrals.

Throughout the closed strip for the inner integral, the sine denominator
has modulus at least $\sin(\pi/8)$ for $|\Rea u|=1,2$, and
$|e^{\ii a_0t}|\le e^{a_0/2}<1.2$. On the two shifted contours
the absolute decay factor is $e^{-\rho\cosh(\omega t)}$ in the real
integration variable $t$, with $\rho=q/\sqrt2$. Its integral is at
most $e^{-\rho}\sqrt{2\pi/\rho}/\omega<1.583$. On the real axis,
\[
 h\sum_{n\in\Z}e^{-q\cosh(\omega nh)}
 \le e^{-q}\bigl(h+\sqrt{2\pi/q}/\omega\bigr)<1.148
\]
by monotonicity on each half-line and the Gaussian majorant.
We use the simpler bound $3$ for both quantities below.

For the outer integral the denominator has modulus at least $1/2$
throughout the closed strip of integration. The argument $z$ of
$A$ satisfies $1.5\le|\Rea z|\le2.5$. Here
$|\tan(bz)|\le\tan(5\pi/16)<1.5$ and
$|\sec^2(bz)|\le\sec^2(5\pi/16)<3.3$, as follows by writing the
squared moduli of sine and cosine in terms of $\sinh^2(b\Ima z)$.
The degree of $P_1$ is $13$ and $\sum|p'_n|<150$. Thus
\[
 |A(z)|\le e^{2.5a_0}
 \left(\frac{0.7\cdot3k_0}{2\pi\sin(\pi/8)}
        +150\cdot3.3\cdot1.5^{13}\right)<3\cdot10^5.
\]
For $|\Rea z|=2$ the corresponding bounds for tangent and squared
secant are $1$ and $2$, giving $|A(z)|<1000$.
For the chosen $q$ we have $q\cosh(3\omega)>33$ and
$q\omega\sinh(3\omega)>50$. The tangent bound at $3\omega$
therefore bounds the combined real tails beyond $|t|=3$ by
$2e^{-q\cosh(3\omega)}/(q\omega\sinh(3\omega))<10^{-15}$.
Monotonicity gives the same bound on the omitted trapezoidal weights.
Writing $D_0=e^{16\pi}-1$, we obtain on $|\Rea u|=1,2$
\[
 |A(u)-A_*(u)|\le
 \delta_A:=\frac{0.7e^{2a_0}k_0}{2\pi\sin(\pi/8)}
 \left(\frac{7.2}{D_0}+10^{-15}\right)<4.6\cdot10^{-16}.
\]
Here $d<0.7$ and $7.2=2\cdot3\cdot1.2$ accounts for both shifted lines.

First apply the outer rule with the exact $A$. There are two walls
and two contour shifts per wall. Each shifted integral is bounded by
$3\cdot(3\cdot10^5)\cdot2$ before the factor $1/(2\pi)$.
For the truncated tails use $|A|<1000$ on $|\Rea u|=2$.
Now replace $A$ by $A_*$ only at the real quadrature nodes.
The sum of the unshifted weights per wall is at most
$he^{-q}+e^{-q}\sqrt{2\pi/q}/\omega<1.148<3$. Since the distances to
the test lines are at least $1$, this last replacement costs at most
$3\delta_A/\pi<2\delta_A$. Using $|E_q|=1$ on the test lines gives
\begin{equation}\label{eq:nestedquad}
 |E_q(A-A_*)-(C-C_*)|
 \le3\delta_A+\frac{3.6\cdot10^6/D_0+10^{-12}}{\pi}
 <3.3\cdot10^{-13}<10^{-10}.
\end{equation}
Appendix~\ref{app:constants} bounds the last error expression by
$3.198530\cdot10^{-13}$ using outward rounding. We keep the larger
allowance $10^{-10}$ in the test on the two lines.

\key{The tails.} Write $C_*(u)=\sum D/(T-u)$, where $|T|<4$. Interval arithmetic verifies that $\sum |D|<50$ and $|\sum DT^l|<0.1$ for $0\le l\le3$. For $y\ge16$, expansion in powers of $1/u$ through the first four terms gives
\[
 |C_*|\le 0.1/15+50/(4^4\cdot12)<0.024.
\]
Also, $|A_*|\le1.5\big(0.7\cdot3k_0/(2\pi\sinh(13k_0))+150/\sinh^2(16b)\big)<0.004$. Since $|E_q|=1$ on the two lines, the error throughout this range is at most $0.004+0.024+10^{-10}<0.05\le s_j$.

\key{The compact interval.} Both finite sums have modulus less than $1000$ for $1/2\le|\Rea u|\le3/2$. For $A_*$ use $|\tan(bu)|\le1$, $|\sec^2(bu)|\le2$, and the bound on the sum of the quadrature weights. For $C_*$ use $\sum|D|<50$. Partition $[0,16]$ into intervals of length $1/64$. On each interval interpolate by a polynomial of degree at most seven at eight grid points, namely the left endpoint, its three predecessors, and its four successors. Cauchy's estimate on a disk of radius $1/2$ and the interpolation remainder formula bound the error for each function on this interval by
\[
 1000(4!)^2/32^8<10^{-6}.
\]
For a complex-valued function the same bound follows by applying the real interpolation formula to the projection in the direction of the error.

Write $y=(m+v)/64$, $0\le v\le1$, on a cell $I$, and let $U,V$ denote the degree-seven interpolants of $A_*,C_*$ as functions of $v$. Let $U_l,V_l$ be the sums of the absolute values of the coefficients of their $l$th derivatives. On cells with $m<3\cdot64$, including the right endpoint of the last such cell, put
\[
 \theta(v)=-xq\sinh(\omega y),\quad W(v)=e^{\ii\theta(v)}U(v)-V(v),
 \quad H=\cosh(\omega\max I)/64.
\]
Since $q\omega<1$ and $\omega<2$, we have $|\theta'|\le H$ and $|\theta''|\le H/32$. The product rule gives
\[
 |W''|\le M:=U_2+V_2+2HU_1+(H^2+H/32)U_0.
\]
On the remaining cells use $|U|+|V|$ as a majorant and take $M=U_2+V_2$.

Divide $[0,1]$ into $n$ equal parts, doubling $n$ from one until $M/(8n^2)\le10^{-6}$. Let $m_I$ be the maximum at $v=l/n$, $0\le l\le n$, of $|W|$ in the first case or $|U|+|V|$ in the second. In the first case the linear interpolant of $W$ on each part has modulus at most $m_I$ by convexity. Projection onto the direction of the pointwise remainder gives the error bound $M/(8n^2)$, since the product of the distances to the endpoints is at most $1/(4n^2)$. In the second case interpolate $U,V$ separately. The sum of the moduli of their linear interpolants is convex and bounded by $m_I$, and the two remainders sum in modulus to at most $(U_2+V_2)/(8n^2)$. This also covers zeros of either polynomial.

This controls the interpolated expression on the cell. Since $|E_q(x+\ii y)|=1$, returning to the original functions costs two degree-seven interpolation errors and the joint quadrature error. In full,
\begin{equation}\label{eq:cellbound}
 \sup_{y\in I}|(E_q A-C)(x+\ii y)|
 \le m_I+\frac{M}{8n^2}+2\cdot10^{-6}+10^{-10}.
\end{equation}
The program rounds interval endpoints outwards to multiples of $10^{-42}$. For each line it divides the largest right side of \eqref{eq:cellbound} by a downward-rounded value of $x_j+x_j^3/6\le\arcsin x_j=s_j$, using the positive Taylor coefficients of $\arcsin$. The resulting bounds cover $0\le y\le16$.
\begin{center}\small\color{navy}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{lrr}
\toprule
\rowcolor{sky}
Boundary line & Nodes with repetitions & Upper bound for the error ratio\\
\midrule
$\Rea u=-1$ & 10826 & $0.999707$\\
$\Rea u= 1$ &  8400 & $0.999879$\\
\bottomrule
\end{tabular}
\end{center}
The mathematical condition is that both ratios be strictly below
one. The program also checks that both are below $0.9999$ after all
error allowances. Thus $q=0.60830$ is admissible. This finishes
the proof of \eqref{eq:numTheta}.

\key{Conversion to the second term.}
Using the enclosure for $\Gamma_K$ from Section~\ref{sec:numeric},
the first program gives
\begin{align*}
 \log(0.59760610/\Gamma_K)&\in[1.0844326352,\,1.0844326353],\\
 \log(0.60830/\Gamma_K)&\in[1.1021689753,\,1.1021689754].
\end{align*}
The logarithm is strictly increasing, so \eqref{eq:secondd} gives
both strict inequalities in \eqref{eq:numB}, even though the bound
on $\Theta_{1/10}$ from above is non-strict. This concludes the proof
of Theorem~\ref{th:example}. For the finite-height application,
$1.10216898+\log(13/3)\in[2.5685060487,2.5685060488]$ by the same
interval calculation. This verifies \eqref{eq:offsetexample}.
These numerical conclusions refer only to the stated disk and tolerance.
\Needspace{7\baselineskip}
\section{Independent numerical verification}\label{sec:audit}

Appendix~\ref{app:independent} gives a second implementation of the numerical tests in Theorem~\ref{th:example}. It uses the same analytic criteria and the same two test polynomials. It checks the geometry by residuals, evaluates the necessary inequality by a different quadrature rule and verifies the sufficient condition by bounding Bernstein coefficients. It reads no data from the other programs.

\subsection{Arithmetic with complex disks}

Set $S=10^{58}$. Three integers $(x,y,r)$ represent the disk of center $(x+\ii y)/S$ and radius $r/S$. For a center $z$ we enclose $S|z|$ between $\lfloor\sqrt{x^2+y^2}\rfloor$ and the next integer. With radii $\rho,\sigma$ and centers $z,w$, the product has center $zw$ and requires radius at most
\[
 |z|\sigma+|w|\rho+\rho\sigma.
\]
The reciprocal has center $1/z$ and requires radius at most $\rho/(|z|(|z|-\rho))$ when $|z|>\rho$, by subtraction of the two reciprocals. The program checks the strict separation before dividing. These radii are rounded upwards. Flooring the two coordinates of a new center costs less than $2/S$ in total, which is added whenever this rounding is used. Projection onto a coordinate retains the radius. For a known positive real argument, integer square roots enclose the square roots of the two projected endpoints after rescaling.

The exponential is evaluated by halving until $|z|\le1/16$, using the Taylor polynomial of degree 34 and then squaring back. Before squaring, the discarded tail is bounded by $2/(16^{35}35!)<1/S$. For $\arctan z$ and $\operatorname{artanh}z$ the program checks $|z|\le2/3$ and sums through degree 359. The absolute tail is at most $2(2/3)^{361}<1/S$ by a geometric series. In both cases an extra disk of radius $1/S$ covers truncation. We use
\[
 \pi=16\arctan(1/5)-4\arctan(1/239),\qquad
 \log a=2\operatorname{artanh}\frac{a-1}{a+1}\quad(a>0).
\]

\Needspace{6\baselineskip}
\subsection{A residual bound for the geometric factor}

Resume the notation of Section~\ref{sec:numeric}. For each $N\in\{72,96\}$, substitute the last row of \eqref{eq:match} into the others, solve approximately in decimal arithmetic and fix the resulting $c_n,d_n$ as integer multiples of $1/S$ with $d_0=c_0$. The proof uses only the residuals and requires no bound for the inverse matrix.

Extend $c_j,d_j$ by zero for $j>N$. On the common annulus write
\[
 U_{\rm out}-U_{\rm in}=r_0+\Rea(P+Q),\qquad
 P=\sum_{j\ge1}p_j^+\xi^j,\qquad Q=\sum_{j\ge1}p_j^-\xi^{-j}.
\]
Direct subtraction gives
\begin{align*}
 r_0&=\tfrac14+c_0\log(\lambda_0 k_0^2)
       +\sum_{n=1}^N(d_n B_{n0}-c_n A_{n0}),\\
 p_j^+&=\tfrac14\mathbf1_{\{j=1\}}+\sum_{n=0}^N d_n B_{nj}-c_j,
 &p_j^-&=d_j-\sum_{n=0}^N c_n A_{nj}.
\end{align*}
Use $U_{\rm in}+\Rea P$ on $D_i$ and $U_{\rm out}-r_0-\Rea Q$ on $D_o$. The two expressions agree exactly. The continuation argument of Section~\ref{sec:numeric} still applies, since only finitely many extra terms have been added. As $|\xi|\le\lambda_0$ on the inner circles and on the sections $t=1$, and $|\xi|\ge1$ on the outer lines, use
\[
 E_i=T_i+\sum_{j=1}^N |p_j^+|,\qquad
 E_o=T_o+|r_0|+\sum_{j=1}^N |p_j^-|.
\]
Here $T_i,T_o$ are evaluated with the trial coefficients. The same maximum principle bounds the global discrepancy by $\max(E_i,E_o)$. On the sections $t=1$ the inner correction costs at most $E_i$. Thus the right side of \eqref{eq:geotail} may be replaced by $7(E_i+\max(E_i,E_o))$.

Write $R_N=|r_0|+\sum_{j=1}^N(|p_j^+|+|p_j^-|)$. The following strict upper bounds include rounding errors at each order.
\begin{center}\small\color{navy}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{crrr}
\toprule
\rowcolor{sky}
$N$ & $R_N$ & $E_i$ & $E_o$\\
\midrule
72 & $2.39\cdot10^{-41}$ & $6.11\cdot10^{-23}$ & $1.14\cdot10^{-23}$\\
96 & $6.76\cdot10^{-36}$ & $3.87\cdot10^{-30}$ & $6.83\cdot10^{-31}$\\
\bottomrule
\end{tabular}
\end{center}
Both mode intervals are positive at each order. Taking twice the square root of their product gives the following enclosures for $\Gamma_K$.
\[
 \begin{aligned}
 N=72&\quad [0.202046770149228422427375851,\,0.202046770149228422454513198],\\
 N=96&\quad [0.20204677014922842244094452364,\,0.20204677014922842244094452536].
 \end{aligned}
\]
Although the bound for $R_N$ increases, the two tails decrease enough to give a narrower enclosure at $N=96$. Each bound follows from its own residual calculation.

\Needspace{6\baselineskip}
\subsection{An independent quadrature for the lower test}

Take $q=0.59760610$ and let $F(y)$ denote the integrand in \eqref{eq:polytest}. On $|\Ima y|\le1/2$ the bounds for $P$, $\tanh$ and $\cosh^{-2}$ in Section~\ref{sec:numtype} give
\[
 |F(y)|\le12\exp\bigl(-(q/\sqrt2)\cosh(\omega\Rea y)\bigr).
\]
This also verifies the decay assumption of \eqref{eq:striprule}. As before, the Gaussian majorant gives an integral less than $3$ for the exponential alone. Each shifted norm is therefore less than $36$. On the real axis the factor $12$ can be replaced by $4$ and $q/\sqrt2$ by $q$. Use a step of $1/20$ with nodes $j/20$, $|j|\le80$. Since $q\cosh(4\omega)>150$ and $q\omega\sinh(4\omega)>200$, the decreasing tangent exponential majorant on each tail bounds the omitted sum by the integral from the last retained node. The total error is at most
\[
 \frac{72}{e^{20\pi}-1}+\frac{8e^{-150}}{200}<10^{-24}.
\]
The integral is real by conjugate symmetry. After adding this error, the ratio of the left side of \eqref{eq:polytest} to its right side belongs to
\[
 [1.00000000221923472350,\,1.00000000221923472351].
\]
Thus the necessary inequality fails at the stated $q$.

\Needspace{7\baselineskip}
\subsection{Bounding the upper test in the Bernstein basis}

For $q=0.60830$, form $A_\dagger,C_\dagger$ from \eqref{eq:numA} and \eqref{eq:numC} using the $193$ nodes $j/32$, $|j|\le96$, at each level. Apply \eqref{eq:striprule} with $\tau=1/2$ and $h=1/32$. In \eqref{eq:nestedquad} the denominator becomes $D_1=e^{32\pi}-1$. The cutoff remains $3$ and the real weight sum is below $3$. Replacing $0.7$ by $d$ in the inner estimate gives
\[
 \delta_{A,1}=\frac{d e^{2a_0} k_0}{2\pi\sin(\pi/8)}
 \left(\frac{7.2}{D_1}+10^{-15}\right),\qquad
 3\delta_{A,1}+\frac{3.6\cdot10^6/D_1+10^{-12}}{\pi}<3.197\cdot10^{-13}.
\]
We retain $10^{-10}$ for the combined error. For the new poles and residues the program checks $\sum|D|<50$ and $|\sum DT^l|<0.1$ for $0\le l\le3$. Thus $|A_\dagger|<0.004$ and $|C_\dagger|<0.024$ for $y\ge16$ on both lines. Both sums are holomorphic and bounded in modulus by $1000$ on $1/2\le|\Rea u|\le3/2$ by Section~\ref{sec:numtype}.

\key{Interpolation error.} For $x=\pm1$ put $u=x+\ii y$. In the first two ranges of the table below we interpolate the single function
\[
 W_x(y)=e^{-\ii xq\sinh(\omega y)} A_\dagger(x+\ii y)-C_\dagger(x+\ii y).
\]
In the last range we interpolate $A_\dagger$ and $C_\dagger$ separately. For a range $[L,Y]$ let $R$ be the radius in the table and $\Delta=R/64$ the mesh in $y$. For a cell $[y_0,y_0+\Delta]$, use the eight points $y_0+j\Delta$ with $-3\le j\le4$. The convex hulls of these sets of nodes lie in $[L-3\Delta,Y+3\Delta]$.

For the derivative bound, take a disk of radius $R$ centered at \emph{any} real point of this enlarged interval. Throughout that disk, $1/2\le|\Rea(x+\ii y)|\le3/2$. In the first two ranges the identity
$\Ima\sinh(\omega y)=\cosh(\omega\Rea y)\sin(\omega\Ima y)$ gives
\[
 |e^{-\ii xq\sinh(\omega y)}|
 \le \exp\!\left(q\omega R\cosh\bigl(\omega(Y+3\Delta+R)\bigr)\right)<80 .
\]
The last inequality is checked for each range. Thus $|W_x|<81\,000$ on those disks. Cauchy's estimate gives $\sup|W_x^{(8)}|/8!\le81\,000/R^8$ on the enlarged real interval. In the last range each separate eighth derivative divided by $8!$ has supremum at most $1000/R^8$. Adding these two suprema allows the remainders to be evaluated at different points. In either case we may use $10^5/R^8$.

Write $v=(y-y_0)/\Delta$. For $0\le v\le1$,
$\prod_{j=-3}^4|v-j|\le(4!)^2$, by grouping the four factors on each side. Applying the real remainder formula after projection in the direction of each error gives a total interpolation allowance of
\[
 10^5(4!)^2(\Delta/R)^8=10^5(4!)^2/64^8<3\cdot10^{-7}.
\]

\key{From coefficients to a bound on the cell.} Let $L_j(v)$ be the Lagrange cardinal polynomials for the eight integers $-3,\ldots,4$. For sample values $f_j$, write
\[
 \sum_{j=-3}^4 f_j L_j(v)=\sum_{m=0}^7 b_m\binom7m v^m(1-v)^{7-m}.
\]
Substitute $v=t/(1+t)$ and multiply by $(1+t)^7$. Comparing coefficients yields
\[
 b_m=\sum_{j=-3}^4 f_j\,
 \frac{[t^m]\big((1+t)^7L_j(t/(1+t))\big)}{\binom7m}.
\]
Write $M_{mj}$ for the multiplier of $f_j$ in this formula. Since
$\binom7m\binom ml=\binom7l\binom{7-l}{m-l}$ for $m\ge l$, the binomial theorem gives the degree-seven Bernstein coefficients of $v^l$. Before converting any matrix entry to a disk, the program verifies all 64 identities in exact rational arithmetic,
\[
 \sum_{j=-3}^4 M_{mj}j^l=\frac{\binom ml}{\binom7l}
 \qquad(0\le m,l\le7),
\]
where $\binom ml=0$ for $m<l$ and $j^0=1$. The monomials form a basis, so these tests determine the entire conversion matrix.

The Bernstein basis functions are nonnegative and sum to one on $[0,1]$. Hence $B_I=\max_m|b_m|$ bounds the modulus of the interpolant of $W_x$. For the last range take $B_I=\max_m(|b_m^A|+|b_m^C|)$, which bounds the sum of the two moduli by the same weights. Since the phase has modulus one for real $y$, in all cases
\[
 \sup_{y\in I}|(E_q A-C)(x+\ii y)|\le B_I+3\cdot10^{-7}+10^{-10}.
\]
After division by a lower bound for $x_j+x_j^3/6$ the program rounds the maximum ratio in each range upwards to a multiple of $10^{-9}$.

\Needspace{12\baselineskip}
\begin{center}\small\color{navy}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{lrrrrr}
\toprule
\rowcolor{sky}
Range & $R$ & $\Delta$ & Cells per line & $x=-1$ & $x=1$\\
\midrule
$[0,2]$ & $1/4$ & $1/256$ & 512 & $0.999686068$ & $0.999835298$\\
$[2,3]$ & $1/16$ & $1/1024$ & 1024 & $0.997373075$ & $0.997224023$\\
$[3,16]$ & $1/2$ & $1/128$ & 1664 & $0.997121269$ & $0.997314889$\\
\bottomrule
\end{tabular}
\end{center}
All six upper bounds are strictly below one. With the tails and conjugate symmetry this proves admissibility at $q=0.60830$. Appendix~\ref{app:independent} checks these inequalities and separately compares the cell counts and rounded ratios with the table.

\Needspace{11\baselineskip}
\key{Logarithmic conversion.} Using the $N=96$ enclosure for $\Gamma_K$, we obtain
\begin{align*}
 \log(0.59760610/\Gamma_K)&\in[1.0844326352699222,\,1.0844326352699223],\\
 \log(0.60830/\Gamma_K)&\in[1.1021689753334171,\,1.1021689753334172].
\end{align*}
These intervals enclose the two endpoint calculations. The unknown value of $\Theta_{1/10}$ still ranges between the two tests. Monotonicity and \eqref{eq:secondd} recover \eqref{eq:numB}. Finally,
\[
 1.10216898+\log(13/3)\in[2.5685060487934270,\,2.5685060487934271].
\]
This verifies the sufficient offset $2.569$ in \eqref{eq:offsetexample} for the triple logarithm. The calculation makes no claim of optimality or of a relative error at that offset.
\section*{Scope and further questions}
\addcontentsline{toc}{section}{Scope and further questions}

The expansion of $\Theta_\eps$ in Section~\ref{sec:typeeval}
gives an iterated limit. We first fix the accuracy in
Theorem~\ref{th:second} and then let $\eps\downarrow0$.
It remains to determine how this expansion changes when both
$\delta$ and $\eps$ tend to zero together. In particular, a rate
in the compactness argument of Sections~\ref{sec:necess}--\ref{sec:limitdual}
would help to separate the two sources of error.

At finite height, how small can the gap be if even one shift succeeds?
The necessary condition \eqref{eq:obstruction} involves $\log_2 T$,
whereas the sufficient condition \eqref{eq:offset} for the second-order
formula involves $\log_3 T$. The optimal offset in \eqref{eq:offset}
is unknown. For fixed $\eps$ and $A_T=\log_3 T-H$,
Theorem~\ref{th:relative}\textup{(ii)} gives a relative estimate
for sufficiently large fixed $H$. Does the ratio in
\eqref{eq:pvcondition} tend to one for every
$H>B_{K,\eps}-\log\beta_\sharp$, or more generally throughout the
range of Theorem~\ref{th:simul}?

Finally, the two-sided tests in Section~\ref{sec:typeeval} give
a characterization of $\Theta_\eps$ at fixed accuracy. It would be
useful to obtain a more explicit expression or effective convergence
rates for these tests.

\Needspace{18\baselineskip}
\section*{Reproducibility}
\addcontentsline{toc}{section}{Reproducibility}

Appendices~\ref{app:constants}--\ref{app:independent} contain three complete programs embedded in \texttt{main.tex}. Save each listing under the filename in its page header or use the matching files in the source archive. All three use only the Python standard library. With Python 3.10 or later and assertions enabled, run
\begin{quote}\small\ttfamily
python -I -S verify\_constants.py\\
python -I -S verify\_upper.py\\
python -I -S audit.py
\end{quote}
The first two programs jointly verify Theorem~\ref{th:example} by the estimates of Sections~\ref{sec:numeric} and~\ref{sec:numtype}. The second supplies the upper test needed for the first program's logarithmic conversion. The third repeats all tests independently as in Section~\ref{sec:audit}. The archive includes the three outputs.

\Needspace{20\baselineskip}

\clearpage
\appendix
\begingroup
\makeatletter
\newcommand{\codebreakafter}[1]{%
  \ifnum\value{lstnumber}=#1\relax\vadjust{\penalty-10000}\fi}
\lst@AddToHook{EveryPar}{%
  \ifnum\value{section}=1\relax
    \codebreakafter{58}\codebreakafter{121}\codebreakafter{191}\codebreakafter{241}%
  \else\ifnum\value{section}=2\relax
    \codebreakafter{57}\codebreakafter{121}\codebreakafter{189}\codebreakafter{259}%
  \else
    \codebreakafter{58}\codebreakafter{126}\codebreakafter{197}%
    \codebreakafter{266}\codebreakafter{338}%
  \fi\fi}
\makeatother
\lstset{
  language=Python,
  basicstyle=\ttfamily\fontsize{9.2}{10}\selectfont\color{navy},
  keywordstyle=\color{plum}\bfseries,
  commentstyle=\color{sea},
  stringstyle=\color{rust},
  emph={I,R,Z,geometry,check_quadrature_constants,verify_lower,check,inside,odd,log,exponential,cos_sin,
        atan_series,rat,exp_r,cis,hyper,sin_kernel,polyval,polyval_p,
        cardinal,interpolant,bounds,Ball,lower,upper,conversion,conversion_check,control,mode},
  emphstyle=\color{cobalt},
  backgroundcolor=\color{codepaper},frame=leftline,rulecolor=\color{sea},
  framerule=1pt,framesep=4pt,
  numbers=left,numberstyle=\sffamily\fontsize{7}{8}\selectfont\color{graytext},
  numbersep=9pt,numberblanklines=false,firstnumber=1,
  xleftmargin=23pt,columns=fullflexible,keepspaces=true,
  upquote=true,showstringspaces=false,showspaces=false,showtabs=false,
  tabsize=4,breaklines=false,aboveskip=7pt,belowskip=0pt
}
\fancyhead[L]{\small\sffamily\color{sea}Appendix A\quad
  \texttt{\color{cobalt}verify\_constants.py}}
\section{Geometric factor and lower bound for the accuracy factor}\label{app:constants}
The program verifies \eqref{eq:numGamma} and tests the necessary
inequality at $q=0.59760610$. It also converts the two bounds on
$\Theta_{1/10}$ into bounds on $B_{K,1/10}$, using the upper bound
verified in Appendix~\ref{app:upper}.
\begin{lstlisting}[name=verify_constants.py]
# -*- coding: utf-8 -*-
"""Check the bounds in Sections 15 and 16. Python 3.10+, no packages.

Run with python verify_constants.py.  All interval endpoints are integers
divided by S.  All roundoff is outward.  No floating point estimates enter
a verified inequality.  Results are printed as enclosing decimal intervals.
"""
from math import comb, factorial, isqrt

D = 100
S = 10**D

def check(test, msg):
    if not test:
        raise ArithmeticError(msg)

class I:
    __slots__ = ("lo", "hi")
    def __init__(self, lo, hi=None):
        if hi is None:
            if isinstance(lo, I):
                self.lo, self.hi = lo.lo, lo.hi
                return
            if isinstance(lo, str):
                a, _, b = lo.lstrip('-').partition('.')
                check(len(b) <= D, "decimal too long")
                lo = (-1 if lo[0] == "-" else 1)*int(a + b.ljust(D, "0"))
            else:
                check(type(lo) == int, "not an integer")
                lo = lo*S
            hi = lo
        self.lo, self.hi = lo, hi

    def __neg__(x):
        return I(-x.hi, -x.lo)

    def __add__(x,y):
        if type(y) == int: return I(x.lo+y*S, x.hi+y*S)
        return I(x.lo+y.lo, x.hi+y.hi)

    __radd__ = __add__
    def __sub__(x,y): return x + (-y)
    def __rsub__(x,y): return (-x) + y
    def __mul__(x,y):
        if type(y) == int:
            return I(x.lo*y,x.hi*y) if y>=0 else I(x.hi*y,x.lo*y)
        p = (x.lo*y.lo,x.lo*y.hi,x.hi*y.lo,x.hi*y.hi)
        return I(min(p)//S,-((-max(p))//S))

    __rmul__ = __mul__
    def __truediv__(x,y):
        if type(y) == int and y>0: return I(x.lo//y,-((-x.hi)//y))
        y = I(y)
        check(y.lo>0 or y.hi<0,"division by interval containing zero")
        return x*I(S*S//y.hi,-((-S*S)//y.lo))

    def __rtruediv__(x,y): return I(y)/x
    def __abs__(x): return I(max(0,x.lo,-x.hi),max(x.hi,-x.lo))
    def __pow__(x,n):
        check(type(n) == int and n >= 0,"power")
        if n==0: return I(1)
        if n==1: return x
        half = x**(n//2)
        return (half*half)*x if n%2 else half*half

    def sqrt(x):
        check(x.lo >= 0,"sqrt")
        return I(isqrt(x.lo*S),isqrt(x.hi*S)+1)

    def show(x,n=21):
        den = 10**(D-n)
        def fmt(v):
            f = str(abs(v)).rjust(n+1,'0')
            return ('-' if v<0 else '') + f[:-n] + '.' + f[-n:]
        return '[' + fmt(x.lo//den) + ', ' + fmt(-((-x.hi)//den)) + ']'

def inside(x,lo,hi):
    check(I(lo).hi < x.lo <= x.hi < I(hi).lo, x.show())

# Even rounded endpoints satisfy |x| <= (1+4/S)/3 < 34/100.
# For atan and atanh the tail after degree 229 is at most 2*(34/100)**231.
check(100*(S+4) < 3*34*S, "odd-series range")
check(2*34**231*S < 100**231, "odd-series remainder")
def odd(x,sign):
    check(abs(x).hi*3 <= S+4,"range")
    r=x*x*sign
    v=I(0)
    for n in range(229,0,-2):
        v=I(1)/n+v*r
    return x*v+I(-1,1)

pi=16*odd(I(1)/5,-1)-4*odd(I(1)/239,-1)
log2=2*odd(I(1)/3,1)
def log(x):
    x=I(x)
    check(x.lo>0,"log")
    p=0
    while x.lo*2 < S: x=x*2; p-=1
    while x.hi > 2*S: x=x/2; p+=1
    return p*log2+2*odd((x-1)/(x+1),1)

def geometry(N=64):
    omega=pi/2
    lam=I('0.8')
    b=[I(0) for j in range(2*N+1)]
    b[0]=I(1)
    # omega*x/sin(omega*x)
    terms={j:(-1)**(1+j//2)*omega**j/factorial(j+1) for j in range(2,2*N+1,2)}
    for m in range(2,2*N+1,2):
        b[m]=sum(terms[j]*b[m-j] for j in range(2,m+1,2))
    def coeff(n,k,inner):
        m=n+k
        if m==0 or m%2: return I(0)
        if n==0:
            return (-1)**(k//2+1)*lam**k*b[k]/k if inner else b[k]/k
        term=b[m]*comb(m-1,n-1)
        if inner:
            return (-1)**(m//2+n-1)*lam**m*term
        if n%2:
            return -term*(2**(m-1))/(2**(m-1)-1)
        return -term

    # Unknowns c0,...,cN,d1,...,dN. d0=c0.
    m=2*N+1
    rows=[[I(0) for j in range(m+1)] for k in range(m)]
    for k in range(N+1):
        if k==0:
            rows[k][0]=log(pi*pi/20)
            # Match the regular constant on BOTH sides, including F_2, F_4, ...
            for n in range(1,N+1): rows[0][n]=-coeff(n,0,True)
        else:
            rows[k][0]=coeff(0,k,False)
            rows[k][k]=I(-1)
            rows[N+k][N+k]=I(-1)
            for n in range(N+1):
                rows[N+k][n]=coeff(n,k,True)
        for n in range(1,N+1): rows[k][N+n]=coeff(n,k,False)
    rows[0][m]=rows[1][m]=I(-1)/4

    # Interval Gaussian elimination. Every pivot must exclude zero.
    for j in range(m):
        piv=rows[j][j]
        check(abs(piv).lo>0,"pivot")
        for k in range(j+1,m):
            t=rows[k][j]
            if t.lo==t.hi==0: continue
            t=t/piv
            for n in range(j+1,m+1):
                rows[k][n]=rows[k][n]-t*rows[j][n]
    x=[I(0)]*m
    for j in range(m-1,-1,-1):
        x[j]=(rows[j][m]-sum(rows[j][n]*x[n] for n in range(j+1,m)))/rows[j][j]
    c=x[:N+1]
    d=[x[0]]+x[N+1:]
    k=N+1
    def tail(vec,t,C):
        return C*I('0.4')**k*(abs(vec[0])/k+sum(
            abs(vec[n])*comb(n+k-1,n-1)*t**n for n in range(1,N+1)))
    outer=tail(c,I('0.4'),10)
    inner=tail(d,I('0.5'),20)
    # (4/pi) exp(pi/2) < 7.
    check(pi.lo>3*S,'pi')
    # pi/2 < log(5), so (4/pi)*exp(pi/2) < 7.
    check(omega.hi < log(5).lo,"mode error constant")
    err=7*(inner.hi+max(inner.hi,outer.hi))
    def mode(s):
        return 2*(c[0]+sum(c[n]*(s*omega*lam)**n/factorial(n-1)
                    for n in range(1,N+1)))+I(-err,err)
    plus,minus=mode(1),mode(-1)
    geom=2*(plus*minus).sqrt()
    print('T_o, T_i',outer.show(24),inner.show(24))
    print('a_plus  ',plus.show())
    print('a_minus ',minus.show())
    print('Gamma   ',geom.show())
    inside(geom,'0.20204677014922841','0.20204677014922843')
    return geom

# Taylor remainders for |x|<=1/4 after degree 65 are at most
# 2*(1/4)^66/66! < 1/S. sin and cos use separate even/odd terms.
def exponential(x):
    x=I(x)
    n=0
    while 4*abs(x).hi>S:
        x=x/2
        n+=1
    y=I(1)
    for k in range(65,0,-1):
        y=1+y*x/k
    y=y+I(-1,1)
    for _ in range(n): y=y*y
    return y

def cos_sin(x):
    x=x/8
    check(4*abs(x).hi<=S,'angle')
    v=-(x*x)
    c=s=I(1)
    for k in range(64,1,-2):
        s=1+s*v/(k*(k+1))
        c=1+c*v/(k*(k-1))
    c,s=c+I(-1,1),x*s+I(-1,1)
    for _ in range(3):
        c,s=c*c-s*s,2*c*s
    return c,s

def verify_lower():
    q=I('0.59760610')
    r1=log(I(11)/9)/2
    r2=log(I(21)/19)/2
    a=log(r1/r2)/2
    d=log(I(399)/99)/2
    coeff=[1000000,-66478,-148187,22477,47000,-9774,-19487,4871,9352,
           -2652,-4932,1536,2782,-933,-1651,589,1019,-383,-650,255]
    check(sum(abs(c) for c in coeff)<2000000,'ell1')
    inside(a,0,'0.36')
    coeff=[I(c)/1000000 for c in coeff]
    def value(y):
        t=exponential(pi*y/2)
        u=(t-1)/(t+1)
        # Horner at i*tanh(pi*y/4).
        re=im=I(0)
        for c in reversed(coeff): re,im=c-u*im,u*re
        ca,sa=cos_sin(a*y)
        return (ca*(re*re-im*im)-2*sa*re*im)*(1-u*u)*exponential(-q*(t+1/t)/2)

    # Simpson on [-3,3] by reflection. Cauchy radius 3/4, bound 12.
    n=1800
    h=I(3)/n
    sums=value(I(0))+value(I(3))
    for i in range(1,n): sums=sums+(4 if i%2 else 2)*value(i*h)
    integral=2*h*sums/3
    err=6*h**4*24*12/180/(I(3)/4)**4
    t=exponential(3*pi/2)
    check((q*(t+1/t)/2).lo>33*S and (q*pi*(t-1/t)/4).lo>50*S,"tail")
    err=err+8*exponential(-33)/50
    integral=integral+I(-err.hi,err.hi)
    ratio=d*integral/(8*(r1*r2).sqrt()*sum(c*c for c in coeff))
    print("Lower test ratio",ratio.show(15))
    inside(ratio,'1.000000001939722','1.000000002498748')
    check(ratio.lo>S,"lower bound on Theta not proved")
    return q


def check_quadrature_constants():
    # Check the q-dependent bounds for both quadrature rules.
    q=I('0.60830')
    w=pi/2
    rho=q/I(2).sqrt()
    t=exponential(3*w)
    check((q*w).hi < S, 'phase')
    check((log(I(399)/99)/2).hi < I('0.7').lo,'jump')
    check(exponential(I('0.34720147')).hi < I('1.5').lo,'edge')
    check((q*(t+1/t)/2).lo > 33*S,'tail value')
    check((q*w*(t-1/t)/2).lo > 50*S,'tail slope')
    check((2*exponential(-33)/50).hi < I('0.000000000000001').lo,'tail')
    shift=exponential(-rho)*(2*pi/rho).sqrt()/w
    real=exponential(-q)*(I(1)/16+(2*pi/q).sqrt()/w)
    check(shift.hi < I('1.583').lo and real.hi < I('1.148').lo,'weight bounds')
    print('Shifted integral bound and real sum bound',shift.show(12),real.show(12))
    D=exponential(16*pi)-1
    sn=cos_sin(pi/8)[1]
    a=I('0.34720147')
    check(exponential(a/2).hi < I('1.2').lo,'inner shift')
    inner=(I('0.7')*exponential(2*a)*(pi/4)/(2*pi*sn)
           *(I('7.2')/D+I(1)/10**15))
    total=3*inner+(I(3600000)/D+I(1)/10**12)/pi
    check(inner.hi*10**17 < 46*S,'inner rule')
    check(total.hi*10**14 < 33*S,'both rules')
    print('Combined quadrature bound',total.show(19))
    cos5,sin5=cos_sin(5*pi/16)
    check((sin5/cos5).hi < I('1.5').lo,'tangent')
    check((1/(cos5*cos5)).hi < I('3.3').lo,'secant')
    first=I('0.7')*3*(pi/4)/(2*pi*sn)
    check((exponential(5*a/2)*(first+495*I('1.5')**13)).hi < 300000*S,
          'outer shift')
    check((exponential(2*a)*(first+300)).hi < 1000*S,'outer line')
    def sinh(z):
        t=exponential(z)
        return (t-1/t)/2
    far=I('1.5')*(I('2.1')/8/sinh(13*pi/4)+150/sinh(2*pi)**2)
    check(far.hi < I('0.004').lo,'far line')

if __name__=="__main__":
    check_quadrature_constants()
    geom=geometry()
    q=verify_lower()
    check(log(q/geom).lo > I("1.08443263").hi,"B lower")
    print("Lower bound for B",log(q/geom).show(10))
    # The upper bound requires the independent wall test in verify_upper.py.
    check(log(I("0.60830")/geom).hi < I("1.10216898").lo,"B upper")
    print("If Theta <= 0.60830, upper bound for B",log(I('0.60830')/geom).show(10))
    offset=I('1.10216898')+log(I(13)/3)
    check(offset.hi < I('2.569').lo,'sufficient offset')
    print("B upper endpoint + log(13/3)",offset.show(10))
\end{lstlisting}

\clearpage
\fancyhead[L]{\small\sffamily\color{sea}Appendix B\quad
  \texttt{\color{cobalt}verify\_upper.py}}
\section{Upper bound for the accuracy factor}\label{app:upper}
This program verifies the two boundary inequalities for $q=0.60830$.
It reports the sample count and an upper bound for the error ratio
on each line. Both ratios must be below one.
\begin{lstlisting}[name=verify_upper.py]
"""Rigorous certificate for the upper bound Theta(1/10) <= 0.60830.

Python 3.10+, standard library only. Run "python verify_upper.py" without -O.
All numerical inequalities use outward-rounded integer interval arithmetic.
In particular, there is no reliance on platform floating-point functions.

Notation. z=x+iy, w=pi/2, q=60830/100000, a=34720147/10^8, k=pi/4, b=pi/8.
Use m_j=log(j^2-0.01)/2, d=m_2-m_1, s_j=arcsin(0.1/j).
A(z)=exp(-az) [d/(2pi) int exp(iat-q cosh(wt)) k/sin(k(it-z)) dt
               + sec(bz)^2 P(tan(bz))],
C(z)=sum_{x=+-2} sign(x)/(2pi) int exp(-q cosh(wt)) A(x+it)/(x+it-z) dt.
On the walls the error from m_j is exp(q cos(wz)) A(z)-C(z).
In the code A and C stand for their finite trapezoidal sums, replacing
each integral by h sum_{n=-48}^{48} at t=nh, h=1/16.

Error bounds used below.
1. The trapezoidal rule has total error <1e-10 on the walls, including
   both levels. For functions analytic near |Im t|<=1/2 with uniform
   rapid decay there, the infinite rule error is at most the sum of
   the two shifted L1 norms divided by exp(16pi)-1 (Section 16.3).
   For the inner integral at |Re z|=1,2 the sine denominator on those
   shifts is >=sin(pi/8), and |exp(iat)|<=1.2. For the outer integral
   the denominator is >=1/2 and |A|<3e5 on 1.5<=|Re z|<=2.5, since
   |tan(bz)|<1.5, |sec(bz)|^2<3.3 and sum |P_j|<150.
   On the shifts, the common decaying factor has integral <3 by
   cosh(wt)>=1+(wt)^2/2. For real |t|>=3 the same factor has two-sided
   tail integral <1e-15 by its tangent exponential bound at 3. Thus
   omitted trapezoid weights total <1e-15. On the real contour at
   |Re z|=2 one has |A|<1000. Propagation of the inner error through
   the outer sum costs at most a factor 2. These bounds suffice.
2. For |Re z| in [1/2,3/2], both finite sums have modulus <=1000.
   Indeed h sum exp(-q cosh(wt))<3, |tan(bz)|<=1, |sec(bz)|^2<2,
   and the code checks sum |D|<50 for C(z)=sum D/(T-z).
   Cauchy's inequality bounds the eighth derivative divided by 8! by
   1000*2^8 on each wall. The degree-seven interpolant at 8 nodes
   of step 1/64, on its central interval, therefore has error at most
   1000*(4!)^2/32^8 <1e-6. Apply real interpolation to the projection
   in the direction of the error. The remaining phase has modulus 1.
3. On each cell with normalized argument v in [0,1], bound the second
   derivatives of the polynomials by the sums of the absolute
   coefficients of their second derivatives. On cells starting below 3,
   use the product rule for the phase. Else interpolate U,V separately.
   The nodal bound plus M/(8n^2) controls the interpolated expression.
   Add 2e-6 for degree seven and 1e-10 for both quadrature levels.
4. For y>=16, |A|<=1.5[(0.7*3/(2pi))*k/sinh(13k)+150/sinh(16b)^2]
   <0.004. In C expand 1/(T-z) at infinity through T^3. Since |T|<4,
   sum |D|<50 and each of the first four moments has modulus <0.1,
   |C|<=0.1/15+50/(4^4*12)<0.024. Conjugation covers y<0.
"""
from fractions import Fraction
from functools import lru_cache
from math import isqrt

if not __debug__:
    raise RuntimeError("Run the certificate without -O")

S = 10**42


class R:
    """Real interval [lo/S, hi/S]."""
    __slots__ = ("lo", "hi")

    def __init__(self, lo, hi):
        self.lo, self.hi = lo, hi

    def __add__(self, o):
        return R(self.lo + o.lo, self.hi + o.hi)

    def __neg__(self):
        return R(-self.hi, -self.lo)

    def __sub__(self, o):
        return R(self.lo - o.hi, self.hi - o.lo)

    def __mul__(self, o):
        if type(o) is int:
            if o >= 0:
                return R(self.lo * o, self.hi * o)
            return R(self.hi * o, self.lo * o)
        a, b, c, d = self.lo, self.hi, o.lo, o.hi
        p, q, r, s = a*c, a*d, b*c, b*d
        return R(min(p,q,r,s)//S, -(-max(p,q,r,s)//S))

    def __truediv__(self, o):
        if type(o) is int:
            assert o > 0
            return R(self.lo // o, -(-self.hi // o))
        assert o.lo > 0
        return self * R(S*S//o.hi, -(-S*S//o.lo))

    def mag(self):
        return max(abs(self.lo), abs(self.hi))


def rat(n, d=1):
    assert d > 0
    return R(n*S//d, -(-n*S//d))


zero, one = rat(0), rat(1)
ulp = R(-1, 1)


class Z:
    """Complex rectangle."""
    __slots__ = ("x", "y")

    def __init__(self, x, y=zero):
        self.x, self.y = x, y

    def __add__(self, o):
        return Z(self.x+o.x, self.y+o.y)

    def __sub__(self, o):
        return Z(self.x-o.x, self.y-o.y)

    def __mul__(self, o):
        if type(o) is Z:
            return Z(self.x*o.x - self.y*o.y, self.x*o.y + self.y*o.x)
        return Z(self.x*o, self.y*o)

    def __truediv__(self, o):
        if type(o) is int:
            return Z(self.x/o, self.y/o)
        m = o.x*o.x + o.y*o.y
        p = self * Z(o.x, -o.y)
        return Z(p.x/m, p.y/m)

    def norm(self):
        """Integer upper bound for S times the modulus."""
        return 1 + isqrt(self.x.mag()**2 + self.y.mag()**2)


z0, z1 = Z(zero), Z(one)


def atan_series(x, sign, count):
    # sign=-1 gives arctan, sign=1 gives atanh. All selected remainders
    # are less than 1/S by the geometric series bound below.
    h = x*x
    power, t = x, zero
    for j in range(count):
        t = t + power/(2*j+1)
        power = power*h*sign
    assert power.mag()*S < (2*count+1)*(S-h.hi)
    return t+ulp


pi = atan_series(rat(1,5), -1, 40)*16 - atan_series(rat(1,239), -1, 15)*4
d = atan_series(rat(50,83), 1, 115)  # atanh(300/498)
w, k, b = pi/2, pi/4, pi/8
q, a = rat(60830,100000), rat(34720147,10**8)
p = [rat(i,10**7) for i in (
    670628, 2288688, 7839879, 19589288, 32571351, 98444020, 72563357,
    253713060, 87077620, 375039602, 53479736, 297215467, 12160073, 102267878)]
assert sum(c.mag() for c in p) < 150*S


def exp_r(x):
    # |x/1024|<=1/8. The Taylor tail at degree 24 is
    # <=2*(1/8)^25/25! < 1/S.
    assert x.mag() <= 128*S
    h, r = x/1024, one
    for j in range(24,0,-1):
        r = one + r*h/j
    r = r+ulp
    for _ in range(10):
        r = r*r
    return r


def cis(x):
    assert x.mag() <= 128*S
    h = x/1024
    r, s = one, zero
    for j in range(24,0,-1):
        r, s = one-s*h/j, r*h/j
    z = Z(r+ulp,s+ulp)
    for _ in range(10):
        z = z*z
    return z


def hyper(t):
    h = exp_r(t)
    v = one/h
    return (h+v)/2, (h-v)/2


@lru_cache(None)
def sin_kernel(x, i):
    sc = cis(k*(-x))
    ch, sh = hyper(k*i/64)
    return Z(sc.y*ch, sc.x*sh)


def polyval(c, u):
    s = c[-1]
    for z in reversed(c[:-1]):
        s = s*u+z
    return s


idx = range(-192,193,4)
weight = {i: exp_r(-q*hyper(w*i/64)[0])/(pi*32) for i in idx}
assert sum(v.hi for v in weight.values())*2*pi.hi < 3*S*S
num = [(i, cis(a*i/64)*(weight[i]*d*k)) for i in idx]


def A(x, j):
    # z=x+i*j/64
    base = z0
    for i, v in num:
        base = base + v/sin_kernel(x,i-j)
    sc = cis(b*x)
    ch, sh = hyper(b*j/64)
    sz, cz = Z(sc.y*ch, sc.x*sh), Z(sc.x*ch, -sc.y*sh)
    add = polyval_p(sz/cz)/(cz*cz)
    return cis(-a*j/64)*exp_r(-a*x)*(base+add)


def polyval_p(z):
    h = Z(p[-1])
    for v in reversed(p[:-1]):
        h = h*z + Z(v)
    return h


terms = [(x, i, A(x,i)*weight[i]*(x//2)) for x in (-2,2) for i in idx]
assert sum(v.norm() for _,_,v in terms) < 50*S
for m in range(4):
    mom = z0
    for x, i, v in terms:
        for _ in range(m):
            v = v*Z(rat(x),rat(i,64))
        mom = mom+v
    assert mom.norm()*10 < S


def C(x,j):
    total = z0
    for u,i,v in terms:
        total = total + v/Z(rat(u-x),rat(i-j,64))
    return total


def cardinal(i):
    # Lagrange cardinal polynomial on {-3,...,4}.
    c = [Fraction(1)]
    for j in range(-3,5):
        if i == j:
            continue
        t = [Fraction()]*(len(c)+1)
        for l,h in enumerate(c):
            t[l] -= j*h/(i-j)
            t[l+1] += h/(i-j)
        c = t
    return [rat(h.numerator,h.denominator) for h in c]


basis = [cardinal(i) for i in range(-3,5)]


def interpolant(vals):
    return [sum((v*c[l] for c,v in zip(basis,vals)),z0) for l in range(8)]


def bounds(c):
    v = [t.norm() for t in c]
    return [R(j,j) for j in (sum(v),sum(i*t for i,t in enumerate(v)),
                             sum(i*(i-1)*t for i,t in enumerate(v)))]


def check(x):
    grid = range(-3,16*64+4)
    data_a = [A(x,j) for j in grid]
    data_c = [C(x,j) for j in grid]
    # arcsin(t) >= t+t^3/6
    t = rat(1,10 if x==-1 else 20)
    rad = (t + t*t*t/6).lo
    peak, count = 0, 0
    for j in range(16*64):
        u = interpolant(data_a[j:j+8])
        v = interpolant(data_c[j:j+8])
        u0,u1,u2 = bounds(u)
        v2 = bounds(v)[2]
        d2 = u2+v2
        if j < 3*64:
            h = hyper(w*(j+1)/64)[0]/64
            d2 = d2 + u1*h*2 + u0*(h*h+h/32)
        n = 1
        while d2.hi*10**6 > 8*n*n*S:
            n *= 2
        count += n+1
        local = 0
        for l in range(n+1):
            t = rat(l,n)
            ra,rc = polyval(u,t),polyval(v,t)
            if j < 3*64:
                phase = cis(q*(-x)*hyper(w*(j*n+l)/(64*n))[1])
                val = (ra*phase-rc).norm()
            else:
                val = ra.norm()+rc.norm()
            local = max(local,val)
        # Include both interpolation errors, the linear interpolation
        # error and both levels of quadrature.
        peak = max(peak, local + (d2/(8*n*n)).hi
                   + rat(2,10**6).hi + rat(1,10**10).hi)
        # The required mathematical test is peak < rad.
        assert peak < rad, (x,j,peak,rad)
        assert peak*10000 < rad*9999, (x,j,peak,rad)
    ppm = (peak*10**6+rad-1)//rad
    assert ppm <= (999707 if x == -1 else 999879)
    print("x =", x, "samples =",count,"certified ratio <=",ppm,"/ 1000000")


if __name__ == "__main__":
    check(-1)
    check(1)
    print("All checks passed. Theta(1/10) <= 0.60830.")
\end{lstlisting}
\clearpage
\fancyhead[L]{\small\sffamily\color{sea}Appendix C\quad
  \texttt{\color{cobalt}audit.py}}
\section{Independent verification of the numerical bounds}\label{app:independent}
\lstset{basicstyle=\ttfamily\fontsize{9.2}{9.7}\selectfont\color{navy}}
This program verifies Section~\ref{sec:audit}. It checks the Bernstein identities over the rationals and compares the outward-rounded results with the six error ratios and six numerical intervals reported there.
\begin{lstlisting}[name=audit.py]
'''Independent checks for Theorem 5 and the offset. Python 3.10+.
All complex disks have integer centre coordinates and radius scaled by S.
Run with python -I -S audit.py. Uses only the standard library.
'''
from math import comb, factorial, isqrt
from fractions import Fraction
from functools import lru_cache
from decimal import Decimal, getcontext

if not __debug__:
    raise RuntimeError("Assertions must be enabled")

S = 10**58
def up(a,b):
    assert b>0
    return -((-a)//b)

class Ball:
    __slots__ = ("x","y","r","m")
    def __init__(z,x,y=0,r=0):
        assert type(x)==type(y)==type(r)==int and r>=0
        z.x,z.y,z.r=x,y,r
        z.m=isqrt(x*x+y*y)+1
    def __add__(z,w):
        if type(w) is int: return Ball(z.x+S*w,z.y,z.r)
        return Ball(z.x+w.x,z.y+w.y,z.r+w.r)
    __radd__=__add__
    def __neg__(z): return Ball(-z.x,-z.y,z.r)
    def __sub__(z,w): return z+(-w)
    def __rsub__(z,w): return -z+w
    def __mul__(z,w):
        if type(w) is int: return Ball(z.x*w,z.y*w,z.r*abs(w))
        # Floors in the two centre coordinates cost less than two units.
        e=up(z.m*w.r+w.m*z.r+w.r*z.r,S)+2
        return Ball((z.x*w.x-z.y*w.y)//S,(z.x*w.y+z.y*w.x)//S,e)
    __rmul__=__mul__
    def reciprocal(z):
        # |1/(c+e)-1/c| <= r/(|c|(|c|-r)).
        m=z.m-1
        assert m>z.r
        d=z.x*z.x+z.y*z.y
        return Ball(z.x*S*S//d,(-z.y)*S*S//d,2+up(z.r*S*S,m*(m-z.r)))
    def __truediv__(z,w):
        if type(w) is int:
            assert w>0
            return Ball(z.x//w,z.y//w,2+up(z.r,w))
        return z*w.reciprocal()
    def __pow__(z,n):
        assert n>=0
        if n==0: return one
        if n==1: return z
        a=z**(n//2)
        return a*a*z if n%2 else a*a
    def norm(z): return z.m+z.r
    def real(z): return Ball(z.x,0,z.r)
    def im(z): return Ball(z.y,0,z.r)
    def lo(z): return z.x-z.r
    def hi(z): return z.x+z.r
    def root(z):
        # True argument known real by construction.
        assert z.lo()>0
        l=isqrt(z.lo()*S)
        h=isqrt(z.hi()*S)+1
        return Ball((l+h)//2,0,up(h-l,2))
    def show(z,k,expected=None):
        def form(n):
            s=str(abs(n)).zfill(k+1)
            return ('-' if n<0 else '')+s[:-k]+'.'+s[-k:]
        v=10**k
        pair=(z.lo()*v//S,up(z.hi()*v,S))
        if expected is not None: assert pair==expected,(pair,expected)
        return '['+form(pair[0])+', '+form(pair[1])+']'

one=Ball(S)
I=Ball(0,S)
zero=Ball(0)
unit=Ball(0,0,1)
def Q(n,d=1): return Ball(n*S)/d

def exp(z):
    # Taylor to degree 34 after reduction to |z| <= 1/16.
    assert 2*S<16**35*factorial(35)
    j=0
    while 16*z.norm()>S:
        z=z/2
        j+=1
    t=one
    for m in range(34,0,-1):
        t=one+t*z/m
    t=t+unit
    for _ in range(j):
        t=t*t
    return t

def odd(z,sgn):
    # For norm <= 2/3, bound the tail by 2*(2/3)^361.
    assert 3*z.norm()<=2*S and 2*2**361*S<3**361
    u=z*z*sgn
    s=zero
    for k in range(359,0,-2): s=s*u+one/k
    return s*z+unit

def log(a):
    assert a.lo()>0
    return 2*odd((a-1)/(a+1),1)

pi=16*odd(one/5,-1)-4*odd(one/239,-1)
w,k,b=pi/2,pi/4,pi/8
def hyp(z):
    p=exp(z)
    r=exp(-z)
    return (p+r)/2,(p-r)/2

def evalpoly(c,z):
    r=zero
    for v in reversed(c): r=r*z+v
    return r

# Integers transcribed from the tables in Section 16.
first=[1000000,-66478,-148187,22477,47000,-9774,-19487,4871,9352,
       -2652,-4932,1536,2782,-933,-1651,589,1019,-383,-650,255]
second=[670628,2288688,7839879,19589288,32571351,98444020,72563357,
        253713060,87077620,375039602,53479736,297215467,12160073,102267878]
d=log(Q(399,99))/2
ql=Q(59760610,10**8)
qu=Q(60830,10**5)

def lower():
    r1=odd(one/10,1)
    r2=odd(one/20,1)
    a=log(r1/r2)/2
    assert a.norm()*100<36*S and sum(map(abs,first))<2*10**6
    # Infinite rule with width 1/2, step 1/20. Both tails past |y|=4.
    rho=ql/Q(2).root()
    assert (exp(-rho)*(2*pi/rho).root()/w).hi()<3*S
    assert a.lo()>0 and (8*exp(a/2)).hi()<12*S
    ch,sh=hyp(4*w)
    assert (ql*ch).lo()>150*S and (ql*w*sh).lo()>200*S
    err=Q(72)/(exp(20*pi)-1)+8*exp(Q(-150))/200
    assert err.hi()*10**24<S
    vals=[]
    for j in range(-80,81):
        y=Q(j,20)
        h,s=hyp(k*y)
        poly=evalpoly(first,I*s/h)/10**6
        vals.append(exp(-ql*hyp(w*y)[0]+I*a*y)*(poly/h)**2)
    val=sum(vals,zero)/20
    assert abs(val.y)<=val.r
    bracket=val.real()+Ball(0,0,err.hi())
    ratio=d*bracket/(8*(r1*r2).root()*Q(sum(u*u for u in first),10**12))
    assert ratio.lo()>S
    printed=ratio.show(20,(100000000221923472350,100000000221923472351))
    print("Independent lower ratio",printed)

def conversion():
    # Each row converts values at -3,...,4 into one Bernstein coefficient.
    # Form (1+t)^7 L_j(t/(1+t)) directly by multiplying linear factors.
    rows=[[] for _ in range(8)]
    for j in range(-3,5):
        c=[1]
        den=1
        for i in range(-3,5):
            if j==i: continue
            den*=j-i
            p=[0]*(len(c)+1)
            for m,a in enumerate(c):
                p[m]-=i*a
                p[m+1]+=(1-i)*a
            c=p
        for m,a in enumerate(c):
            rows[m].append(Fraction(a,den*comb(7,m)))
    # Check all 64 identities in Q before converting any entry to a disk.
    for m,row in enumerate(rows):
        for l in range(8):
            test=sum(v*j**l for v,j in zip(row,range(-3,5)))
            assert test==Fraction(comb(m,l),comb(7,l)),(m,l)
    return [[Q(v.numerator,v.denominator) for v in row] for row in rows]

def upper():
    # Refined convolution grids on [-3,3], step 1/32.
    # Section 17 verifies a joint quadrature error below 1e-10.
    a=Q(34720147,10**8)
    assert sum(map(abs,second))<150*10**7
    assert (qu*hyp(3*w)[0]).lo()>33*S
    assert (qu*w*hyp(3*w)[1]).lo()>50*S
    assert d.hi()*10<7*S
    assert exp(a/2).hi()*10<12*S
    rho=qu/Q(2).root()
    assert (exp(-rho)*(2*pi/rho).root()/w).hi()<3*S
    assert (2*exp(Q(-33))/50).hi()*10**15<S
    sin8=exp(I*b).im()
    cos5=exp(5*I*pi/16).real()
    sin5=exp(5*I*pi/16).im()
    assert (sin5/cos5).hi()*2<3*S and (one/(cos5*cos5)).hi()*10<33*S
    inner=3*d*k/(2*pi*sin8)
    assert (exp(5*a/2)*(inner+495*Q(3,2)**13)).hi()<300000*S
    assert (exp(2*a)*(inner+300)).hi()<1000*S
    D=exp(32*pi)-1
    ea=exp(2*a)*d*k/(2*pi*sin8)*(Q(72,10)/D+Q(1,10**15))
    err=3*ea+(Q(3600000)/D+Q(1,10**12))/pi
    assert err.hi()*10**16<3197*S and err.hi()*10**10<S
    nodes=range(-96,97)
    weights={j:exp(-qu*hyp(w*j/32)[0])/(64*pi) for j in nodes}
    assert (2*pi*sum(weights.values(),zero)).hi()<3*S
    num=[(j*32,v*exp(I*a*j/32)*d*k) for j,v in weights.items()]

    @lru_cache(None)
    def sine(x,index):
        # Reciprocal of sin(-k*x+i*k*index/1024).
        c=trig[x]
        ch,sh=hyp(k*index/1024)
        return (c.im()*ch+I*c.real()*sh).reciprocal()
    trig={x:exp(-I*k*x) for x in [-2,-1,1,2]}

    def A(x,j):
        z=Q(x)+I*j/1024
        e=exp(I*b*z)
        f=exp(-I*b*z)
        cos=(e+f)/2
        sin=(e-f)*(-I)/2
        poly=evalpoly(second,sin/cos)/(cos*cos)/10**7
        return exp(-a*z)*(poly+sum((c*sine(x,i-j) for i,c in num),zero))

    poles=[]
    for x in [-2,2]:
        for j in nodes:
            poles.append((Q(x)+I*j/32,A(x,j*32)*weights[j]*(x//2)))
    assert sum(v.norm() for _,v in poles)<50*S
    for l in range(4):
        assert sum((v*z**l for z,v in poles),zero).norm()*10<S
    far=exp(a)*(3*d*k/(2*pi*hyp(13*k)[1])+Q(150)/hyp(16*b)[1]**2)
    assert far.hi()*1000<4*S
    assert Fraction(1,150)+Fraction(50,256*12)<Fraction(24,1000)
    def C(x,j):
        z=Q(x)+I*j/1024
        return sum((v/(p-z) for p,v in poles),zero)

    rows=conversion()
    def control(window):
        return [sum((v*c for v,c in zip(window,row)),zero) for row in rows]
    # Direct analytic interpolation of phase*A-C on [0,3], separate
    # analytic interpolations on [3,16]. Bernstein convex hull on every cell.
    results={}
    for x in [-1,1]:
        t=Q(1,10 if x<0 else 20)
        rad=(t+t**3/6).lo()
        for lo,hi,stride in [(0,2,4),(2,3,1),(3,16,8)]:
            rate=1024//stride
            radius=Q(64,rate)
            if hi<=3:
                # The eight nodes extend three steps beyond each end.
                edge=hi+Q(3,rate)+radius
                assert exp(qu*w*radius*hyp(w*edge)[0]).hi()<80*S
            assert 100000*576*10**7<3*64**8
            ys=range(lo*rate-3,hi*rate+4)
            av=[]
            cv=[]
            for n in ys:
                j=stride*n
                ea,ec=A(x,j),C(x,j)
                if hi<=3:
                    phase=exp(-I*x*qu*hyp(w*j/1024)[1])
                    av.append(phase*ea-ec)
                else:
                    av.append(ea)
                    cv.append(ec)
            worst=0
            for j in range((hi-lo)*rate):
                ac=control(av[j:j+8])
                if hi<=3:
                    bound=max(v.norm() for v in ac)
                else:
                    cc=control(cv[j:j+8])
                    bound=max(u.norm()+v.norm() for u,v in zip(ac,cc))
                worst=max(worst,bound)
            ratio=up((worst+3*S//10**7+S//10**10)*10**9,rad)
            print("wall",x,"interval",lo,hi,"ratio <=",ratio,"/ 1000000000")
            assert ratio<10**9
            results[x,lo,hi]=((hi-lo)*rate,ratio)
    assert results=={
        (-1,0,2):(512,999686068), (1,0,2):(512,999835298),
        (-1,2,3):(1024,997373075), (1,2,3):(1024,997224023),
        (-1,3,16):(1664,997121269), (1,3,16):(1664,997314889)}

def geometry(n=72):
    assert n in (72,96)
    # Generate trial coefficients by Decimal elimination. The proof tests
    # only their residuals with balls and never assumes a matrix is invertible.
    lam=Q(4,5)
    ids=range(n+1)
    bern=[zero for _ in range(2*n+1)]
    # Direct series division for z*cot(z) and z*csc(z).
    cot=bern[:]
    for j in range(0,2*n+1,2):
        bern[j]=one if j==0 else zero
        cot[j]=(-1)**(j//2)*w**j/factorial(j)
        for m in range(2,j+1,2):
            f=(-1)**(m//2)*w**m/factorial(m+1)
            bern[j]=bern[j]-f*bern[j-m]
            cot[j]=cot[j]-f*cot[j-m]
    A=[[zero for j in ids] for i in ids]
    B=[[zero for j in ids] for i in ids]
    for j in ids:
        if j:
            B[0][j]=bern[j]/j
            A[0][j]=-B[0][j]*(I*lam)**j
        for i in range(1,n+1):
            factor=(-1)**(i-1)*comb(i+j-1,i-1)
            A[i][j]=((I*lam)**(i+j)*factor*bern[i+j]).real()
            B[i][j]=factor*(cot if i%2 else bern)[i+j]
    logcoef=log(lam*k*k)
    # Form the reduced linear system for c by substituting d=H*c.
    getcontext().prec=80
    def mid(v): return Decimal(v.x)/Decimal(S)
    H=[[Decimal(int(i==0)) if j==0 else mid(A[i][j]) for i in ids] for j in ids]
    db=[[mid(B[i][j]) for i in ids] for j in ids]
    mat=[]
    for j in ids:
        row=[]
        for i in ids:
            aij=sum(db[j][l]*H[l][i] for l in ids)
            if j==0:
                aij+=mid(logcoef)*int(i==0)-mid(A[i][0])
            else:
                aij-=int(i==j)
            row.append(aij)
        mat.append(row+[Decimal(-int(j<=1))/4])
    for i in ids:
        pivot=max(range(i,n+1),key=lambda j:abs(mat[j][i]))
        mat[i],mat[pivot]=mat[pivot],mat[i]
        for j in range(i+1,n+1):
            ratio=mat[j][i]/mat[i][i]
            for m in range(i,n+2):
                mat[j][m]-=ratio*mat[i][m]
    trial=[Decimal(0) for i in ids]
    for i in reversed(ids):
        acc=sum(mat[i][j]*trial[j] for j in range(i+1,n+1))
        trial[i]=(mat[i][-1]-acc)/mat[i][i]
    c=[Ball(int(v*S)) for v in trial]
    g=[Ball(int(sum(H[j][i]*trial[i] for i in ids)*S)) for j in ids]
    g[0]=c[0]

    # Low-power residuals, including the constant, of U_out - U_in.
    def dot(d,M,j): return sum((d[i]*M[i][j] for i in ids),zero)
    r0=(Q(1,4)+c[0]*logcoef+dot(g,B,0)-dot(c,A,0)).norm()
    pos=neg=0
    for j in range(1,n+1):
        pos+=(dot(g,B,j)-c[j]+Q(int(j==1),4)).norm()
        neg+=(g[j]-dot(c,A,j)).norm()
    residual=r0+pos+neg
    if n==72: assert residual*10**43<239*S
    else: assert residual*10**38<676*S
    print("Bound on low residual sum",Ball(residual).show(48))

    # Sum explicit majorants for each sign using rational arithmetic.
    M=n+1
    def omitted(v,t,factor):
        return upfrac(factor*Fraction(2,5)**M*
            (Fraction(v[0].norm(),M)+sum(v[j].norm()*comb(j+M-1,j-1)*t**j
             for j in range(1,n+1))))
    def upfrac(q): return up(q.numerator,q.denominator)
    ei=pos+omitted(g,Fraction(1,2),20)
    eo=r0+neg+omitted(c,Fraction(2,5),10)
    if n==72:
        assert ei*10**25<611*S and eo*10**25<114*S
    else:
        assert ei*10**32<387*S and eo*10**33<683*S
    print("Inner and outer bounds",Ball(ei).show(38),Ball(eo).show(38))
    assert (4*exp(w)/pi).hi()<7*S
    radius=7*(ei+max(ei,eo))
    def mode(sign):
        main=c[0]+sum((c[j]*(sign*w*lam)**j/factorial(j-1)
                       for j in range(1,n+1)),zero)
        out=2*main+Ball(0,0,radius)
        assert out.lo()>0
        return out
    gamma=2*(mode(1)*mode(-1)).root()
    if n==72:
        interval=gamma.show(27,(202046770149228422427375851,
                                202046770149228422454513198))
    else:
        interval=gamma.show(29,(20204677014922842244094452364,
                                20204677014922842244094452536))
    print("Geometry N =",n,"Gamma",interval)
    assert gamma.lo()*10**17>20204677014922841*S
    assert gamma.hi()*10**17<20204677014922843*S
    return gamma

def conversion_check(gamma):
    low=log(ql/gamma)
    high=log(qu/gamma)
    cut=Q(110216898,10**8)+log(Q(13,3))
    a=low.show(16,(10844326352699222,10844326352699223))
    b=high.show(16,(11021689753334171,11021689753334172))
    c=cut.show(16,(25685060487934270,25685060487934271))
    print("Logarithmic bounds",a,b)
    print("Sufficient offset upper test",c)
    assert low.lo()*10**8 > 108443263*S
    assert high.hi()*10**8 < 110216898*S
    assert cut.hi()*1000 < 2569*S

if __name__=='__main__':
    lower()
    upper()
    gamma72,gamma96=geometry(72),geometry(96)
    assert gamma72.lo()<=gamma96.lo()<=gamma96.hi()<=gamma72.hi()
    conversion_check(gamma96)
    print("All finite checks passed.")
\end{lstlisting}
\clearpage
\endgroup

\begingroup
\small
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{\refname}
\setlength{\itemsep}{4pt}

\bibitem{bag}
B.~Bagchi. \href{https://digitalcommons.isical.ac.in/masters-dissertations/41/}{\emph{Statistical Behaviour and Universality Properties of the Riemann Zeta Function and Other Allied Dirichlet Series}}. Thesis, Indian Statistical Institute, 1981.

\bibitem{dusart}
P.~Dusart. \href{https://arxiv.org/abs/1002.0442}{Estimates of some functions over primes without R.H.} arXiv:1002.0442, 2010.

\bibitem{hoeff}
W.~Hoeffding. \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}. J.~Amer. Statist. Assoc. \textbf{58} (1963), 13--30.

\bibitem{bipolar}
R.~Lagrange and Y.~Fraigneau. \href{https://arxiv.org/abs/2101.11346}{New estimations of the added mass and damping of two cylinders vibrating in a viscous fluid, from theoretical and numerical approaches}. arXiv:2101.11346, 2021, \S 3.2.

\bibitem{llr}
Y.~Lamzouri, S.~Lester and M.~Radziwiłł. \href{https://doi.org/10.4171/CMH/448}{An effective universality theorem for the Riemann zeta function}. Comment. Math. Helv. \textbf{93} (2018), no.~4, 709--736.

\bibitem{mat}
K.~Matsumoto. \href{https://arxiv.org/abs/1407.4216}{A survey on the theory of universality for zeta and $L$-functions}. In \emph{Number Theory}, Ser. Number Theory Appl. \textbf{11}, World Scientific, 2015, 95--144.

\bibitem{merg}
S.~N.~Mergelyan. Uniform approximations of functions of a complex variable. Uspekhi Mat. Nauk \textbf{7} (1952), no. 2 (48), 31--122 (in Russian).

\bibitem{slopes}
Ł.~Pańkowski. \href{https://arxiv.org/abs/2610.41600v2}{Joint universality of the Riemann zeta-function with arbitrary real shift parameters}. Preprint, arXiv:2610.41600v2, 2026.

\bibitem{qual}
Ł.~Pańkowski. \href{https://arxiv.org/abs/2612.22186}{A qualitative criterion for joint universality in the Selberg class}. Preprint, arXiv:2612.22186, 2026.

\bibitem{vor}
S.~M.~Voronin. \href{https://doi.org/10.1070/IM1975v009n03ABEH001485}{Theorem on the “universality” of the Riemann zeta-function}. Math. USSR-Izv. \textbf{9} (1975), no.~3, 443--453.
\end{thebibliography}
\endgroup
\end{document}